\documentclass[11pt]{amsart}
\usepackage[T1]{fontenc}
\usepackage{amsmath,amsthm,amssymb}
\usepackage{tikz}
\usepackage[hidelinks]{hyperref}
\usepackage[a4paper,margin=2.6cm]{geometry}
\numberwithin{equation}{section}
\newtheorem{theorem}{Theorem}
\newtheorem{corollary}{Corollary}
\newtheorem{lemma}{Lemma}[section]
\newtheorem{proposition}[lemma]{Proposition}
\theoremstyle{definition}

\theoremstyle{remark}
\newtheorem{remark}[lemma]{Remark}
\newtheorem*{remark*}{Remark}
\newtheorem{apptheorem}[lemma]{Theorem}
\newcommand{\HL}{(\mathrm H_L)}
\newcommand{\HI}{(\mathrm H_\infty)}

\title[Gradient descent on deep linear networks]{Gradient descent on deep linear networks: convergence to a global minimizer from almost every start for three layers, and for four layers and almost every target}
\author{Sebastian Senge}
\address{Independent Researcher}

\begin{document}

\begin{abstract}
A linear network with $N$ layers computes a product of $N$ matrices. We train it by gradient descent with positive steps on the squared loss, for given inputs $X$ and targets $Y$. For three layers, all widths and every target, we prove that almost every start converges to a global minimizer. The inputs have full row rank, and the steps satisfy the small-step condition of earlier work: the steps are bounded by an explicit quantity that depends on the bounded set of starts, on the loss and on how far the starts are from balanced weights, and they are constant or decrease no faster than a constant multiple of $1/k$. For four layers we prove the same for all widths, fixed inputs and almost every target. For every number $N\ge2$ of layers, fixed nonzero inputs and almost every target, almost every start fails to converge to a point at which the network product vanishes on the data. This holds under the same step condition if the inputs have full row rank, and for steps below an explicit bound for all nonzero inputs. Convergence to a global minimizer follows if in addition one of the widths or the rank of the inputs is one, and for further conditions on the widths that we state. We also prove a limiting direction theorem for gradient descent on a polynomial: if the iterates converge slowly to a point without reaching a critical point, then the direction from the limit converges and the loss and the elapsed time follow power laws in the distance. The proofs are written out in the appendices.
\end{abstract}

\maketitle

\section{Introduction}\label{sec:intro}

\subsection{Background}

A \emph{linear network} with $N$ layers and widths $d_0,\ldots,d_N$ is given by matrices $W_i\in\mathbb R^{d_i\times d_{i-1}}$, $1\le i\le N$, and realizes the linear map $x\mapsto W_N\cdots W_1x$. Given inputs $X$ with $d_0$ rows and targets $Y$ with $d_N$ rows, and equally many columns, the weights are trained on the squared loss
\[
 L(W)=\tfrac12\,|W_N\cdots W_1X-Y|^2
\]
with the Frobenius norm, by gradient descent $W(k+1)=W(k)-\eta_k\nabla L(W(k))$ with steps $\eta_k>0$. The function class is linear, so the only source of difficulty is the parametrization by a product. For one layer the loss is a convex quadratic. From two layers on it is in general not convex, and the weight space can contain critical points that are not global minimizers. We call such points \emph{bad}.

A standard route to global convergence for a loss with few bad critical points is the strict-saddle argument: if every bad critical point has a negative Hessian eigenvalue, the set of starts whose iterates converge to a bad point has measure zero, provided the steps are not too large (Lemma~\ref{lem:pullback}). For two layers every bad critical point is a strict saddle (Lemma~\ref{lem:psd} and the paragraph after its proof), so this argument is complete. For three or more layers it stops. If $N\ge3$ and the reduced target $M$ of Section~\ref{sec:setting} is nonzero, the all-zero weights are a bad critical point at which the Hessian is zero, so no negative eigenvalue is available. Figure~\ref{fig:flat} shows the simplest example. More generally, bad critical points with a positive semidefinite Hessian exist for every $N\ge3$, and the question is whether the starts that converge to them form a null set although the Hessian gives no direction of escape. This is the question settled here, for three layers and, for almost every target, for four layers.

\begin{figure}[ht]
\centering
\begin{tikzpicture}
\draw[->] (-1.8,0)--(3.0,0) node[right]{$s$};
\draw[->] (0,-1.5)--(0,2.4) node[above]{$\ell(s)$};
\draw[thick,domain=-0.95:1.4,samples=80] plot ({\x*1.7},{-\x*\x*\x+0.5*\x*\x*\x*\x*\x*\x});
\fill (0,0) circle (1.5pt);
\end{tikzpicture}
\caption{Three scalar layers with $X=Y=1$, restricted to the diagonal $W_1=W_2=W_3=s$. The function $\ell(s)=L(s,s,s)-L(0,0,0)=-s^3+\tfrac12s^6$ has vanishing first and second derivative at $s=0$, and the origin is not a minimizer. The Hessian of $L$ at the origin is zero, so the origin is a bad critical point without a negative Hessian eigenvalue.}\label{fig:flat}
\end{figure}

\subsection{Previous results}

For two layers it is known that almost every start leads to a global minimizer~\cite{NRT,THESIS}. The same was conjectured for three or more layers~\cite{NRT,THESIS}. Table~\ref{tab:prev} compares the statements for gradient descent.

\begin{table}[ht]
\centering
\small
\renewcommand{\arraystretch}{1.25}
\begin{tabular}{p{2.3cm}p{5.4cm}p{5.2cm}}
\hline
Layers & Earlier results~\cite{NRT,THESIS} & Here\\
\hline
Two layers & Convergence to a global minimizer & Also covered by the proof\\
Three layers & The limiting product minimizes the loss among matrices of its own rank $k$~\cite{NRT,THESIS}. Convergence to a global minimizer was conjectured~\cite{NRT,THESIS} & Convergence to a global minimizer, for all widths and every $Y$, under the same step size condition\\
Four layers & As for three layers & Convergence to a global minimizer, for all widths, fixed $X$ and almost every $Y$, under the same step size condition\\
Five or more layers & As for three layers & For all widths, fixed $X$ and almost every $Y$: the starts that converge to a point with $W_N\cdots W_1X=0$ form a null set. Convergence to a global minimizer if in addition one of the widths is one, and in the cases of Theorems~\ref{thm:cases} and~\ref{thm:widths}\\
\hline
\end{tabular}
\caption{Comparison with earlier results. Squared loss, gradient descent, $X$ of full row rank, almost every start in a bounded set.}\label{tab:prev}
\end{table}

\medskip\noindent\textbf{Gradient flow.} For gradient flow, the limit of small steps, the same question was raised in~\cite{BRTW}. Convergence to a global minimizer from almost every start is proved for every depth, all widths and all data in~\cite{LAIFGW} and, in independent concurrent work, in~\cite{OSM}. Both proofs use the non-oscillation theorem for gradient flows of~\cite{DJK}. The results here concern gradient descent with positive steps and do not use that theorem.

\medskip\noindent\textbf{Limiting directions and saddles.} For gradient flows, the convergence of the direction from the limit is a classical conjecture of Thom that has been proved~\cite{KMP}. For gradient descent, limiting directions were studied in~\cite{CHEN} at strongly convex minima and in~\cite{BBMS} for generic functions. Theorem~\ref{thm:direction} below treats the case of slow convergence, where the limiting direction lies in the kernel of the Hessian at the limit. For gradient flow of a smooth function on a Riemannian manifold, Theorem 1.3 of~\cite{AHW} shows that the initial points whose flow converges to a tamed weakly strict saddle form a null set. Tamed is a condition on the lowest-order nonzero Taylor term at the saddle, and the class includes saddles with a degenerate Hessian. This is a result for gradient flow and is not used here.

\subsection{Results}

The notation and the step size condition are fixed in Section~\ref{sec:setting}. In the statements, $\mathcal B$ is a bounded set of starts, almost every start means all starts outside a set of Lebesgue measure zero that may depend on the data and the steps, and ``the conditions of Theorem~\ref{thm:main1} with $N$ in place of $3$'' refer to hypothesis $\HL$ of Section~\ref{sec:setting}. The proofs are in the appendices. The statements are about three layers and four layers first.

\begin{theorem}\label{thm:main1}
Let $N=3$, let $X$ have full row rank and let the steps satisfy the step size condition of Section~\ref{sec:setting}. Then almost every start in $\mathcal B$ converges to a global minimizer of $L$. This is the case $N=3$ of the conjecture stated after Theorem 2.6 of~\cite{NRT}.
\end{theorem}

\begin{corollary}[four layers, almost every target]\label{cor:four}
Let $N=4$ and fix $X\ne0$. For almost every $Y$ the matrix $M$ has full rank, so Theorem~\ref{thm:cases} applies for all widths. If $X$ has full row rank, this is the case $N=4$ of the conjecture for almost every $Y$. The exceptional set of $Y$ does not depend on $\mathcal B$ or the steps.
\end{corollary}

\begin{theorem}\label{thm:arbitrary}
Let $N$, $X$ and $Y$ be arbitrary and let $\mathcal B$ be bounded. There is an explicit $\eta_0(\mathcal B)>0$, given in formula~\eqref{eq:eta0} of Appendix~\ref{app:C}, such that for all steps $0<\eta_k<\eta_0(\mathcal B)$ with $\sum\eta_k=\infty$ every start in $\mathcal B$ converges to a critical point. For $N\le3$ almost every start in $\mathcal B$ converges to a global minimizer.
\end{theorem}

\begin{theorem}\label{thm:cases}
Let $d=\operatorname{rank}X>0$, let $U$ be a $d_0\times d$ matrix whose orthonormal columns span the column space of $X$, and put $S=U^TXX^TU$ and $M=YX^TUS^{-1/2}$. Almost every start in $\mathcal B$ converges to a global minimizer, under the conditions of Theorem~\ref{thm:main1} with $N$ in place of $3$ and also under the conditions of Theorem~\ref{thm:arbitrary}, in these cases:
\begin{itemize}
\item $N=2$, for all widths and every $Y$,
\item $N=4$, and $M$ has full row rank or full column rank, or the middle hidden width $d_2$ is one,
\item any $N$, and $YX^T=0$ or all hidden widths are one.
\end{itemize}
\end{theorem}

\begin{theorem}[limiting direction]\label{thm:direction}
Let $L$ be a real polynomial on $\mathbb R^n$, let the steps be bounded by $\bar\eta$ with $\sum\eta_k=\infty$, and let $x(k+1)=x(k)-\eta_k\nabla L(x(k))$ converge to $q$ without reaching a critical point. Suppose that $\bar\eta\,\|D^2L(q)\|<2$ and $|\nabla L(x(k))|=o(|x(k)-q|)$. Then the direction $(x(k)-q)/|x(k)-q|$ converges, and the sum of its changes is finite. There are a rational $p>2$ and $l>0$ with $L(x(k))-L(q)\sim l\,|x(k)-q|^p$, and, as $k\to\infty$, $|x(k)-q|^{2-p}$ is comparable to $\eta_1+\cdots+\eta_{k-1}$.
\end{theorem}

\begin{theorem}[further widths]\label{thm:widths}
Let $N\ge4$. Almost every start in $\mathcal B$ converges to a global minimizer, under the conditions of Theorem~\ref{thm:main1} with $N$ in place of $3$ and also under the conditions of Theorem~\ref{thm:arbitrary}, in these cases:
\begin{itemize}
\item every pair of consecutive hidden widths contains a one, for every $X$ and $Y$ allowed by these conditions,
\item $N\le6$ and $d_1=d_{N-1}=1$, for every $X$ and $Y$ allowed by these conditions,
\item $N=5$ and two hidden widths are one, for fixed $X\ne0$ and almost every $Y$,
\item $d_1=d_{N-1}=1$, or $\operatorname{rank}X=d_N=1$, for every $N$ and all other widths, if in addition $\sum_k\eta_k^2(1+t_k)^{-2/(N-2)}<\infty$ with $t_k=\eta_1+\cdots+\eta_{k-1}$.
\end{itemize}
The last condition holds for steps $\eta_k=c/\sqrt k$ and fails for constant steps.
\end{theorem}

\begin{remark*}[more general width conditions]\label{rem:general}
Theorem~\ref{thm:widths} is a consequence of the following statement, proved in Appendix~\ref{app:G}. Let $N\ge4$. For each prescribed schedule of Theorem~\ref{thm:arbitrary}, almost every start in $\mathcal B$ converges to a global minimizer in each of the following five cases. All five cases also hold under the conditions of Theorem~\ref{thm:main1} with $N$ in place of $3$, with the additional series condition in cases (4) and (5) unchanged. In the lists, distance counts edges between successive marked vertices. The \emph{distance condition} is that every distance is at most two, with at most one exception, which may be three or four. The \emph{series condition} is $\sum_{k\ge1}\eta_k^2(1+t_k)^{-2/(N-2)}<\infty$.
\begin{enumerate}
\item $M$ has positive full row or full column rank. Assume that at least one entry of the cyclic list $(\operatorname{rank}M,d_1,\ldots,d_{N-1})$ equals one, and mark these entries. The distance condition holds, including the return to the first mark. A sole mark has distance $N$ to itself.
\item $d_1=d_{N-1}=1$. Mark the ones in the linear list $(d_1,\ldots,d_{N-1})$. The distance condition holds between successive marks, with no return to the first mark. Data are arbitrary.
\item Every pair of consecutive hidden widths contains a one. Data are arbitrary.
\item $d_1=d_{N-1}=1$ and the series condition holds. Data and intervening widths are arbitrary.
\item $\operatorname{rank}X=d_N=1$ and the series condition holds. All hidden widths are arbitrary.
\end{enumerate}
\end{remark*}

\begin{theorem}[every depth, limits with zero product]\label{thm:zero}
Let $N\ge2$, let all widths be arbitrary, and let $\operatorname{rank}M=\min(d_N,\operatorname{rank}X)>0$, with $M$ as in Theorem~\ref{thm:cases}. Under the conditions of Theorem~\ref{thm:main1} with $N$ in place of $3$, and also under the conditions of Theorem~\ref{thm:arbitrary}, the starts in $\mathcal B$ that converge to a point with $W_N\cdots W_1X=0$ form a null set. If in addition one of $\operatorname{rank}X,d_1,\ldots,d_N$ is one, almost every start in $\mathcal B$ converges to a global minimizer.
\end{theorem}

For fixed $X\ne0$ the rank condition on $M$ holds for almost every $Y$. The exceptional set of $Y$ does not depend on the hidden widths, the depth, $\mathcal B$ or the steps. Constant steps within the step bounds are included. The proof is in Appendix~\ref{app:H}.

\section{Setting and notation}\label{sec:setting}

Let $W_i$ be a real $d_i\times d_{i-1}$ matrix for $i=1,\ldots,N$. For $X$ with $d_0$ rows and $Y$ with $d_N$ rows, and equally many columns, let
\[
 L(W)=\tfrac12|W_N\cdots W_1X-Y|^2,\qquad W(k+1)=W(k)-\eta_k\nabla L(W(k)).
\]
The norm $|\cdot|$ is the Frobenius norm and $\|\cdot\|$ is the spectral norm. The steps $\eta_k>0$, $k=1,2,\ldots$, are fixed in advance, and $t_k=\eta_1+\cdots+\eta_{k-1}$ is the elapsed time. \emph{Almost every start} means all starts outside a set of Lebesgue measure zero, which may depend on the data and the steps. A set is \emph{null} if it has Lebesgue measure zero. A critical point that is not a global minimizer is \emph{bad}, and a \emph{strict saddle} is a critical point with a negative Hessian eigenvalue.

\subsection{The step size condition}

The step size condition is taken from~\cite{NRT}. Let $X$ have full row rank and let $\mathcal B$ be a bounded set of starts. Put $L_{\mathcal B}=\sup_{\mathcal B}L$ and $M_{\mathcal B}=(\sqrt{2L_{\mathcal B}}+\|Y\|)/\sigma_{\min}(X)$, where $\sigma_{\min}(X)>0$ is the smallest of the $d_0$ singular values of $X$. Suppose that $\|W_{j+1}^TW_{j+1}-W_jW_j^T\|\le\alpha\delta$ on $\mathcal B$ for all $j<N$, with $\delta>0$ and $0\le\alpha<1$. Put $K_{\mathcal B}=M_{\mathcal B}^{2/N}+(N+1)^2\delta$ and $B_\delta=2\mathrm eNK_{\mathcal B}^{N-1}\|X\|^2+\sqrt{\mathrm e}\,NK_{\mathcal B}^{N/2-1}\|XY^T\|$. The condition is
\begin{equation}\label{eq:L}
 \eta_k\le\frac{2(1-\alpha)\delta}{4L_{\mathcal B}+(1-\alpha)\delta B_\delta}\quad\text{for all }k,\tag{L}
\end{equation}
and the steps are either constant, or satisfy $\eta_k\ge C/k$ for some $C>0$ and $\eta_k\to0$. In Appendix~\ref{app:C} only $\sum\eta_k=\infty$ is used from the second alternative. We use two hypotheses throughout:
\begin{itemize}
\item[$\HL$] $X$ has full row rank, the balance bound above holds on $\mathcal B$, and the steps satisfy~\eqref{eq:L} and are constant or satisfy $\eta_k\ge C/k$, $\eta_k\to0$. These are the conditions of Theorem~\ref{thm:main1}, at depth $N$.
\item[$\HI$] $X$ and $Y$ are arbitrary and $0<\eta_k<\eta_0(\mathcal B)$ with $\sum_k\eta_k=\infty$, where $\eta_0(\mathcal B)$ is given by~\eqref{eq:eta0}. These are the conditions of Theorem~\ref{thm:arbitrary}.
\end{itemize}

\subsection{Reduced data and active variables}

Let $d=\operatorname{rank}X$. If $d=0$ the loss is constant. Otherwise let $U$ be a $d_0\times d$ matrix with orthonormal columns spanning the column space of $X$ and put
\[
 Z=U^TX,\qquad S=ZZ^T,\qquad Q_X=Z^TS^{-1/2},\qquad M=YQ_X,\qquad c_X=\tfrac12|Y(I-Q_XQ_X^T)|^2 .
\]
Then $S>0$, $Q_X^TQ_X=I_d$, and $M=YX^TUS^{-1/2}$, so that $M=0$ if and only if $YX^T=0$. The \emph{active tuple} is $\theta=(W_1U,W_2,\ldots,W_N)$, with active widths $n_0=d$ and $n_i=d_i$ for $i\ge1$, and $F=\theta_N\cdots\theta_1S^{1/2}$. Then $L=c_X+\tfrac12|F-M|^2$, and gradient descent for $W$ is Euclidean gradient descent for $\theta$ with the remaining columns of $W_1$ fixed (Appendix~\ref{app:A}). The minimum of $L$ is $c_X+\tfrac12\sum_{j>R_*}\sigma_j(M)^2$ with $R_*=\min(\operatorname{rank}M,d_1,\ldots,d_{N-1})$. If $X$ has full row rank then $d=d_0$.

\subsection{Other notation}

We write $a=|\nabla L|$ for the gradient norm, $e=L-L(q)$ for the excess over the value at a limit $q$, $r=|\theta-q|$ for the distance to the limit, and $+$ for the next iterate and $\Delta$ for next minus current. Near a bad critical point $q$ with positive semidefinite Hessian and retained rank $h=\operatorname{rank}F(q)$, Appendix~\ref{app:B} introduces residual factors $X_1,\ldots,X_N$, a target $\operatorname{diag}(D,0)$ with $D$ positive diagonal, the blocks
\[
 X_1=[A\ P],\qquad X_N=\begin{pmatrix}J\\H\end{pmatrix},\qquad K=X_{N-1}\cdots X_2,\qquad \Psi=X_N\cdots X_1,
\]
and the function $f_0=\tfrac12|\Psi|^2-\operatorname{tr}(ADJK)$. The balance matrices are $\Omega_i=\theta_{i+1}^T\theta_{i+1}-\theta_i\theta_i^T$, and $K_{\mathcal B}$, $B_\delta$, $\alpha$, $\delta$ refer only to the step size condition. The symbols $\mathcal B,\theta,\Omega_i,K_{\mathcal B},X_i,A,P,J,H,K,\Psi,h$ have the meaning above in all appendices, unless an appendix names a local use. Constants $c,C$ and auxiliary objects introduced inside a proof are local to that proof, and the appendices say where a letter is reused for a local purpose.

\section{Overview of the proof}\label{sec:overview}

\subsection{Reduction and critical limits}

By Appendix~\ref{app:A} the problem reduces to the active tuple and the matrix $M$. The loss is $c_X+\tfrac12|F-M|^2$ with $F=\theta_N\cdots\theta_1S^{1/2}$, and the minimum is given by the rank approximation formula. Under~\eqref{eq:L} the results of~\cite[Theorem 2.4 and Proposition 3.4]{NRT} give bounded iterates that converge to a critical point. The estimates (3.15) to (3.18) in the proof of that proposition give in addition a bound on the Hessian along the steps and a lower bound $(1-\eta B_\delta/2)\eta|\nabla L|^2$ on the decrease of the loss. For arbitrary data Theorem~\ref{thm:arbitrary} gives the same conclusions by a direct argument (Appendix~\ref{app:C}): a region with a bound on the loss and on the balance matrices is invariant under steps below $\eta_0(\mathcal B)$, and a polynomial gradient estimate on level sets turns the decrease of the loss into finite length.

Let $q$ be the limit. If the Hessian at $q$ has a negative eigenvalue, the starts converging to such points form a null set (Lemma~\ref{lem:pullback}). The argument uses that a gradient step is a local diffeomorphism outside a null set, so null sets have null preimages under finitely many steps, and that two iterations started at different points with equal stable coordinates separate exponentially fast near the limit. If $q$ is a bad critical point with positive semidefinite Hessian, one needs another argument. At depth two no such point exists. For $N\ge3$ and $M\ne0$ they do exist, and the zero weights are an example (Figure~\ref{fig:flat}).

\subsection{The residual network near a bad limit}

At a bad critical point $q$ with positive semidefinite Hessian, block coordinates (Appendix~\ref{app:B}) show that the loss is a constant plus $\tfrac12|u|^2+\tfrac12|\Psi+w(u)-\operatorname{diag}(D,0)|^2$. Here $\Psi=X_N\cdots X_1$ is the product of a residual network with factors $X_i$ of arbitrary positive sizes, $D$ collects the positive singular values of $M$ that $q$ omits, and $u$ collects coordinates in which the Hessian is positive, and $w(u)$ is a quadratic correction given in~\eqref{eq:loss-chart}. At $q$ the middle product $K=X_{N-1}\cdots X_2$ vanishes, the differential $K_i$ of $K$ in every middle factor satisfies $JK_i=0$ and $K_iA=0$, where $A,J$ are the two outer blocks that act on $D$, and the positive semidefinite Hessian is $|H\,dK\,P|^2$. For three layers $K=X_2$, and then $A=J=0$ at $q$. Eliminating the variables in which the Hessian is positive leaves a reduced function $f$ on a section, which is nonconstant and whose first and second derivatives vanish at the limits of interest.

\subsection{A limiting direction}

Iterates that stay far from the section, measured against the size of the gradient there, converge exponentially fast in the elapsed time $t_k$, and their starts form a null set (Appendix~\ref{app:E}). The other iterates follow the section slowly, so that the gradient is small compared with the distance $r$ to the limit. For these, Theorem~\ref{thm:secant}, which restates Theorem~\ref{thm:direction} in more detail, gives the limiting direction $u_*$, the exponent $p>2$ with $e\sim l\,r^p$, and a subsequence of indices with $a\sim p\,e/r$, called the radial indices. The proof of Theorem~\ref{thm:direction} (Appendix~\ref{app:D}) shows first that the gradient direction approaches the kernel of the Hessian at $q$. It then uses cell decompositions of semialgebraic sets to bound the possible power laws, shows that the iterates visit a fixed band of exponents infinitely often, and controls the change of the direction by a Lyapunov quantity built from $e/r^p$.

\subsection{The scaling argument and the cubic}

For three layers the loss is a quadratic polynomial in the middle factor. Scaling a middle slot $X_i$ by a factor $\lambda$ changes $f_0$, to first order at $\lambda=1$, by the amount $f_0+\tfrac12|\Psi|^2$, which is at least $e/2$ late, where $e$ is the excess (equations~\eqref{eq:scaling} and~\eqref{eq:sectionest}). Together with the bound $|\nabla f_0|\le Ca$ at section points and $a\sim pe/r$ this shows that the middle factor is not negligible. For three layers $|X_2|\ge c\,r$ at the radial indices, so the limiting direction has a nonzero middle component. The first nonconstant Taylor term of the reduced function is then a cubic. It contains the trace $\operatorname{tr}(ADJK)$ of the product of $D$, the two outer blocks and the middle factor. Varying the two outer blocks together gives this cubic a negative second derivative at the limiting direction (Lemma~\ref{lem:cubic}).

\subsection{Comparison of two iterations}

Take two iterations with nearby limiting points and directions, and write their difference in the positive spectral space of the Hessian of the cubic and its complement. In the positive directions the difference grows at each step by a factor $1+c\eta\,r^{m-2}$, where $m$ is the degree of the first nonconstant term. Each step changes $\log r$ by at most $C\eta\,r^{m-2}$ while $\log r$ tends to minus infinity, so the sum of $\eta\,r^{m-2}$ over the iteration is infinite and the product of the factors diverges. A difference that starts in a cone around the positive directions cannot stay bounded unless the two starts agree in the projection onto the complement. Up to countably many pieces, the starts converging to such points therefore lie on graphs over lower dimensional sets, which are null (Lemma~\ref{lem:nullity}).

\subsection{Widths equal to one and the other theorems}

For four layers with $M$ of full rank, or with the middle width one, and for all hidden widths one, both middle factors may vanish at the limit. The scaling identity then gives a nonzero product of the limiting directions, and the cubic or a higher term has a negative direction by mixed derivatives of two factors (Lemma~\ref{lem:products}). For Theorem~\ref{thm:widths}, widths equal to one cut the product into scalar chains with separate variables (Appendix~\ref{app:G}). The negative direction comes from a mixed second derivative of two factors, or from a single short chain. If the endpoint term vanishes in the limiting direction, the expansion of two iterations is taken in the joint positive spectral space of the endpoint form and the middle Hessian. The two cases with the series condition on the steps use in addition an estimate for the volume of a set of starts along the iteration: the determinant of a composition of steps is bounded below when the sum of the steps times the Laplacian of the loss and the sum of the squared steps times the squared norm of the Hessian both converge, and a set of positive volume cannot be mapped into a neighbourhood of a null set.

For Theorem~\ref{thm:zero} the volume of a set of starts is followed along the iteration (Appendix~\ref{app:H}). Near a limit with zero product, the loss of volume in one step of size $\eta$ is at most of the order of $\eta$ times the sum of the squared Hessian and the squared gradient. This holds because the product is linear in each weight entry, so that the Laplacian of the loss is the squared norm of the derivative of the product, and the rank condition on $M$ bounds this near such a limit by the gradient and the Hessian. Where the Hessian is large compared with the gradient, it has a negative eigenvalue of comparable size, so nearby starts separate exponentially fast and only a small set of them can stay close to each other for long. A count of the time intervals on which this happens shows that the total loss of volume is finite for almost every start whose iterates stay in a small ball around the limit. A set of positive volume can therefore not be compressed onto the set where the product vanishes.

\section{Limits and open cases}\label{sec:limits}

\begin{itemize}
\item For four layers, targets with rank-deficient $M$ outside the cases above are not covered. For five or more layers, limits with a nonzero product outside the cases of Theorems~\ref{thm:cases},~\ref{thm:widths} and~\ref{thm:zero} and the conditions of the Remark after Theorem~\ref{thm:widths} are not covered.
\item The results are written proofs, without a Lean formalization. Theorems~\ref{thm:main1} to~\ref{thm:cases},~\ref{thm:widths} and~\ref{thm:zero} give no rate of convergence. The condition~\eqref{eq:L} of~\cite{NRT} allows only small steps, and the theorems say nothing about larger ones.
\item The script \texttt{check\_descent.py}~\cite{LAIFGD} concerns three layers. It checks the descent inequality under~\eqref{eq:L} on random starts with $X=I$ and widths $2$ and $3$, follows starts near four critical points that are not global minimizers until the loss is below $0.001$, and compares Theorem~\ref{thm:direction} with two polynomials in the plane. It does not test the statements about null sets.
\end{itemize}

\section*{Use of AI}

The results, the proofs and the text were developed with the help of Claude (Anthropic). The author chose the problem and is responsible for the content.

\appendix
\section{Reduction and static tools}\label{app:A}

The notation of Section~\ref{sec:setting} is used. Constants $c,C>0$ in local estimates may change from line to line. A \emph{null} set has Lebesgue measure zero. This appendix contains the facts about the loss and about semialgebraic sets that do not depend on the step sizes.

\subsection{Active variables and minimum value}\label{sec:active}

Set $d=\operatorname{rank}X$. If $d=0$ the loss is constant, equal to $|Y|^2/2$, and every tuple is a stationary global minimizer. Then all assertions of the theorems hold. Otherwise take an orthogonal matrix $[U\ U']$ with the $d$ columns of $U$ spanning $\operatorname{im}X$. In the orthogonal coordinates $V=W_1U$, $V'=W_1U'$ we have $W_1X=VZ$ with $Z=U^TX$, so the variable $V'$ is absent from the loss. Its gradient is zero and it stays constant along gradient descent. Since the change of coordinates $W_1\mapsto(V,V')$ is orthogonal, the iteration $W^+=W-\eta\nabla L(W)$ is Euclidean gradient descent in the \emph{active tuple} $\theta=(\theta_1,\ldots,\theta_N)=(W_1U,W_2,\ldots,W_N)$, with the fixed complementary columns $V'$ as parameters. A null set of active starts lifts to a null set of all starts by Fubini's theorem. From now on $\theta$ is the variable and $L$ denotes the loss as a function of $\theta$. The \emph{active widths} are $n_0=d$ and $n_i=d_i$ for $i\ge1$, so $\theta_i$ has size $n_i\times n_{i-1}$. If $X$ has full row rank, then $d=d_0$ and $n_i=d_i$ for all $i$.

Define
\begin{equation}\label{eq:data-reduction}
 Z=U^TX,\quad S=ZZ^T,\quad Q_X=Z^TS^{-1/2},\quad M=YQ_X,\quad F=\theta_N\cdots\theta_1S^{1/2}.
\end{equation}
Here $Z$ has full row rank, $S>0$, $Q_X^TQ_X=I_d$ and $Z=S^{1/2}Q_X^T$. Thus $W_N\cdots W_1X=FQ_X^T$. The orthogonal splitting of the columns on the right by $Q_XQ_X^T$ and its complement gives
\begin{equation}\label{eq:loss-split}
 L=c_X+\tfrac12|F-M|^2,\qquad
 c_X=\tfrac12|Y(I-Q_XQ_X^T)|^2=\tfrac12(|Y|^2-|M|^2).
\end{equation}
Indeed $(FQ_X^T-Y)Q_X=F-M$ and $(FQ_X^T-Y)(I-Q_XQ_X^T)=-Y(I-Q_XQ_X^T)$, and the Frobenius norm splits orthogonally along $Q_XQ_X^T$ and its complement. Since $YX^T=YZ^TU^T$ and $U^TU=I$, we have $M=0$ if and only if $YX^T=0$.
Write $\rho=\operatorname{rank}M$ and
\[
 R_*=\min(\rho,d_1,\ldots,d_{N-1}).
\]

\begin{lemma}[minimum value]\label{lem:minval}
The minimum of $L$ over all weights is
\begin{equation}\label{eq:minval}
 \min L=c_X+\tfrac12\sum_{j>R_*}\sigma_j(M)^2,
\end{equation}
with the singular values $\sigma_1(M)\ge\sigma_2(M)\ge\cdots$ in decreasing order.
\end{lemma}

\begin{proof}
This is the rank approximation formula~\cite{EYM} in the present form. The attainable products $F$ are exactly the matrices of rank at most $k=\min(d,d_1,\ldots,d_N)$. The upper bound on the rank follows by composition. A rank-$k'$ singular value decomposition, $k'\le k$, factors through the first $k'$ coordinates of each hidden space, with zeros on the other coordinates, and right multiplication of the first factor by $S^{-1/2}$ recovers $V$. For any attainable $F$ let $\Pi_F$ be orthogonal projection onto its image. Then
\[
 |M-F|^2\ge |M|^2-|\Pi_F M|^2,\qquad
 |\Pi_F M|^2=\sum_j\sigma_j(M)^2|\Pi_F u_j|^2
\]
for the left singular vectors $u_j$ of the positive singular values. The coefficients $|\Pi_Fu_j|^2$ lie in $[0,1]$ and their sum is at most $\min(\operatorname{rank}\Pi_F,\rho)\le\min(k,\rho)=R_*$, by the trace of the projection and the number of positive values. Here $\rho\le\min(d,d_N)$. Moving mass to the largest values bounds $|\Pi_FM|^2$ by $\sum_{j\le R_*}\sigma_j(M)^2$. Retaining those terms in the singular value decomposition of $M$ attains equality.
\end{proof}

A \emph{global minimizer} is a tuple at which $L$ takes the value~\eqref{eq:minval}. A critical point that is not a global minimizer is called \emph{bad}, and a \emph{strict saddle} is a critical point at which the Hessian has a negative eigenvalue. The minimum can be positive, for example when a hidden layer is narrow.

The active variables are also used in \emph{algebraic} form $C_1=\theta_1S^{1/2}$, $C_i=\theta_i$ for $i>1$. Then $F=C_N\cdots C_1$ and the squared line element is
\[
 |dC_1S^{-1/2}|^2+\sum_{i=2}^N|dC_i|^2 .
\]
In any further coordinates $x$ with physical parametrization $\theta=\chi(x)$, the metric is $(D\chi)^TD\chi$ and the gradient descent step in the coordinates is $x^+=x-\eta$ times the inverse metric times $\nabla_x(L\circ\chi)$ up to second order. This follows by the chain rule. In particular criticality is unchanged and at critical points Hessians transform by congruence.

The active loss is a nonconstant polynomial, since one can scale a nonzero product. Its stationary set is null by Lemma~\ref{lem:semialg}(e) below, because some partial derivative is a nonzero polynomial.

\subsection{Semialgebraic facts}\label{sec:semialg}

We give the details of the semialgebraic tools used below. Sets described by finite Boolean combinations of polynomial sign tests with real coefficients are called \emph{semialgebraic}, and maps are semialgebraic if their graphs are. A function is \emph{Nash} if it is analytic and semialgebraic.

\begin{lemma}[semialgebraic toolkit]\label{lem:semialg}
\begin{enumerate}
\item[(a)] For any finite family of polynomials there is a finite cylindrical decomposition into connected smooth semialgebraic cells on which all signs are constant. In one variable the cells are the real roots of the nonzero polynomials and the open intervals between them. In each further variable the cells over a base cell are the graphs of ordered smooth functions and the open intervals between successive graphs, with the two exterior intervals included. With no graph the whole line is used.
\item[(b)] Projections of semialgebraic sets are semialgebraic. Hence real quantifiers can be eliminated, and closures, derivatives wherever defined, suprema and infima of semialgebraic families are semialgebraic. Finitely many given semialgebraic maps are smooth on a common decomposition of their domain. One-variable maps are piecewise monotone.
\item[(c)] A semialgebraic family of nonempty fibres admits a semialgebraic selection.
\item[(d)] Each cell is a smooth graph over an open set in its free coordinates, the variables introduced by interval steps, and its dimension is their number. The largest cell dimension of a nonempty semialgebraic set equals the largest number of coordinates onto which its projection has interior. For a semialgebraic set of dimension $k$ the frontier, meaning the closure minus the set, has dimension less than $k$.
\item[(e)] A semialgebraic set with empty interior is null. In particular the zero set of a nonzero polynomial is null.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) By induction on the number of variables. Close the polynomial list under differentiation in the last variable $z$, discarding identically zero polynomials. In the base variables include as tests all coefficients in $z$. Also provide tests fixing the number of distinct complex roots of the product of those members which specialize to nonzero polynomials. There are finitely many possible subsets and degrees, so use the following tests for each possible product and truncation to degree $d'>0$. For a polynomial $P$ of that degree, take all minors of the coefficient matrix of
\[
 (A,B)\longmapsto AP+BP',\qquad \deg A<d'-1,\quad \deg B<d',
\]
where the prime denotes $z$ differentiation. The nullity is $\deg G$ for $G=\gcd(P,P')$, since after division by $G$ the two factors are coprime and kernel pairs are multiples of $(P'/G,-P/G)$ by polynomials of degree less than $\deg G$. Thus the rank fixes $d'-\deg G$, the number of distinct complex roots. Constant products need no tests.

Apply induction to these base tests. On a base cell the nonzero members and their degrees are fixed. Near any point of the cell, disjoint small discs about the distinct product roots contain the same numbers of roots with multiplicities as at the point, for each nonzero member. Indeed after making the polynomials monic their coefficients vary continuously, and their roots are locally bounded by one plus the maximum modulus of the lower coefficients, by the geometric sum bound. Along a converging sequence a subsequence of all the roots therefore converges, and factorization gives exactly the limiting multiset. The fixed number of distinct product roots now forces a single distinct root in each disc. Thus coincidences and multiplicities persist locally. Real roots stay real by conjugation and nonreal roots stay off the real axis locally. A real root of multiplicity $a$ in the product is a simple root of its $(a-1)$st derivative, so the implicit function theorem makes it smooth on the cell. Connectedness gives a fixed ordered list of real roots on that cell, and all signs are constant on the graphs and intervening strips. These new cells are connected by lifting paths in the base to graphs or to interior sections of strips and using vertical segments.

They are semialgebraic already by their signs over the base cell. Indeed on a line each prescribed sign list for a polynomial and all its derivatives defines an interval, possibly empty or a point. Induct from the highest derivative, since on an interval with fixed derivative sign the next lower derivative is monotone. Intersect these intervals for all polynomials. Distinct cells in a fibre cannot have the same signs, since at each dividing root a nonzero polynomial vanishes and is nonzero on the adjacent intervals. This completes the induction.

(b) Projection is semialgebraic by taking the union of the corresponding base cells of a decomposition with the projected variables first. Together with complementation this eliminates real quantifiers. Closure and derivatives are semialgebraic by their limit formulas, and suprema and infima by their defining formulas. Decomposing graphs with arguments first makes finitely many given semialgebraic maps smooth on a common decomposition of their domain, since single-valuedness allows only graph steps in the output variables. One-variable maps are piecewise monotone by splitting also at changes of derivative sign.

(c) In a cylindrical decomposition choose the first available cell over each base cell and use graph values or interior points of intervals successively, taking midpoints for finite bounds, a point at distance one from a sole finite bound and zero on the whole line.

(d) Each cell is a smooth graph over an open set in its free coordinates, by construction. The largest cell dimension of a nonempty semialgebraic set equals the largest number of coordinates onto which its projection has interior. Indeed projections into higher dimensions are null by countably many local Lipschitz parametrizations and ball coverings. For the frontier statement: it is immediate for a finite set. Otherwise, if the frontier projects onto a set with interior in $k$ coordinates, decompose with those coordinates first, compatibly with the set and its frontier. The projected frontier contains an open base cell of dimension $k$. Over that cell the original set is a finite union of continuous graphs, possibly empty, since any further interval step would increase dimension. It is relatively closed over this open cell, a contradiction.

(e) A semialgebraic set with empty interior has dimension smaller than the ambient dimension, and the parametrizations of (d) give nullity by ball coverings. The zero set of a nonzero polynomial is semialgebraic and has empty interior, since a polynomial vanishing on an open set vanishes identically.
\end{proof}

The next lemma collects consequences for one variable. It is used for functions of a radius $r\downarrow0$.

\begin{lemma}[one-variable consequences]\label{lem:onevar}
\begin{enumerate}
\item[(a)] A semialgebraic set of positive radii that accumulates at $0$ contains an interval $(0,\epsilon)$.
\item[(b)] A semialgebraic function $h$ on an interval $(0,\epsilon)$ is smooth and monotone on a shorter interval $(0,\epsilon')$. Hence it has a limit in $[-\infty,\infty]$ as $r\downarrow0$.
\item[(c)] A positive semialgebraic function $h$ on $(0,\epsilon)$ satisfies $h(r)\asymp r^\nu$ as $r\downarrow0$ for some rational $\nu$ (power comparison). For such $h$ we have $rh'(r)/h(r)\to\nu$. If $h$ is bounded, then $rh'(r)\to0$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a), (b) follow from Lemma~\ref{lem:semialg}(a),(b) in one variable.

(c) The graph of $h$ has empty interior and is described by a Boolean combination of sign tests on finitely many nonzero polynomials. At every graph point some test polynomial must vanish, since otherwise the signs would persist on an open neighbourhood. Their product therefore gives a nonzero polynomial relation
\[
 \sum_{i,j} c_{ij}r^i h(r)^j=0 .
\]
Combine like terms and omit zero coefficients. Among the finitely many terms the largest absolute value is at most the sum of all the others. Thus the two largest absolute values are comparable, with ratio at most the number of terms minus one. Their indices can be fixed for all sufficiently small $r>0$ by breaking ties in a fixed order and using that semialgebraic subsets of the line are finite unions of intervals and points. The indices have distinct exponents of $h$, since distinct powers of $r$ alone cannot be comparable at zero. Dividing the two monomials gives the power comparison.

The function $rh'/h$ is semialgebraic and has a limit $\lambda\in[-\infty,\infty]$ by (b). Integration with respect to $\log r$ gives $\log h(r)=\lambda\log r+o(|\log r|)$ if $\lambda$ is finite, and a faster growth of $|\log h|$ if $\lambda$ is infinite. Since $\log h=\nu\log r+O(1)$, this forces $\lambda=\nu$. If $h$ is bounded, the limit $\lambda'$ of $rh'$ must be zero: otherwise $|h'|\ge c/r$ near $0$ and $h$ would be unbounded.
\end{proof}

\subsection{The gradient estimate on level sets}\label{sec:level}

\begin{lemma}[level estimate]\label{lem:level}
Let $L$ be a real polynomial on $\mathbb R^n$ and let $\mathcal K$ be a closed ball. Let $\ell_0<\ell_1$ be two values taken by $L$ on $\mathcal K$. There are $c>0$, $0\le\vartheta<1$ and $e_0>0$ such that
\[
 |\nabla L(x)|\ge c\,(L(x)-\ell_0)^\vartheta\qquad\text{for all }x\in\mathcal K\text{ with }0<L(x)-\ell_0<e_0 .
\]
The exponent $\vartheta$ may be increased, so one can take $\tfrac12<\vartheta<1$.
\end{lemma}

\begin{proof}
The ball is convex, hence connected, so all levels between $\ell_0$ and $\ell_1$ occur on it. For $0<r<\ell_1-\ell_0$ the level set $\{x\in\mathcal K:L(x)=\ell_0+r\}$ is nonempty and compact. Put $m(r)=\min\{|\nabla L(x)|:x\in\mathcal K,\ L(x)=\ell_0+r\}$. By Lemma~\ref{lem:semialg} the function $m$ is semialgebraic, and there is a semialgebraic choice $w(r)$ of minimizers. After decreasing the interval to $(0,r_*)$ the coordinates of $w$ are $C^1$ and monotone, so $\int_0^{r_*}|w'|\,dr<\infty$ by boundedness. Differentiating $L(w(r))=\ell_0+r$ gives
\[
 1=\langle\nabla L(w(r)),w'(r)\rangle\le |\nabla L(w(r))|\,|w'(r)|=m(r)|w'(r)|.
\]
Thus $m>0$ and $\int_0^{r_*}dr/m(r)\le\int_0^{r_*}|w'|\,dr<\infty$. By Lemma~\ref{lem:onevar}(c), $m(r)\asymp r^\vartheta$ for a rational $\vartheta$. Boundedness of $m$ gives $\vartheta\ge0$ and integrability of $1/m$ gives $\vartheta<1$. Since $(L(x)-\ell_0)^{\vartheta'}\le(L(x)-\ell_0)^{\vartheta}$ for $\vartheta'\ge\vartheta$ when $L(x)-\ell_0\le1$, the exponent may be increased.
\end{proof}

\begin{lemma}[finite length of descent sequences]\label{lem:finitelength}
Let $L$ be a real polynomial on $\mathbb R^n$ and let $x_k$ be a bounded sequence with $x_{k+1}=x_k-\eta_k\nabla L(x_k)$, $\eta_k>0$, satisfying
\[
 L(x_k)-L(x_{k+1})\ge\rho\,\eta_k\,a_k^2,\qquad a_k=|\nabla L(x_k)|,
\]
for a fixed $\rho>0$. Put $L_\infty=\lim L(x_k)$. If no iterate is stationary, then $e_k=L(x_k)-L_\infty>0$, and there are $c>0$, $0\le\vartheta<1$ with
\[
 e_k^{1-\vartheta}-e_{k+1}^{1-\vartheta}\ge c(1-\vartheta)\rho\,\eta_ka_k
\]
for all large $k$. Consequently $\sum_k\eta_ka_k<\infty$, the sequence converges to some $q$, and $|x_k-q|\le C'e_k^{1-\vartheta}$.
\end{lemma}

\begin{proof}
Since $L(x_k)$ decreases strictly ($a_k>0$), $e_k>0$. Let $\mathcal K$ be a closed ball containing the sequence. It contains a limit point of the sequence, at level $L_\infty$, and $x_1$ at level $L(x_1)>L_\infty$. Lemma~\ref{lem:level} with $\ell_0=L_\infty$ gives $a_k\ge ce_k^\vartheta$ for large $k$. Concavity of $s\mapsto s^{1-\vartheta}$ gives eventually
\[
 e_k^{1-\vartheta}-e_{k+1}^{1-\vartheta}
 \ge(1-\vartheta)e_k^{-\vartheta}(e_k-e_{k+1})
 \ge(1-\vartheta)e_k^{-\vartheta}\rho\eta_ka_k^2
 \ge c(1-\vartheta)\rho\eta_ka_k .
\]
Telescoping gives $\sum_{j\ge k}\eta_ja_j\le e_k^{1-\vartheta}/(c(1-\vartheta)\rho)$. Since $|x_{j+1}-x_j|=\eta_ja_j$, the sequence has finite length, converges to some $q$, and $|x_k-q|\le C'e_k^{1-\vartheta}$.
\end{proof}

\subsection{Measure facts}\label{sec:measure}

We use the following elementary facts about Lebesgue measure on $\mathbb R^n$.
\begin{enumerate}
\item[(M1)] If a map defined on a subset $E\subset\mathbb R^n$ with values in $\mathbb R^n$ is Lipschitz on $E$ (or Lipschitz on each set of a countable cover of $E$), then the image of a null subset of $E$ is null, by covering with small balls. A $C^1$ local diffeomorphism has a locally Lipschitz inverse, so the preimage of a null set under it is null.
\item[(M2)] Let $E\subset\mathbb R^j\times\mathbb R^{n-j}$ with $j\ge1$ be a Borel set such that for every $z\in\mathbb R^{n-j}$ the fibre $\{p:(p,z)\in E\}$ has at most one point. Then $E$ is null, by Fubini's theorem.
\end{enumerate}

\section{Coordinates near a critical point}\label{app:B}

We work in the active variables of Section~\ref{sec:active}, with the algebraic variables $C_1=\theta_1S^{1/2}$, $C_i=\theta_i$, the product $F=C_N\cdots C_1$, the reduced target $M$, the matrix $S$ and $\rho=\operatorname{rank}M$ defined there. Let $N\ge2$. In this appendix $T$ denotes the residual target defined in~\eqref{eq:block-form}; it has no other meaning here.

\subsection{Retained singular values}\label{sec:retained}

Let $q$ be a critical point of $L$, and work first in algebraic variables. Let $\Pi$ project orthogonally onto the image of $C_N\cdots C_2$ and $\Theta$ onto the row space of $C_{N-1}\cdots C_1$. The first and last partial derivatives at a critical point give
\[
 (C_N\cdots C_2)^T(F-M)=0,\qquad
 (F-M)(C_{N-1}\cdots C_1)^T=0.
\]
Since $\Pi F=F=F\Theta$, these equations yield $F=\Pi M=M\Theta$. In particular $M=0$ implies that every critical point minimizes. Also $\Pi MM^T=M\Theta M^T$ is symmetric, so $\Pi$ commutes with $MM^T$. On each positive eigenspace of $MM^T$ choose an orthonormal basis diagonalizing $\Pi$. Pair each vector $u$ there with $M^Tu/\sigma$ for eigenvalue $\sigma^2$, and complete on the null spaces. In these bases at the point in question
\begin{equation}\label{eq:block-form}
 F_*=\operatorname{diag}(\Lambda,0),\qquad
 M=\operatorname{diag}(\Lambda,T),\qquad T=\operatorname{diag}(D,0).
\end{equation}
Here $\Lambda=\operatorname{diag}(s_1,\ldots,s_h)$ lists the retained positive singular values, $h=\operatorname{rank}F_*$, and $D=\operatorname{diag}(t_1,\ldots,t_{\bar m})$ lists the omitted positive values, $\bar m=\rho-h$. Zero blocks may be rectangular. At a bad point $\bar m>0$. The same argument applies to any function $\tfrac12|\Psi-T|^2$ with $\Psi=X_N\cdots X_1$ a product of independent matrices, $N\ge2$: at a critical point $\Psi$ has singular values among the positive singular values of $T$, so that $\Psi=0$ or $|\Psi|\ge\min_jt_j$.

\subsection{Product coordinates}\label{sec:productcoords}

The following construction gives product coordinates for rectangular layers and arbitrary depth. Let the centre be a bad critical point $q$ in the form~\eqref{eq:block-form}. Write $b_0=n_0-h$ and $b_i=n_i-h$ for $i\ge1$. Suppose first $h>0$. Each prefix $\mathcal F_i=C_i\cdots C_1$ is injective on the retained input space at the centre, since the final product is injective there. At each hidden vertex choose an orthonormal basis starting with a basis of its image under the prefix. Each layer then takes the first $h$ coordinates isomorphically to the next first $h$ coordinates. All layer and prefix leading blocks are invertible and their lower left blocks vanish at the centre.

For any of these matrices $B$ write
\[
 B=\begin{pmatrix}I&0\\ \gamma_B&I\end{pmatrix}
 \begin{pmatrix}A_B&0\\0&\Delta_B\end{pmatrix}
 \begin{pmatrix}I&\beta_B\\0&I\end{pmatrix}.
\]
The coordinates are $A_B=B_{11}$, $\gamma_B=B_{21}A_B^{-1}$, $\beta_B=A_B^{-1}B_{12}$ and $\Delta_B=B_{22}-B_{21}A_B^{-1}B_{12}$. Use subscript $i$ for a layer $C_i$. In multiplying layer $i$ by $\mathcal F_{i-1}$ the inner triangular factors give
\[
 \begin{pmatrix}I+\beta_i\gamma&\beta_i\\ \gamma&I\end{pmatrix},
 \qquad \gamma=\gamma_{\mathcal F_{i-1}} .
\]
Its lower Schur complement is $I-\gamma(I+\beta_i\gamma)^{-1}\beta_i=(I+\gamma\beta_i)^{-1}$ by multiplication. All inverses exist near the centre since $\gamma=0$ there. Outer lower and upper unit triangular factors leave the complement unchanged, and the block diagonals multiply it on the left and right by their lower blocks, as follows by substitution in the formula for $\Delta_B$. Thus
\begin{equation}\label{eq:Xi}
 X_1=\Delta_1,\qquad X_i=\Delta_i(I+\gamma_{\mathcal F_{i-1}}\beta_i)^{-1}\quad(i>1),
 \qquad \Delta_F=\Psi=X_N\cdots X_1.
\end{equation}
The $X_i$ are independent matrix coordinates of sizes $b_i\times b_{i-1}$. In detail, retain as $z$ all $A_i,\beta_i,\gamma_i$ except $A_N,\beta_1,\gamma_N$, replacing those three by
\[
 u=(u_{11},u_{12},u_{21})=(F_{11}-\Lambda,F_{12},F_{21}).
\]
Starting with $\Delta_1=X_1$, recover $\Delta_i=X_i(I+\gamma_{\mathcal F_{i-1}}\beta_i)$ in order. The rightmost upper triangular factor containing $\beta_1$ leaves the first $h$ columns unchanged, so the prefix slopes used here are known without it. Neither $A_N$ nor $\gamma_N$ occurs in them. Now
\[
 F_{11}=A_N(I+\beta_N\gamma_{\mathcal F_{N-1}})A_{\mathcal F_{N-1}}
\]
determines $A_N$. With the two outer triangular factors removed let the resulting product be $F^0$. Then $F^0_{11}=F_{11}$ and
\[
 F_{12}=F^0_{12}+F_{11}\beta_1,\qquad
 F_{21}=F^0_{21}+\gamma_N F_{11}
\]
determine the remaining coordinates. This proves rational local invertibility. It gives the identity
\begin{equation}\label{eq:loss-chart}
 L-c_X=\tfrac12|u|^2+\tfrac12|\Psi+w(u)-T|^2,\qquad
 w(u)=u_{21}(\Lambda+u_{11})^{-1}u_{12}.
\end{equation}
For $h=0$ take $X_i=C_i$ in the chosen bases and omit $u,z,w$.

\subsection{The slice at tied singular values}\label{sec:slice}

At the centre $u=0$, $\Psi=0$. Since $Dw(0)=0$, the $u$ Hessian consists of individual squares and the forms
\begin{equation}\label{eq:pairforms}
 x^2+y^2-2(t_j/s_i)xy,\qquad x=(u_{21})_{ji},\quad y=(u_{12})_{ij}.
\end{equation}
Indeed the quadratic contribution from the target is $-\langle T,u_{21}\Lambda^{-1}u_{12}\rangle$ in the loss. A pair with $t_j>s_i$ gives a strict saddle. At a bad point with positive semidefinite Hessian, therefore, all retained values dominate all omitted ones. If $h=R_*$ the minimum formula~\eqref{eq:minval} would give equality with the minimum. Thus $h<R_*$ and every $b_i$ is positive. (Here $b_i>0$ for $1\le i\le N-1$ because $h<R_*\le d_i$, and $b_0,b_N>0$ because $h<\rho\le\min(d,d_N)$.)

From here on the centre is a bad critical point whose Hessian is positive semidefinite, so $\bar m>0$ and every $b_i>0$. For each tie $t_j=s_i$ impose $x+y=0$ and use the induced Euclidean structure on this subspace of $u$. Introduce one parameter $\theta_{ji}$ for each such pair. On the input and output spaces separately form skew matrices $B_{\rm in},B_{\rm out}$ with entries $(h+j,i)$ equal to $\theta_{ji}$, opposite entries $-\theta_{ji}$ and all others zero. Put
\[
 O(B)=(I+B/2)(I-B/2)^{-1}.
\]
These matrices are orthogonal, with differential $B$ at zero in direction $B$. Since $B_{\rm out}M=MB_{\rm in}$, the corresponding $O_{\rm out},O_{\rm in}$ satisfy $O_{\rm out}MO_{\rm in}^T=M$. From a point of the slice form the tuple with last factor $O_{\rm out}C_N$ and first factor $C_1 O_{\rm in}^T$, leaving the others unchanged. This preserves the algebraic loss. Its product variation at the centre is $B_{\rm out}F_*-F_*B_{\rm in}$, giving $s_i\theta_{ji}$ in both entries of each tied pair. Thus the missing half-sums have an invertible diagonal derivative in the new parameters. The slice tangent space is exactly the kernel of their differential. The inverse function theorem now gives coordinates with $\theta_{ji}$ adjoined to $z$. The loss formula~\eqref{eq:loss-chart} uses the slice representative. (The symbol $\theta_{ji}$ with two indices is used only here; it is not a component of the active tuple.)

These charts are Nash. The parametrizations are rational on small boxes, and the graph of a local inverse is obtained by interchanging coordinates on such a graph. The resulting metric is the one in Section~\ref{sec:active} with all basis changes, rotations and the first-layer transformation included in $\chi$. No invariance of this metric under the slice rotations is required.

The restricted $u$ Hessian is positive definite at the centre and uniformly so after shrinking. Since $L_u(0,z,X_1,\ldots,X_N)=0$ identically, integration of $L_{uu}$ on the segment from $0$ to $u$ gives $\langle L_u,u\rangle\ge c|u|^2$ for some $c>0$. Every nearby critical point has $u=0$, and its residual tuple is critical for $\tfrac12|\Psi-T|^2$. The endpoint argument of Section~\ref{sec:retained} with $T$ in place of $M$ gives either $\Psi=0$ or $|\Psi|\ge\min_jt_j$. Shrinking excludes the latter. In particular all these critical points have $u=0$, $\Psi=0$ and the same loss.

\subsection{The residual function and positive semidefinite critical points}\label{sec:residual}

Use the block notation
\begin{equation}\label{eq:blocks}
 X_1=[A\ P],\qquad X_N=\begin{pmatrix}J\\H\end{pmatrix},\qquad
 K=X_{N-1}\cdots X_2,\qquad
 f_0=\tfrac12|X_N K X_1|^2-\operatorname{tr}(ADJK).
\end{equation}
Here $A$ has $\bar m$ columns and $J$ has $\bar m$ rows. The remaining columns and rows correspond to null spaces of $T$. At $u=0$ the excess of $L$ over the central value is $f_0$. Indeed $\tfrac12|\Psi-T|^2=\tfrac12|\Psi|^2-\langle\Psi,T\rangle+\tfrac12|D|^2$ and $\langle\Psi,T\rangle=\operatorname{tr}(DJKA)$. The variables $(z,X_1,\ldots,X_N)$ are called the \emph{raw variables} of $f_0$, and $f_0$ does not depend on $z$. Write
\[
 L_i=X_{N-1}\cdots X_{i+1},\qquad R_i=X_{i-1}\cdots X_2,\qquad
 K_i[B]=L_i B R_i,\quad 2\le i\le N-1,
\]
using identity empty products. For $N=2$ we have $K=I_{b_1}$. Write $K_{ij}$ for replacement of two distinct slots by their variations. (The symbols $A,P,J,H,K,L_i,R_i$ have this meaning in Appendices~\ref{app:B} to~\ref{app:H}, with $L_i$ and $R_i$ used only in this appendix and in Appendix~\ref{app:F}.)

\begin{lemma}\label{lem:psd}
In this chart, centred at a bad critical point, the critical points near the centre with positive semidefinite Hessian are given by $u=0$ and
\begin{equation}\label{eq:psd}
 K=0,\qquad J K_i=0,\qquad K_i A=0,\qquad
 \operatorname{tr}(ADJ K_{ij})=0
\end{equation}
for all variations. At such points the quadratic form of $D^2 f_0$ is $|H\,dK\,P|^2$.
\end{lemma}

\begin{proof}
At such a critical point $u=0$ and $\Psi=0$ by Section~\ref{sec:slice}. In variations $j$ of $J$ and $a_1$ of $A$ the Hessian is
\[
 |jKX_1|^2+|X_N K a_1|^2-2\langle D,jK a_1\rangle .
\]
Indeed the endpoint equations $(X_NK)^T(\Psi-T)=0$ and $(\Psi-T)(KX_1)^T=0$, with $\Psi=0$, give $JK=0$ and $KA=0$ by invertibility of $D$. Thus the two first product variations vanish on the leading rectangle, the only block where their supports could intersect.

Let $\mathcal Q$ denote the Hessian form of $f_0$ at the point, restricted to variations, and $\mathcal Q(\cdot,\cdot)$ its bilinear form. Since $\mathcal Q\ge0$, a variation $\upsilon$ with $\mathcal Q(\upsilon,\upsilon)=0$ satisfies $\mathcal Q(\upsilon,\omega)=0$ for every $\omega$: the polynomial $s\mapsto\mathcal Q(\upsilon+s\omega,\upsilon+s\omega)=2s\mathcal Q(\upsilon,\omega)+s^2\mathcal Q(\omega,\omega)\ge0$ for all real $s$ forces $\mathcal Q(\upsilon,\omega)=0$.

\emph{Step 1: $K=0$.} Fix a row index $\varrho\le\bar m$ and a row vector $\mathsf l$ of length $b_{N-1}$. Let $j=e_\varrho\mathsf l$ (only row $\varrho$ nonzero) and suppose $\mathsf l KX_1=0$. Then $jKX_1=0$, so $\mathcal Q((j,0),(j,0))=|jKX_1|^2=0$. For every $a_1=ve_\varrho^T$ (with $v\in\mathbb R^{b_1}$) the bilinear pairing is
\[
 \mathcal Q((j,0),(0,a_1))=\langle jKX_1,X_NKa_1\rangle-\langle D,jKa_1\rangle=-D_{\varrho\varrho}\,\mathsf l Kv ,
\]
because the first term vanishes. Hence $\mathsf l Kv=0$ for all $v$, that is $\mathsf l K=0$. So $\mathsf l KX_1=0$ implies $\mathsf l K=0$, which says that $KX_1$ and $K$ have the same left kernel, so $\operatorname{im}(KX_1)=\operatorname{im}K$. From $\Psi=X_N(KX_1)=0$ the matrix $X_N$ vanishes on $\operatorname{im}(KX_1)=\operatorname{im}K$, so $X_NK=0$. Now $\mathcal Q((0,a_1),(0,a_1))=|X_NKa_1|^2=0$ for every $a_1$, so $(0,a_1)$ pairs to zero with every $(j,0)$; the Gram term $\langle jKX_1,X_NKa_1\rangle$ is zero because $X_NK=0$, hence $\langle D,jKa_1\rangle=0$ for all $j,a_1$. With $j=e_\varrho\mathsf l$, $a_1=ve_\varrho^T$ this gives $D_{\varrho\varrho}\,\mathsf l Kv=0$ for all $\mathsf l,v$, and $D_{\varrho\varrho}>0$, so $K=0$.

\emph{Step 2: $JK_i=0$, $K_iA=0$.} Let $\delta$ vary slot $i$. Since $K=0$ we have $jKX_1=0$ and $X_NKa_1=0$, so the endpoint variations $(j,0)$, $(0,a_1)$ have zero pure value and pair to zero with $\delta$. The pairing of $(j,0)$ with $\delta$ is $\langle jKX_1,X_NK_i[\delta]X_1\rangle-\operatorname{tr}(ADjK_i[\delta])=-\operatorname{tr}(K_i[\delta]AD\,j)$, which vanishes for all $j$, so $K_i[\delta]AD=0$ and $K_i[\delta]A=0$. In the same way $\operatorname{tr}(a_1DJK_i[\delta])=0$ for all $a_1$ gives $DJK_i[\delta]=0$, so $JK_i[\delta]=0$.

\emph{Step 3: $\operatorname{tr}(ADJK_{ii'})=0$, $i<i'$.} Here a \emph{slot differential} means the linear map $B\mapsto K_i[B]=L_iBR_i$. If $K_i\equiv0$, then the variation $\delta_i$ of slot $i$ has $d\Psi=X_NK_i[\delta_i]X_1=0$ and no second derivative of $\operatorname{tr}(ADJK)$ in the single slot $i$ ($K$ is linear in each slot), so $\mathcal Q(\delta_i,\delta_i)=0$; therefore $0=\mathcal Q(\delta_i,\delta_{i'})=\langle d\Psi_i,d\Psi_{i'}\rangle-\operatorname{tr}(ADJK_{ii'}[\delta_i,\delta_{i'}])=-\operatorname{tr}(ADJK_{ii'}[\delta_i,\delta_{i'}])$. The same holds if $K_{i'}\equiv0$. If neither is identically zero, then $L_i\ne0$ and $R_i\ne0$. Step 2 gives $L_iBR_iA=0$ for all $B$; choosing $B$ that maps a nonzero column of $R_iA$ to a vector outside $\ker L_i$ shows $R_iA=0$. As $K_{ii'}[\delta_i,\delta_{i'}]=L_{i'}\delta_{i'}\,(X_{i'-1}\cdots X_{i+1})\,\delta_i\,R_i$, we get $K_{ii'}[\delta_i,\delta_{i'}]A=0$ and $\operatorname{tr}(ADJK_{ii'})=\operatorname{tr}(DJ\,K_{ii'}A)=0$.

Conversely the identities give zero product, zero trace differential and zero trace Hessian. Only the squared norm of the product differential remains, supported on the lower right block $H\,dK\,P$. The $u$ block is positive definite with zero mixed derivatives on $u=0$, and $z$ is passive. This proves the assertion.
\end{proof}

For $N=2$ this would force $I_{b_1}=0$ with $b_1>0$. Thus every bad critical point at depth two is a strict saddle.

\subsection{Elimination of the positive middle block}\label{sec:elim}

Consider a chart at a bad point with positive semidefinite Hessian, as above, with centre $q_c$. In the Euclidean direct sum of the middle slots take $y$ along the orthogonal complement of the kernel of
\[
 (\delta X_i)_{2\le i<N}\longmapsto H\sum_i K_i[\delta X_i]P
\]
at the centre, using translated orthonormal coordinates. Let $b$ consist of the remaining middle coordinates, both endpoints and $z$. By Lemma~\ref{lem:psd} the $yy$ block of $D^2 f_0$ is positive definite, and the $bb$ and mixed blocks are zero at the centre. If the complement is empty omit $y$ and all terms involving it. Otherwise the implicit function theorem gives a unique nearby solution $y=y_*(b)$ of $(f_0)_y=0$. Its graph in a small product box is defined by this polynomial equation and the box inequalities. Thus $y_*$ is Nash. Write the blocks of the raw Hessian of $f_0$ in $(b,y)$ on this graph as
\[
 \begin{pmatrix}B_0&C_0\\C_0^T&A_0\end{pmatrix},\qquad A_0\ge cI .
\]
Here and below the raw Hessian includes passive zero rows when needed. (The matrices $B_0,C_0,A_0$ are used only in this subsection.) For $f(b)=f_0(b,y_*(b))$ differentiation gives
\[
 Dy_*=-A_0^{-1}C_0^T,\quad g=(f_0)_b,\qquad
 \mathcal H=B_0-C_0 A_0^{-1}C_0^T.
\]
In particular for variations $(w,l)$ the raw quadratic form is
\begin{equation}\label{eq:squarecompletion}
 \mathcal H[w,w]+\langle A_0(l-Dy_*w),l-Dy_*w\rangle .
\end{equation}
At the centre $Dy_*=0$ and $\mathcal H=0$. Here $g=\nabla f$ and $\mathcal H=D^2f$ at points of the graph. Put $\iota(b)=(b,y_*(b))$, so that $f=f_0\circ\iota$.

Use fast variables $\xi=(u,y-y_*(b))$. On $\xi=0$ the two fast partials vanish, by Section~\ref{sec:slice} and the graph equation. The fast Hessian there has positive definite diagonal blocks $L_{uu},A_0$ and zero cross block, hence remains positive definite nearby. The reduced function is exactly $f$ after subtracting the central value. The coordinate map and its inverse are Nash and the physical metric pulls back as in Section~\ref{sec:active}. The set $\xi=0$ is the \emph{section}, with slow coordinate $b$ and physical parametrization $\phi(b)$, the image of $\iota(b)$ under the chart. Every nearby critical point lies on this section. Its full Hessian rank equals $\dim\xi+\operatorname{rank}\mathcal H$, since mixed fast and slow derivatives vanish there. Accordingly every such point of the central full Hessian rank has $g=\mathcal H=0$, that is $Df=D^2f=0$. At each such point the tangent lift $D\iota$ maps onto the kernel of the raw Hessian. Indeed $\mathcal H=0$ there, so by~\eqref{eq:squarecompletion} the raw Hessian kernel is $\{(w,Dy_*w)\}$. These assertions hold at every such critical point in the box, which need not be the chart centre.

\begin{lemma}\label{lem:nonconst}
The reduced function $f$ is nonconstant on every sufficiently small connected box about the centre.
\end{lemma}

\begin{proof}
Constancy makes the entire section critical with positive semidefinite Hessian by the fast and slow splitting. Without $y$, Lemma~\ref{lem:psd} makes $K=0$ on an open set of middle matrices. This is impossible for a polynomial product through positive widths, since each factor can send the first coordinate vector to the next first coordinate vector. With $y$, some $K_i$ is a nonzero linear map of its variation at the centre. Thus both $L_i$ and $R_i$ are nonzero and remain so locally. On the section $L_i B R_i A=0$ for all $B$, forcing $R_i A=0$ by mapping any nonzero column to a vector outside $\ker L_i$. Differentiate this identity at the centre in an arbitrary $A$ direction. The middle matrices have zero derivative there in this direction since $Dy_*=0$. Thus $R_i\delta A=0$ for all $\delta A$, impossible since $\bar m>0$ and $R_i\ne0$.
\end{proof}

\section{Step sizes, convergence to critical points, and measure}\label{app:C}

This appendix collects the parts of the argument that do not depend on the nature of the bad critical limit: the uniform bounds for the two step hypotheses of Section~\ref{sec:setting}, convergence to critical points, the pullback of null sets, and the exclusion of strict saddles. We use the active variables of Appendix~\ref{app:A}. Let $N\ge2$ unless stated otherwise. Steps are numbered from one, $\eta=\eta_k$ at iteration $k$, $+$ denotes the next iterate and $t_k=\sum_{j<k}\eta_j$. We write $\theta^{(k)}$ for the $k$th iterate when the index is needed, and $\theta^+=\theta-\eta\nabla L(\theta)$. The two hypotheses on the steps are $\HL$ and $\HI$ of Section~\ref{sec:setting}.

For a start with $\sum_k\eta_k=\infty$ the elapsed time $t_k$ tends to infinity. We may restart time at any tail, numbering its first point zero. For $c>0$ and $0<\eta\le\bar\eta$,
\begin{equation}\label{eq:logbound}
 \log(1+c\eta)\ge c\eta/(1+c\bar\eta).
\end{equation}
Hence products of $1+c\eta_k$ diverge when $\sum_k\eta_k=\infty$. Products of nonnegative factors $1-c\eta_k$ from $j$ through $k-1$ are at most $\exp(-c(t_k-t_j))$. If $b_k\ge0$ and $b_{k+1}\le(1-c\eta_k)b_k$, then $\sum_{j\ge k}\eta_jb_j\le b_k/c$ by telescoping.

\subsection{Bounds under the small-step hypothesis}\label{sec:boundsL}

Assume $\HL$ at depth $N\ge2$, so $X$ has full row rank and $U$ is an orthogonal matrix. If $L_{\mathcal B}=0$, all starts in $\mathcal B$ are stationary global minimizers, since $L\ge0$. A single start with $L=0$ is a stationary global minimizer as well. So let $L_{\mathcal B}>0$ and put $\bar\eta$ equal to the right side of~\eqref{eq:L}. Then
\[
 \bar\eta B_\delta=2-\frac{8L_{\mathcal B}}{4L_{\mathcal B}+(1-\alpha)\delta B_\delta}<2 .
\]
We use Theorem 2.4 and Proposition 3.4 of~\cite{NRT} under precisely the full row rank, balance and schedule assumptions of $\HL$. The right side of (2.8) of~\cite{NRT} is computed from the starting loss. It decreases when this loss or $B_\delta$ increases, and $B_\delta$ increases with $M_{\mathcal B}$. So~\eqref{eq:L} implies (2.8) of~\cite{NRT} for every start in $\mathcal B$. Thus the iterates are bounded, converge to a critical point and satisfy $\|\theta_j^{(k)}\|^2\le K_{\mathcal B}$. The proof of Proposition 3.4 of~\cite{NRT}, in the estimates from (3.15) to (3.18), shows moreover that $\|D^2L\|\le B_\delta$ on every step segment and that the loss drop is at least $(1-\eta B_\delta/2)\eta|\nabla L|^2$. The active transformation is orthogonal here, so these statements hold for the active tuple. At each possible limit $q$ we have $\bar\eta\|D^2L(q)\|<2$ by continuity. For $N=1$ the constant Hessian has norm $\|X\|^2\le B_\delta/(2\mathrm eN)$, which gives the same estimates on the Hessian and the loss drop directly; convergence in this case follows in Section~\ref{sec:lowdepth}.

In this setting $0<\eta_k\le\bar\eta$, and $t_k\to\infty$, for constant steps and by harmonic divergence when $\eta_k\ge C/k$. The arguments below use only $\sum_k\eta_k=\infty$; the other assumptions on the schedule are those of~\cite{NRT}.

\subsection{Bounds for arbitrary data}\label{sec:boundsinf}

We may assume $\mathcal B$ nonempty and $d>0$. Take $T_0\ge1$ bounding the norm of the starting tuples in $\mathcal B$. Define
\begin{equation}\label{eq:constants}
 \varsigma=\|S^{1/2}\|,\quad E_0=1+c_X+\tfrac12(\varsigma T_0^N+|M|)^2,\quad
 \varpi=2T_0^2+1,\quad J_0=(\sqrt{2E_0}+|M|)\|S^{-1/2}\|.
\end{equation}
With $n_0=d$ and $n_i=d_i$ for $i>0$, set
\[
 R_0=1+\left[(J_0^{2/N}+2(N-1)\varpi)
                 \sum_{i=1}^N\min(n_{i-1},n_i)\right]^{1/2},\qquad T_1=R_0+1 .
\]
Finally put
\[
 \begin{gathered}
 C_0=\varsigma T_1^N+|M|,\quad C_1=N\varsigma T_1^{N-1},\quad C_2=N(N-1)\varsigma T_1^{N-2},\\
 G_0=1+C_0C_1,\quad H_1=1+C_1^2+C_0C_2,
 \end{gathered}
\]
\begin{equation}\label{eq:eta0}
 \boxed{\displaystyle\eta_0(\mathcal B)=\min\{1/G_0,\ 1/(2H_1),\ 1/(2E_0)\}.}
\end{equation}
This is the bound of Theorem~\ref{thm:arbitrary}. (These constants are used only in this subsection.) Set $\bar\eta=\eta_0(\mathcal B)$ and let $\Omega_i=\theta_{i+1}^T\theta_{i+1}-\theta_i\theta_i^T$ for $1\le i<N$ be the balance matrices. Initially $L\le E_0-1$ and $|\Omega_i|\le|\theta|^2\le\varpi-1$. We first bound the region
\[
 L\le E_0,\qquad |\Omega_i|\le\varpi .
\]
In it $\|\theta_N\cdots\theta_1\|\le J_0$, because $|F-M|\le\sqrt{2E_0}$ and $F=\theta_N\cdots\theta_1S^{1/2}$. Start with a unit top right singular vector of $\theta_1$ and normalize after each multiplication. If a unit input $z$ gives $\theta_iz=hy$ with $h>0$ and $|y|=1$, then
\[
 |\theta_{i+1}y|^2\ge |\theta_i^T y|^2-\varpi\ge h^2-\varpi,
\]
since $|\theta_i^Ty|\ge\langle\theta_i^Ty,z\rangle=h$ and $y^T\Omega_iy\ge-\varpi$. If $\|\theta_1\|^2>(N-1)\varpi$, all gains are therefore positive and their product is at least $(\|\theta_1\|^2-(N-1)\varpi)^{N/2}$. In all cases $\|\theta_1\|^2\le J_0^{2/N}+(N-1)\varpi$. Since $\|\theta_{i+1}\|^2\le\|\theta_i\|^2+\varpi$ and $|\theta_i|^2\le\min(n_{i-1},n_i)\|\theta_i\|^2$, we obtain $|\theta|\le R_0$.

On $|\theta|\le T_1$ the residual $F-M$ has norm at most $C_0$. Replacing one or two distinct factors by unit variations in all possible orders gives derivative bounds $C_1,C_2$ for $F$. Thus $|\nabla L|\le G_0$ and $\|D^2L\|\le H_1$. From the region above, $\eta G_0<1$ keeps the segment of a step in the ball $|\theta|\le T_1$. Taylor's inequality gives a loss drop at least $(1-\eta H_1/2)\eta|\nabla L|^2$, with $\bar\eta H_1\le1/2$.

In both settings, writing $a=|\nabla L|$, we have
\begin{equation}\label{eq:descent}
 L-L^+\ge \rho\eta a^2,\qquad
 \rho=1-\bar\eta B_\delta/2>0\ \text{under }\HL,\quad
 \rho=1/2\ \text{under }\HI .
\end{equation}
For $\HI$ this holds so far for steps starting in the region. To prove invariance, write $g_i=\nabla_{\theta_i}L$. The variation $(\delta\theta_i,\delta\theta_{i+1})=(A\theta_i,-\theta_{i+1}A)$ preserves the product to first order for every $A$, so $g_i\theta_i^T=\theta_{i+1}^Tg_{i+1}$. Expansion gives exactly
\[
 \Delta\Omega_i=\eta^2(g_{i+1}^T g_{i+1}-g_i g_i^T),
\]
where $\Delta$ denotes next minus current. Including the new step, the sum of norms of these changes for each $i$ is at most $\sum\eta_k^2 a_k^2\le2E_0\max\eta_k<1$, with sum and maximum over the finite prefix, by~\eqref{eq:descent}. This proves invariance by induction and gives $\bar\eta\|D^2L(q)\|<2$ at all limit points, since $\bar\eta H_1\le1/2$.

\subsection{Convergence to critical points}\label{sec:convcrit}

\begin{proposition}\label{prop:convergence}
Assume $\HL$ with $N\ge2$, or $\HI$ with any $N\ge1$. Then for every start in $\mathcal B$ the iterates are bounded, satisfy~\eqref{eq:descent}, have finite length $\sum_k|\theta^{(k+1)}-\theta^{(k)}|<\infty$ and converge to a critical point $q$, with $\bar\eta\|D^2L(q)\|<2$. If no iterate is stationary, then with $e_k=L(\theta^{(k)})-L(q)>0$ there are $C'>0$ and $0\le\vartheta<1$ with
\begin{equation}\label{eq:rate}
 r_k=|\theta^{(k)}-q|\le C'e_k^{1-\vartheta}.
\end{equation}
\end{proposition}

\begin{proof}
Boundedness, \eqref{eq:descent} and $\bar\eta\|D^2L(q)\|<2$ were shown above in both settings ($\HI$ gives boundedness from the region bound). A stationary iterate ends the argument. Otherwise Lemma~\ref{lem:finitelength} applies to the bounded polynomial descent sequence~\eqref{eq:descent}: the iterates have finite length, converge to some $q$, and~\eqref{eq:rate} holds. A nonzero limiting gradient would contradict finite length since $t_k\to\infty$. Hence $q$ is critical. Finite length means $\sum_k\eta_k|\nabla L(\theta^{(k)})|<\infty$.
\end{proof}

This proves the convergence assertion of Theorem~\ref{thm:arbitrary}.

\subsection{A spectral estimate, measure and strict saddles}\label{sec:measuresaddles}

One spectral estimate will be useful throughout. Let $\mathsf B$ be a symmetric matrix with $\bar\eta\|\mathsf B\|<2$. If $\mathsf B$ has a positive eigenvalue, let $\lambda_{\mathsf B}>0$ be the smaller of its least positive eigenvalue and $2/\bar\eta-\lambda_{\max}(\mathsf B)$. For every eigenvalue $\mu>0$ of $\mathsf B$ and $0<\eta\le\bar\eta$,
\begin{equation}\label{eq:S}
 |1-\eta\mu|=1-\eta\min\{\mu,2/\eta-\mu\}\le1-\lambda_{\mathsf B}\eta .
\end{equation}
This bounds the operator norm of $I-\eta\mathsf B$ on the span of the eigenvectors with positive eigenvalues, even when some multipliers are negative. On the kernel of $\mathsf B$ the factor is $1$. Negative eigenvalues are allowed, and the estimate says nothing about them.

\begin{lemma}\label{lem:pullback}
Assume $\HL$ or $\HI$ with $N\ge2$. Null sets pull back to null sets by every finite number of steps. The starts in $\mathcal B$ that converge to critical points with a negative Hessian eigenvalue form a null set. Stationary iterates occur only for a null set of starts.
\end{lemma}

\begin{proof}
Consider one step $\Phi_k(\theta)=\theta-\eta_k\nabla L(\theta)$ in active space. The determinant of $D\Phi_k=I-\eta_kD^2L$ is a polynomial. It is not the zero polynomial: For $N\ge3$ its value at zero is one, since the nonconstant terms of the loss have degrees $N$ and $2N$ when present. For $\HI$ its value at zero is nonzero at every depth by $\bar\eta H_1\le1/2$. For $\HL$ at depth two, the Hessian at zero has quadratic form $-2\langle Y,V_2V_1Z\rangle$ on variations $V_1,V_2$. Its norm is at most $\|ZY^T\|=\|XY^T\|$ by $2|V_1||V_2|\le |V_1|^2+|V_2|^2$. Thus $\bar\eta\|D^2L(0)\|\le1/\sqrt{\mathrm e}<1$ by the second term of $B_\delta$, which for $N=2$ equals $2\sqrt{\mathrm e}\|XY^T\|$. In every case the determinant zero set is null by Lemma~\ref{lem:semialg}(e). On the regular set use a countable cover by inverse function charts. The inverses are locally Lipschitz and preserve nullity by~(M1). Iteration proves that null sets pull back to null sets under finite compositions of steps. Stationary iterates: the active polynomial is nonconstant, so the stationary set is null by Section~\ref{sec:active}, and its pullbacks are null.

At a possible critical limit $q$ with negative eigenvalues split differences $(p,z)$ into the negative Hessian space and its orthogonal complement. Choose $c>0$ with negative eigenvalues at most $-3c$. On the complement the linear step $I-\eta D^2L(q)$ at the limit has norm at most one by~\eqref{eq:S} on positive eigenvalues and is the identity on the kernel. In a convex ball about $q$ with Hessian error less than $c/2$, integration of the step derivative on a chord with $|z|\le |p|$ gives
\[
 |p^+|\ge(1+2c\eta)|p|,\qquad |z^+|\le(1+c\eta)|p|.
\]
The error is at most $\eta c\sqrt2|p|/2$. The cone is invariant and the product of the expansion factors diverges by~\eqref{eq:logbound}. At each fixed entry time two distinct points with equal complementary coordinates therefore cannot both stay forever in this ball. The confined set is Borel by continuity of finite compositions and null by~(M2). A countable subcover of the possible limits and pullback from each integer entry time prove the assertion. The possible limits are the critical points with a negative Hessian eigenvalue and $\bar\eta\|D^2L\|<2$.
\end{proof}

\subsection{Depth one, the zero target and depth two}\label{sec:lowdepth}

For $N=1$ the active error $\theta_1-MS^{-1/2}$ is multiplied on the right by $I-\eta S$ in each step. Here $D^2L$ is the constant matrix built from $S$, and $\bar\eta\|S\|<2$ by the Hessian bounds of Sections~\ref{sec:boundsL} and~\ref{sec:boundsinf}. By~\eqref{eq:S} the norm of the error is bounded by the initial norm times $\exp(-\lambda_St_k)$. Every start converges to a minimizer.

For $N\ge2$ write $C_1'=\theta_1S^{1/2}$ and $C_i'=\theta_i$ for $i>1$. At criticality the first and last factor equations give $F=\Pi M=M\Theta$, with $\Pi$ the image projection of $C_N'\cdots C_2'$ and $\Theta$ the row projection of $C_{N-1}'\cdots C_1'$ (Section~\ref{sec:retained}). Thus $M=0$ gives only global minima at critical points.

Call a nonglobal critical point bad. By the singular value and block coordinates of Section~\ref{sec:retained}, a bad point with positive semidefinite Hessian retains $h=\operatorname{rank}F<R_*$ positive singular values, as shown in Section~\ref{sec:slice}. Every residual width $b_i=n_i-h$ is positive. For $N=2$ the residual middle product is $I_{b_1}$, whereas Lemma~\ref{lem:psd} forces it to vanish. Thus all bad points at depth two are strict saddles, covered by Lemma~\ref{lem:pullback}.

\section{A discrete secant theorem}\label{app:D}

This appendix proves Theorem~\ref{thm:direction}. The function $L$ is any real polynomial on a finite-dimensional Euclidean space. In this appendix $a_k$, $e_k$, $r_k$ and $u_k$ are defined as in the statement below, and constants $c,C$ may change from line to line. The letters $P_0,b_0,b,d,\varsigma,\varkappa,\Gamma,\ell,\mathsf t,\mathsf h,E,I$ have local meanings here, and $t$ is a level in the proof of~\eqref{eq:lojasiewicz-local}. In Section~\ref{sec:increments} the letters $b,d$ are norms of projections, afterwards $b=ra/e$. Some of these letters are used with other local meanings in Appendices~\ref{app:C}, \ref{app:G} and~\ref{app:H}.

\begin{apptheorem}[restatement of Theorem~\ref{thm:direction}, with additional conclusions]\label{thm:secant}
Let $L$ be a real polynomial on a finite-dimensional Euclidean space and $x^+=x-\eta\nabla L(x)$ with $0<\eta=\eta_k\le\bar\eta<\infty$ and $t_k=\sum_{j<k}\eta_j\to\infty$. Suppose $x_k\to q$, no iterate is stationary, $\bar\eta\|D^2L(q)\|<2$ and
\[
 a_k=|\nabla L(x_k)|=o(r_k),\qquad r_k=|x_k-q|.
\]
Then $e_k=L(x_k)-L(q)>0$ eventually. For some rational $p>2$, $l>0$ and unit vector $u_*$,
\[
 u_k=(x_k-q)/r_k\longrightarrow u_*,\qquad
 \sum_k|u_{k+1}-u_k|<\infty,\qquad
 e_k\sim l r_k^p,\qquad t_k\asymp r_k^{2-p}.
\]
Moreover $a_k^2=o(e_k)$ and, writing $\tau=-\log e$ on the tail, for every $\epsilon>0$
\begin{equation}\label{eq:sub4}
 \sum_{\{k:\ |r_k\nabla L(x_k)/e_k-pu_*|>\epsilon\}}\Delta\tau_k<\infty .
\end{equation}
In particular there is a subsequence with $a_k\sim p e_k/r_k$, called the \emph{radial indices}. Moreover $H_0u_*=0$ with $H_0=D^2L(q)$.
\end{apptheorem}

\begin{proof}
Since $a=o(r)$, $\nabla L(q)=0$. In a ball about $q$ we have $\bar\eta\|D^2L\|\le\gamma<2$. Eventually the segments lie there, so Taylor's inequality gives
\begin{equation}\label{eq:descent-local}
 L-L^+\ge\rho\eta a^2\qquad\text{with }\rho=1-\gamma/2>0,
\end{equation}
and $e>0$ since no iterate is stationary. By Lemma~\ref{lem:finitelength}, applied to the tail on which~\eqref{eq:descent-local} holds, $r_k\le C e_k^{1-\vartheta}$ for some $0\le\vartheta<1$. Hence $e\ge c r^{P_0}$ for an integer $P_0>2$ with $P_0\ge1/(1-\vartheta)$, as soon as $r<1$.

\subsection{Accuracy of the increments}\label{sec:increments}

Write $g=\nabla L(x)$ and $H_0=D^2L(q)$. Since $a=o(r)$,
\begin{equation}\label{eq:increments}
 r^+/r=1+o(\eta),\qquad
 g^+=(I-\eta H_0)g+O(\eta r a).
\end{equation}
The second estimate follows by integration along the segment, where $D^2L=H_0+O(r)$. Here and below $o(\eta)$ denotes $\eta$ times a quantity tending to zero as $k\to\infty$.

We show that $g/a$ approaches the kernel of $H_0$ in distance. The following two comparisons are made only when the spectral space being tested is nonempty. Fix $s>0$.

First let $b$ be the norm of the negative projection of $g$ and $d$ the norm of the remaining projection. Let $\lambda>0$ be the least absolute value of a negative eigenvalue. Then~\eqref{eq:increments}, with~\eqref{eq:S} for the positive eigenvalues, gives
\[
 b^+\ge(1+\lambda\eta)b-C\eta r a,\qquad d^+\le d+C\eta r a .
\]
On $b\ge s d$ we have $a\le(1+1/s)b$, so late in the sequence
\[
 b^+-s d^+\ge b-s d+\lambda\eta b/2,\qquad b^+\ge(1+\lambda\eta/2)b.
\]
Entry into this region would imply growth of $b$ without bound by~\eqref{eq:logbound}, contradicting $a\to0$. Varying $s$ gives $b=o(a)$.

Now let $b$ be the norm of the positive projection and $d$ the norm of the nonpositive projection. With $\lambda=\lambda_{H_0}$ from~\eqref{eq:S},
\[
 b^+\le(1-\lambda\eta)b+C\eta r a,\qquad
 d^+\ge d-C\eta r a .
\]
On $b\le s d$, $a\le(1+s)d$ and
\[
 b^+-s d^+\le -\lambda\eta s d+(1+s)^2 C\eta r d\le0
\]
eventually, since $1-\lambda\eta\ge0$ by~\eqref{eq:S}. If this region were never entered on that tail, then $a\le(1+1/s)b$ there and $b^+\le(1-\lambda\eta/2)b$ after further shortening. Telescoping would give
\[
 r_k\le\sum_{j\ge k}\eta_j a_j\le 2(1+1/s)b_k/\lambda,
\]
contrary to $a=o(r)$. Thus $b=o(a)$ also for the positive projection. In particular $H_0g=o(a)$ and~\eqref{eq:increments} gives $a^+/a=1+o(\eta)$.

For any $T>0$ take the least $n>k$ with $t_n-t_k\ge T$. The elapsed time is at most $T+\bar\eta$. Summing $\Delta\log a=o(\eta)$ gives $a_j/a_k\to1$ uniformly for $k\le j\le n$. By~\eqref{eq:descent-local}, $\liminf e_k/a_k^2\ge\rho T$. Hence $a^2=o(e)$.

In fact the projection of $g$ off the kernel is $O(ra)$. For an eigenvalue $\mu\ne0$ with spectral projection $\Pi_\mu$ put $z_k=|\Pi_\mu g_k|/(r_k a_k)$. Since $r^+a^+/(ra)=1+o(\eta)$,~\eqref{eq:increments} gives for $\mu>0$
\[
 z_{k+1}\le(1-c\eta_k)z_k+C\eta_k
\]
with $c>0$ by~\eqref{eq:S}, for instance half the positive spectral rate. For $\mu<0$ solve~\eqref{eq:increments} in that eigenspace backwards to get
\[
 z_k\le(1-c\eta_k)z_{k+1}+C\eta_k ,
\]
since $(1+o(\eta))/(1+\eta|\mu|)\le1-c\eta$ for a sufficiently small $c>0$. Take the factors nonnegative in both bounds. The positive part of the excess above $C/c$ contracts in the direction of iteration. In the backward bound the terminal contribution from $n$ is at most $\exp(-c(t_n-t_k))/r_n$, tending to zero for fixed $k$ since $\Delta\log r=o(\eta)$ implies $\log r_n=o(t_n)$. This proves boundedness of $z_k$ in both cases.

Put
\[
 b=ra/e,\quad d_r=r\langle u,g\rangle/e,\quad
 w=rg/e-d_r u,\quad \ell=-\log r .
\]
In particular $b^2=d_r^2+|w|^2$. The quadratic Taylor remainder in the loss is $O(\eta^2 r a^2)$ since $H_0g=O(ra)$ and the Hessian varies by $O(r)$ on the segment. Expanding the logarithm, and using $(r^+/r)^2=1-2\eta e d_r/r^2+(\eta a/r)^2$, gives
\begin{equation}\label{eq:increments2}
 \Delta\tau=\frac{\eta a^2}{e}\bigl(1+O(\eta r+\eta a^2/e)\bigr)=o(1),\qquad
 \Delta\ell=\frac{\eta e d_r}{r^2}+O((\eta a/r)^2).
\end{equation}
Since $b=ra/e$, we have $\eta a/r=(\eta a^2/e)/b=(1+o(1))\Delta\tau/b$. The ratio $r^+/r$ lies in $[1-\eta a/r,1+\eta a/r]$ and $a=o(r)$, so $|\Delta\ell|\le2\eta a/r\le3\Delta\tau/b$ late.

\subsection{Static bands}\label{sec:bands}

We use cell decomposition, selection, monotonicity and rational power comparison from Appendix~\ref{app:A}, Lemmas~\ref{lem:semialg} and~\ref{lem:onevar}. For a positive semialgebraic function $h(r)\asymp r^\nu$ near zero, $rh'/h\to\nu$. Likewise $rh'\to0$ for bounded semialgebraic $h$. All such functions are smooth on a sufficiently short open interval. In selection arguments an accumulating semialgebraic set of positive radii contains such an interval. Limits of additional bounded quantities along selected arcs can be imposed by selecting within a vanishing tolerance of the fibre infimum or supremum, which is semialgebraic by quantifier elimination.

For all sufficiently small $r>0$ and $|u|=1$ with $e=L(q+ru)-L(q)>0$ one has $b\ge c_0>0$. Otherwise the fibre infimum of $b$ has limit zero by monotonicity. Select a semialgebraic arc $u(r)$ within $r$ of this infimum. Along it $b\to0$, $e\asymp r^\nu$ with $\nu>0$ and
\begin{equation}\label{eq:arc}
 r e'/e=d_r+\langle w,r u'\rangle,\qquad r u'\to0,
\end{equation}
contradicting $r e'/e\to\nu$.

Fix $b_0>20(P_0+1)$. For small positive $r$, the set $e>0$, $|u|=1$, $b\le b_0$ is covered by finitely many bands with distinct positive rational $p_j$,
\begin{equation}\label{eq:bands}
 c_j r^{p_j}\le e\le C_j r^{p_j},\qquad
 |d_r-p_j|\le C r^\varsigma \quad(\varsigma>0).
\end{equation}
Let $\mathcal S=\{(r,u):0<r<r_1,\ |u|=1,\ e(r,u)>0,\ b(r,u)\le b_0\}$, a bounded semialgebraic set. Take a cylindrical decomposition of $\mathbb R\times\mathbb R^n$ with $r$ first, compatible with $\mathcal S$ (Lemma~\ref{lem:semialg}(a)). After shrinking $r_1$, each cell contained in $\mathcal S$ either lies in one fibre $r=\mathrm{const}$ or projects onto $(0,r_1)$, and only finitely many radii carry cells of the first kind. Let $\mathsf C$ be a cell of the second kind and $\mathsf C_r$ its fibre over $r$. Each $\mathsf C_r$ is connected, and $\mathsf C$ is bounded.

\emph{Claim A.} There is $\Lambda<\infty$ such that for every $r\in(0,r_1)$ any two points of $\mathsf C_r$ are joined by a piecewise $C^1$ path in $\mathsf C_r$ of length at most $\Lambda$.

\emph{Proof.} Let $\mathsf k$ be the number of fibre coordinates. We prove by induction on $\mathsf k$ the following statement $(\mathrm Q_{\mathsf k})$ for every bounded cell $\mathsf C$ with $\mathsf k$ fibre coordinates that projects onto $(0,r_1)$: there are $\nu_{\mathsf k}\in\mathbb N$ and a semialgebraic map $\gamma(r,\mathsf z,\mathsf z',\mathsf t)\in \mathsf C_r$, for $r\in(0,r_1)$, $\mathsf z,\mathsf z'\in \mathsf C_r$, $\mathsf t\in[0,1]$, continuous in $\mathsf t$, with $\gamma(r,\mathsf z,\mathsf z',0)=\mathsf z$ and $\gamma(r,\mathsf z,\mathsf z',1)=\mathsf z'$, such that for every $(r,\mathsf z,\mathsf z')$ each coordinate of $\mathsf t\mapsto\gamma(r,\mathsf z,\mathsf z',\mathsf t)$ has at most $\nu_{\mathsf k}$ monotone pieces. The length of such a path is at most $\sum_i\operatorname{TV}(\gamma_i)\le \mathsf k\nu_{\mathsf k}\operatorname{diam}\mathsf C$, which gives the claim.

For $\mathsf k=0$ the fibre is a point. Let $\mathsf k\ge1$. The cell $\mathsf C$ lies over a bounded cell $\mathsf C'$ of $\mathbb R\times\mathbb R^{\mathsf k-1}$ that projects onto $(0,r_1)$, and either $\mathsf C$ is the graph of a continuous semialgebraic $\zeta$ on $\mathsf C'$, or $\mathsf C=\{(y,s):\zeta_-(y)<s<\zeta_+(y)\}$ with $\zeta_\pm$ continuous semialgebraic and bounded. Put $\zeta_0=\zeta$ in the first case and $\zeta_0=(\zeta_-+\zeta_+)/2$ in the second. For $\mathsf z=(y,s)$ and $\mathsf z'=(y',s')$ in $\mathsf C_r$ let $\gamma'$ be the path of $(\mathrm Q_{\mathsf k-1})$ in $\mathsf C'_r$ from $y$ to $y'$. Define $\gamma$ as the concatenation, on the parameter intervals $[0,\frac13],[\frac13,\frac23],[\frac23,1]$, of the vertical segment from $(y,s)$ to $(y,\zeta_0(y))$, of the lifted path $\mathsf t\mapsto(\gamma'(\mathsf t),\zeta_0(\gamma'(\mathsf t)))$, and of the vertical segment from $(y',\zeta_0(y'))$ to $(y',s')$. In the graph case the vertical segments are points. In the band case they lie in $\mathsf C_r$ because fibres of $\mathsf C$ over a point are intervals. The $y$-coordinates of $\gamma$ have at most $\nu_{\mathsf k-1}+2$ monotone pieces. The last coordinate is monotone on each vertical segment, and on the middle segment it is $\zeta_0\circ\gamma'$, a semialgebraic function of $\mathsf t$ with the parameters $(r,y,y')$. Decompose the parameter space and the $\mathsf t$-axis with $\mathsf t$ last and split at sign changes of the $\mathsf t$-derivative. By uniform finiteness the number of monotone pieces is bounded independently of the parameters. This gives $(\mathrm Q_{\mathsf k})$. $\square$

For $(r,u)\in \mathsf C$ and a piecewise $C^1$ path $u(\mathsf t)$ in $\mathsf C_r$ we have $\partial_\mathsf t\log e=r\langle\nabla L(q+ru),u'\rangle/e$, so $|\partial_\mathsf t\log e|\le b\,|u'|\le b_0|u'|$ since $\mathsf C\subset\mathcal S$. Hence by Claim A, $|\log e(r,\mathsf z)-\log e(r,\mathsf z')|\le b_0\Lambda$ for all $\mathsf z,\mathsf z'\in \mathsf C_r$. Take a semialgebraic section $r\mapsto(r,u_{\mathsf C}(r))$ of $\mathsf C$ (Lemma~\ref{lem:semialg}(c)). The function $e(r,u_{\mathsf C}(r))>0$ is semialgebraic and tends to zero, so $e(r,u_{\mathsf C}(r))\asymp r^{p_{\mathsf C}}$ with a rational $p_{\mathsf C}>0$ by Lemma~\ref{lem:onevar}(c). Therefore $\mathrm e^{-b_0\Lambda}c\,r^{p_{\mathsf C}}\le e\le\mathrm e^{b_0\Lambda}C'r^{p_{\mathsf C}}$ on all of $\mathsf C$. Merge the cells with equal $p_{\mathsf C}$ into bands, and shrink $r_1$ so that bands of distinct exponents are disjoint. There are finitely many bands, which proves the first bounds of~\eqref{eq:bands}.

Within each such band with $b\le b_0$, failure of uniform convergence $d_r\to p_j$ gives an arc with error bounded below. Equation~\eqref{eq:arc} gives convergence on that arc. The supremum of the error at fixed radius therefore tends to zero and is either eventually zero or bounded by a positive power, proving the second part of~\eqref{eq:bands}.

\subsection{Successive visits and angular length}\label{sec:visits}

Call an index with $b\le b_0$ a \emph{visit}. Only exponents $2<p_j\le P_0$ are possible at late visits, by $e\ge c r^{P_0}$ and $e/r^2=a/(br)\to0$. At every late nonvisit,
\[
 \Delta(\tau-\nu\ell)\ge\tfrac12\Delta\tau
 \qquad(0\le\nu\le P_0)
\]
by~\eqref{eq:increments2}. There are infinitely many visits, since $\tau-P_0\ell$ is bounded above while $\tau\to\infty$. At a visit in band $j$, $\tau-p_j\ell$ is bounded on both sides. The step leaving this index changes it by $o(1)$ by~\eqref{eq:increments2} and $b\ge c_0$. It then increases up to the next visit, so at the next visit it is bounded below by a constant that depends only on the band. Hence that visit cannot have smaller exponent sufficiently late. Indeed there the same expression would be $(p_i-p_j)\ell+O(1)\to-\infty$ for $p_i<p_j$, and there are only finitely many pairs. Thus eventually every visit has the same exponent $p$. The departure bound and monotonicity up to the next visit give both bounds between visits as well. Hence
\[
 F_0=e/r^p\asymp1
\]
throughout the tail.

At visits, $a^2/e=b^2 e/r^2=O(r^{p-2})$ and $\eta a/r=O(\eta r^{p-2})$. The error $O((\eta a/r)^2)$ divided by $\Delta\tau$ is $O(\eta e/r^2)$. Thus~\eqref{eq:increments2} and~\eqref{eq:bands} give, decreasing $\varsigma$ to at most $\min(1,p-2)$,
\[
 -\Delta\log F_0
 =\Delta\tau\left(1-\frac{p d_r}{b^2}+O(r^\varsigma)\right)
 =\Delta\tau\left(\frac{|w|^2}{b^2}+O(r^\varsigma)\right).
\]
At nonvisits the left side is at least $\Delta\tau/2$. Choose rational $0<\varkappa<\varsigma/p$ and put $\Gamma=\log F_0+e^{\varkappa}$, where $e^\varkappa$ denotes the power $\varkappa$ of the excess. Since $-\Delta e^{\varkappa}=e^{\varkappa}(1-\exp(-\varkappa\Delta\tau))\ge (\varkappa/2)e^{\varkappa}\Delta\tau$ late and $r^\varsigma=o(e^{\varkappa})$,
\begin{equation}\label{eq:Gammadecrease}
 -\Delta \Gamma\ge c\Delta\tau
 \begin{cases}
 |w|^2+e^{\varkappa} & b\le b_0,\\
 1 & b>b_0 .
 \end{cases}
\end{equation}
This bounded decreasing quantity has a limit $\Gamma_*=\log l$, $0<l<\infty$, giving $F_0\to l$.

On the band~\eqref{eq:bands} of exponent $p$, for $b\le b_0$, $r$ small and $F_0$ sufficiently close to $l$, we claim for some $1/2\le\vartheta'<1$ that
\begin{equation}\label{eq:lojasiewicz-local}
 |F_0-l|^{\vartheta'}\le C(|w|+e^{\varkappa/2}).
\end{equation}
First suppose a semialgebraic arc there approaches these limits with $F_0\ne l$ and $|w|+e^{\varkappa/2}=O(|F_0-l|)$. Then~\eqref{eq:arc} yields
\[
 rF_0'=F_0(d_r-p+\langle w,ru'\rangle)=o(|F_0-l|)
\]
since $r^\varsigma=o(e^{\varkappa/2})$. This contradicts the strictly positive power exponent of $|F_0-l|$. For the inequality itself we argue as follows.

Let $\mathcal R_p$ be the set of pairs $(r,u)$ of the band of exponent $p$ with $0<r<r_1$, $b\le b_0$ and $l/2<F_0<2l$. The functions $F_0=e/r^p$ and $E=|w|+e^{\varkappa/2}$ are semialgebraic on $\mathcal R_p$, since $p$ and $\varkappa$ are rational. For $t>0$ put
\[
 I(t)=\inf\{E(r,u):(r,u)\in\mathcal R_p,\ |F_0(r,u)-l|=t\},
\]
with $I(t)=+\infty$ if the set is empty. Then $I$ is semialgebraic. If the set of $t$ with finite $I(t)$ does not accumulate at zero, there is nothing to prove, so assume it contains an interval $(0,t_2)$.

We show $I(t)/t\to\infty$ as $t\downarrow0$. If not, there are $C_0$ and a sequence $t_j\downarrow0$ with $I(t_j)\le C_0t_j$, and by Lemma~\ref{lem:onevar}(a),(b) an interval of such $t$ near zero on which $I(t)\le C_0t$. By semialgebraic selection (Lemma~\ref{lem:semialg}(c)) choose points $(r(t),u(t))\in\mathcal R_p$ with $|F_0-l|=t$ and $E\le I(t)+t\le(C_0+1)t$. Since $e^{\varkappa/2}\le E\to0$, we have $e\to0$, so $r(t)\to0$. Since $r(t)$ is semialgebraic in $t$, it is strictly monotone near zero, and $r$ can be used as the parameter. Along this arc put $\mathsf h(r)=F_0-l\ne0$. It is semialgebraic with $\mathsf h\to0$, so $|\mathsf h|\asymp r^\varpi$ with a rational $\varpi>0$ and $r\mathsf h'/\mathsf h\to\varpi$ by Lemma~\ref{lem:onevar}(c). On the other hand~\eqref{eq:arc} gives
\[
 r\mathsf h'=rF_0'=F_0\bigl(d_r-p+\langle w,ru'\rangle\bigr).
\]
Here $d_r-p=O(r^\varsigma)=o(e^{\varkappa/2})=o(E)$ by~\eqref{eq:bands} and $\varkappa<\varsigma/p$, $|w|\le E=O(|\mathsf h|)$, and $ru'\to0$. Hence $r\mathsf h'=o(|\mathsf h|)$, so $r\mathsf h'/\mathsf h\to0\ne\varpi$, a contradiction.

So $I(t)/t\to\infty$. By Lemma~\ref{lem:onevar}(c), $I(t)\asymp t^{\vartheta''}$ for a rational $\vartheta''<1$. Put $\vartheta'=\max\{\vartheta'',\tfrac12\}<1$. After shrinking $t_2\le1$ we have $t^{\vartheta'}\le t^{\vartheta''}\le C\,I(t)$ for $0<t<t_2$, so $|F_0-l|^{\vartheta'}\le C\,E$ at every point of $\mathcal R_p$ with $|F_0-l|<t_2$. This is~\eqref{eq:lojasiewicz-local}. If no positive $t$ occurs near zero, then $|F_0-l|<t_2$ forces $F_0=l$ on $\mathcal R_p$, and the inequality holds trivially.

Because $\log$ is Lipschitz near $l$, $(\Gamma-\Gamma_*)^{\vartheta'}\le C'(|w|+e^{\varkappa/2})$ at visits. By concavity and~\eqref{eq:Gammadecrease} the drop of $(\Gamma-\Gamma_*)^{1-\vartheta'}$ is at least $c'\Delta\tau |w|$ there, using $(x^2+y^2)/(x+y)\ge x/2$ for $x,y\ge0$, $y>0$. At every late step $u^+\cdot u>0$ and the projection of $u^+$ onto $u^\perp$ is $-\eta e w/(rr^+)$. Consequently
\[
 |u^+-u|\le C\eta e |w|/r^2\le C'\Delta\tau |w|/b^2 .
\]
This is summable at visits by the concavity bound and $b\ge c_0$, and elsewhere by $|w|\le b$ and~\eqref{eq:Gammadecrease}. Thus $u\to u_*$. For each $\epsilon>0$, late visits violating the tolerance in~\eqref{eq:sub4} must have $|w|>\epsilon/2$ by~\eqref{eq:bands} and $rg/e=d_r u+w$. By~\eqref{eq:Gammadecrease} these visits and all nonvisits together have finite $\Delta\tau$ sum. This proves~\eqref{eq:sub4}. Since $\sum\Delta\tau=\infty$, successive tolerances $1/j$ give a subsequence with $rg/e\to p u_*$.

Moreover $H_0u_*=0$. Indeed the projection of $g$ off the kernel of $H_0$ is $O(ra)$ by Section~\ref{sec:increments}, so that of $rg/e$ is $O(rb)$. Along the subsequence $b\to p$ and $rg/e\to pu_*$.

Finally put $\omega=1-2/p>0$. By~\eqref{eq:increments2} and $e\sim l r^p$,
\[
 \eta_k\asymp \frac{\Delta\tau_k}{b_k^2}\exp(\omega\tau_k).
\]
Summing to index $k-1$ and using $b\ge c_0$ gives $t_k\le C\exp(\omega\tau_k)$ by comparison with the integral of the increasing exponential. The indices starting in $[\tau_k-1,\tau_k)$ have total mesh weight $1+o(1)$ since $\Delta\tau\to0$, and the nonvisits among them have weight $o(1)$ by~\eqref{eq:Gammadecrease}. The visits there have $b\le b_0$ and give the matching lower bound. Since $\exp(\omega\tau_k)\asymp r_k^{2-p}$, this proves Theorem~\ref{thm:secant}.
\end{proof}

\section{Nullity from the first nonconstant reduced term}\label{app:E}

Let $L$ be a polynomial in physical Euclidean coordinates, with a prescribed schedule $(\eta_k)$ as in Theorem~\ref{thm:secant}, that is $0<\eta_k\le\bar\eta$ and $t_k\to\infty$. Assume for each step that $\det(I-\eta_kD^2L)$ is not the zero polynomial. Work near a critical point $q_c$ with $\bar\eta\|D^2L(q_c)\|<2$. In local Nash coordinates $(\xi,b)$ write the loss, up to an additive constant, as $\mathcal L(\xi,b)$, the centre as $(0,b_c)$ and suppose
\[
 \mathcal L_\xi(0,b)=0,\qquad \mathcal L_{\xi\xi}>0,\qquad
 f(b)=\mathcal L(0,b),\qquad Df(b_c)=D^2f(b_c)=0.
\]
(The letter $\mathcal L$ is used only in this appendix; $U$ always denotes the matrix of Appendix~\ref{app:A}.) The fast block $\xi$ can be empty. Assume $f$ is nonconstant on a connected box. The section $\xi=0$ has physical parametrization $\phi(b)$. Consider nonstationary tails with limits $q=\phi(b_q)$ in a smaller box, with $Df(b_q)=D^2f(b_q)=0$. Write
\[
 P_m(z)=\frac1{m!}D^m f(b_q)[z,\ldots,z]
\]
for the first nonconstant homogeneous Taylor term there. Such a finite $m\ge3$ exists by analyticity and connectedness.

\begin{lemma}\label{lem:nullity}
Outside a null set of starts, these tails satisfy $a=o(r)$ and Theorem~\ref{thm:secant}, with $a=|\nabla L|$, $r=|x-q|$ in physical space. There are section points $\phi(s)$ at distance $O(a)$ from the iterates, with
\[
 a\asymp |\nabla f(s)|,\qquad (s-b_q)/r\to\sigma,\qquad D\phi(b_q)\sigma=u_* .
\]
The starts for which these conclusions hold and $D^2P_m(\sigma)$ has a negative eigenvalue form a null set. The direction $\sigma$ is unique since $D\phi(b_q)$ is injective.
\end{lemma}

\begin{proof}
Shrink boxes with closures inside the coordinate domain. We may assume $\bar\eta\|D^2L\|\le\gamma<2$ in a physical neighbourhood of the centre. Finite pullbacks preserve nullity by the determinant hypothesis and the inverse chart argument of Lemma~\ref{lem:pullback}. We may therefore work from a common integer tail time, comparing points with the same subsequent steps, and take a countable union over entry times. Changes of coordinates in either direction preserve nullity by local Lipschitz continuity~(M1).

\subsection{Steps in adapted coordinates}\label{sec:adapted}

Let $G$ be the inverse of the metric matrix in $(\xi,b)$, that is, the inverse Gram matrix of the derivative of the physical parametrization. Define
\[
 \mathcal J=G_{\xi\xi}(0,b_c)^{1/2},\quad
 \mathcal D_0(b)=G_{b\xi}(0,b)G_{\xi\xi}(0,b)^{-1},\quad
 v=\mathcal J^{-1}\xi,\qquad s=b-\mathcal D_0(b)\xi .
\]
For an empty fast block take $s=b$. On the section the differential has block rows $(\mathcal J^{-1},0)$ and $(-\mathcal D_0,I)$. It is invertible and conjugates the inverse metric by congruence to one with zero mixed block on the section and identity fast block at the centre. In particular $b=s+O(|v|)$. Denote the new coordinate map from physical space by $\psi$, the coordinates by $y=(v,s)$ and the inverse by $\chi$. Put $\mathcal V(y)=-D\psi(x)\nabla L(x)$ at $x=\chi(y)$. By the chain rule this is minus the new inverse metric times the gradient of $L\circ\chi$. At the centre
\[
 D\mathcal V=\operatorname{diag}(-\mathcal A,0),\qquad \mathcal A=\mathcal J^T \mathcal L_{\xi\xi}\mathcal J>0 .
\]
Indeed $\mathcal L_{\xi b}=0$ on the section and $D^2f=0$ at the centre, so the Hessian there has just the fast block in the new coordinates. Since the physical gradient vanishes, $D\mathcal V$ is similar to $-D^2L(q_c)$ via $D\psi(q_c)$. In particular $\bar\eta\|\mathcal A\|<2$.

The exact step in these coordinates is
\begin{equation}\label{eq:adaptedstep}
 y^+=y+\eta\mathcal Y_\eta(y),\qquad \mathcal Y_\eta=\mathcal V+\eta E_\eta,\qquad
 |E_\eta|\le C|\mathcal V|^2,\quad \|DE_\eta\|\le C|\mathcal V|.
\end{equation}
In fact $E_\eta$ is the integral from zero to one of
$(1-t)D^2\psi(x-t\eta\nabla L(x))[\nabla L(x),\nabla L(x)]$.
By shrinking, the segments are in a compact chart neighbourhood since the centre is fixed. Bounded derivatives and $|\mathcal V|\asymp a$ give~\eqref{eq:adaptedstep} and bounded second derivatives of $\mathcal Y_\eta$, uniformly for $0<\eta\le\bar\eta$. Only finiteness of $\bar\eta$ is needed for these Taylor bounds.

Put $g=\nabla f$ and let $G_s(s)$ be the slow inverse metric block at $(0,s)$. There the potential has partials $g(s)$ in $s$ and a smooth matrix times $g(s)$ in $v$, because $\mathcal L_\xi=0$. Hence $\mathcal V_s(0,s)=-G_s(s)g(s)$ and $\mathcal V_v(0,s)$ is a smooth matrix times $g(s)$. Differentiation gives
\begin{equation}\label{eq:derivs}
 \begin{aligned}
 D_s \mathcal Y_{\eta,s}&=-G_s(s)D^2f(s)+O(|g(s)|+|v|),\\
 \|D_v\mathcal Y_{\eta,s}\|+\|D_s\mathcal Y_{\eta,v}\|
 &\le C(\|D^2 f(s)\|+|g(s)|+|v|).
 \end{aligned}
\end{equation}
For the $v$ derivative of the slow component at $v=0$, the mixed metric vanishes and the mixed potential derivative is the $s$ derivative of the fast partial there. Metric derivatives multiply partials of size $O(|g|)$. Equation~\eqref{eq:adaptedstep} and bounded second derivatives extend the estimates off the section.

\subsection{Removing fast convergence}\label{sec:fast}

When the fast block is present, take $0<2\kappa\le\lambda_{\mathcal A}$ from~\eqref{eq:S}. Thus $\|I-\eta\mathcal A\|\le1-2\kappa\eta$. By~\eqref{eq:adaptedstep} and $D\mathcal V$ at the centre we can shrink until $\|D_v\mathcal Y_{\eta,v}+\mathcal A\|\le\kappa$ uniformly, giving
\begin{equation}\label{eq:fast}
 \|I+\eta D_v\mathcal Y_{\eta,v}\|\le1-\kappa\eta .
\end{equation}
Integrating in $v$, using $\mathcal Y_\eta(0,s)=O(|g(s)|)$ and $Dg(b_c)=0$, gives
\[
 |v^+|\le(1-\kappa\eta)|v|+C\eta |g(s)|,\qquad
 |s^+-s|\le C\eta(|v|+|g(s)|),\qquad
 |g(s^+)-g(s)|\le\epsilon\eta(|v|+|g(s)|).
\]
Here $C$ can be fixed before shrinking to make $\epsilon$ small. Choose $C_0>2C/\kappa$ and then $C_0\epsilon(1+C_0)<\kappa C_0-C$. When $|v|\le C_0|g(s)|$ the first bound gives at most $(C_0-\eta(\kappa C_0-C))|g(s)|$, which is at most $C_0|g(s^+)|$ by the last bound. Thus this region is invariant for confined tails. Outside it $|v^+|\le(1-\kappa\eta/2)|v|$.

Inside, $a\le C'|g(s)|$ by~\eqref{eq:adaptedstep} and the bounds on $\mathcal V$. Conversely
\[
 \mathcal L_b(\xi,b)=g(b)+O(|\xi|^2)=g(s)+o(|v|)
\]
along the tail, since $\mathcal L_{b\xi}(0,b)=0$ and $Dg(b_q)=0$. As $|\mathcal L_b|\le C a$ and $|v|\le C_0|g(s)|$, this gives $|g(s)|\le C'a$ late. Also $|s-b_q|=O(r)$ and $g(b_q)=0$, so $a\asymp |g(s)|=o(r)$ and $|x-\phi(s)|=O(|v|)=O(a)$. Theorem~\ref{thm:secant} applies. Differentiating $\psi$ at $q$ gives the limit $\sigma$ and $D\phi(b_q)\sigma=u_*$ since $v=o(r)$. These conclusions hold immediately with no fast block.

To show nullity for tails always outside, reset the index at confinement and put $t_k=\sum_{0\le j<k}\eta_j$. By contraction and the step bounds,
\[
 |y_k-y_\infty|\le C\sum_{j\ge k}\eta_j |v_j|
 \le 2C|v_k|/\kappa\le C_1\exp(-\kappa t_k/2)
\]
uniformly for $0<\eta_j\le\bar\eta$ and all such tails in the box. For two such tails put $q_0=y_{1,\infty}-y_{2,\infty}$ and $d_k=y_{1,k}-y_{2,k}-q_0$. With $\mathcal A_*=\operatorname{diag}(-\mathcal A,0)$,
\begin{equation}\label{eq:difference}
 d_{k+1}=(I+\eta\mathcal A_*)d_k+\eta R_k,\qquad
 |R_k|\le\epsilon'|d_k|+C_2\exp(-\kappa t_k/2)|q_0|.
\end{equation}
Indeed write $Z(y)=\mathcal Y_\eta(y)-\mathcal A_*y$. By~\eqref{eq:adaptedstep} and $D\mathcal V=\mathcal A_*$ at the centre, $\|DZ\|\le\epsilon'$ on a small box, and $\|D^2Z\|\le C$, uniformly in $0<\eta\le\bar\eta$. Both limits $y_{i,\infty}=(0,s_{i,\infty})$ are critical points, so $\mathcal Y_\eta(y_{i,\infty})=0$, and $\mathcal A_*q_0=0$ because $q_0$ has zero fast part. Therefore
\[
 d_{k+1}-d_k=\eta\bigl(\mathcal Y_\eta(y_{1,k})-\mathcal Y_\eta(y_{2,k})\bigr)
 =\eta\mathcal A_*d_k+\eta R_k,
\]
where
\[
 R_k=Z(y_{1,k})-Z(y_{2,k})-\bigl(Z(y_{1,\infty})-Z(y_{2,\infty})\bigr),
\]
and the last bracket equals $-\mathcal A_*q_0=0$. Put $\zeta_i(\tau)=y_{i,\infty}+\tau(y_{i,k}-y_{i,\infty})$. Since $(y_{1,k}-y_{1,\infty})-(y_{2,k}-y_{2,\infty})=d_k$,
\[
 R_k=\int_0^1DZ(\zeta_1)\,d_k\,\mathrm d\tau+\int_0^1\bigl(DZ(\zeta_1)-DZ(\zeta_2)\bigr)(y_{2,k}-y_{2,\infty})\,\mathrm d\tau .
\]
The first term has norm at most $\epsilon'|d_k|$. In the second, $\zeta_1-\zeta_2=q_0+\tau d_k$, so by the bound on $D^2Z$ its norm is at most
\[
 C\bigl(|q_0|+|d_k|\bigr)|y_{2,k}-y_{2,\infty}|
 \le C\bigl(|q_0|+|d_k|\bigr)\min\{C_1\mathrm e^{-\kappa t_k/2},\ \operatorname{diam}(\mathrm{box})\}.
\]
The part with $|d_k|$ is at most $C\operatorname{diam}(\mathrm{box})|d_k|$, which is absorbed into $\epsilon'|d_k|$ after enlarging $\epsilon'$ and shrinking the box. The part with $|q_0|$ is at most $C_2\mathrm e^{-\kappa t_k/2}|q_0|$ with $C_2=CC_1$. This gives the two terms in~\eqref{eq:difference}.

For $\nu=\kappa/4$ use $\|d\|_\nu=\sup_k\exp(\nu t_k)|d_k|$, finite by the preceding estimate, and similarly for $R$. Write $\Phi(k,j)=\prod_{i=j}^{k-1}(I-\eta_i\mathcal A)$ with empty product $I$. Iteration in the fast equation and summation to the limit in the slow equation give
\[
 d_{v,k}=\Phi(k,0)d_{v,0}+\sum_{j<k}\eta_j\Phi(k,j+1)R_{v,j},
 \qquad d_{s,k}=-\sum_{j\ge k}\eta_j R_{s,j}.
\]
Here $\|\Phi(k,j)\|\le\exp(-2\kappa(t_k-t_j))$. After weighting, both sums have kernels bounded by
$\exp(2\kappa\bar\eta)\eta_j\exp(-\nu|t_j-t_k|)$, where the first factor allows for the omitted step $j$ in the fast product. Uniformly in $k$,
\[
 \sum_{j\ge0}\eta_j\exp(-\nu|t_j-t_k|)
 \le \exp(\nu\bar\eta)\int_0^\infty\exp(-\nu|t-t_k|)\,dt
 \le 2\exp(\nu\bar\eta)/\nu
\]
by comparison on $[t_j,t_{j+1}]$. Thus $\|d\|_\nu\le |d_{v,0}|+C_3\|R\|_\nu$ independently of box shrinkage. Taking $C_3\epsilon'<1/2$ in~\eqref{eq:difference} gives
\[
 |y_{1,0}-y_{2,0}|\le C_4(|d_{v,0}|+|q_0|).
\]
Thus the initial points are Lipschitz images of subsets of the parameter space $(v_0,b_q)$ with $g(b_q)=0$. This set is null by Fubini's theorem, since the semialgebraic zero set of $g$ has empty interior by analyticity and nonconstancy (Lemma~\ref{lem:semialg}(e)). Lipschitz maps on subsets preserve nullity in equal dimensions by~(M1). This completes the exclusion.

\subsection{Comparing different limits}\label{sec:compare}

On the remaining tails, Taylor's formula at $b_q$ gives
\begin{equation}\label{eq:orders}
 |v|+a=O(r^{m-1}),\qquad s-b_q=r(\sigma+o(1)).
\end{equation}
Fix $m$ and a reference pair $(b_*,\sigma_*)$ with the asserted negative eigenvalue. Make a constant invertible linear change in the slow coordinates, on the section as well, so $G_s(b_*)=I$. Homogeneous terms transform by substitution and their Hessians by congruence at the corresponding directions, preserving the sign test. Use the resulting coordinates throughout this comparison. Define
\[
 B_*=-\frac{D^m f(b_*)[\sigma_*^{m-2},\cdot,\cdot]}{(m-2)!},
\]
where a power in a tensor argument denotes repetition. Let $\mathcal E_+$ be its positive eigenspace sum, $\pi_+$ the orthogonal projection onto it and $\beta>0$ the least positive eigenvalue.

Compare two tails of this degree with limits $b_i$ near $b_*$, radii $r_i$ measured from their own physical limits, and $|(s_i-b_i)/r_i-\sigma_*|\le\delta_\sigma$ at every compared time. Require $|v_i|\le C_5 r_i^{m-1}$ for a fixed integer $C_5$ and small radii. Write $s_1-s_2=\mathbf p+\mathbf z$ in $\mathcal E_+\oplus\mathcal E_+^\perp$, $v'=v_1-v_2$. Consider the cone
\begin{equation}\label{eq:cone}
 |\mathbf z|\le|\mathbf p|,\qquad |v'|\le\epsilon_0|\mathbf p|.
\end{equation}
We give uniform estimates for one step in this cone.

Set $d_q=b_1-b_2$, $R'=r_1+r_2$. Since $D^{m-1}f$ vanishes at both limits, Taylor expansion gives the tensor bound
\begin{equation}\label{eq:tensor}
 \|D^m f(b_1)[d_q,\cdot,\ldots,\cdot]\|\le C|d_q|^2.
\end{equation}
Contracting with $m-2$ copies of $\sigma_*$ and replacing $b_1$ by $b_*$ shows $|B_* d_q|\le C(|d_q|+|b_1-b_*|)|d_q|$. Hence $|\pi_+ d_q|\le\epsilon_1|d_q|$ with arbitrarily small $\epsilon_1$ on a small neighbourhood, using the gap $\beta$. Now
\[
 |\mathbf p|\le\epsilon_1|d_q|+CR',\qquad
 |d_q|\le\sqrt2|\mathbf p|+CR'
\]
by~\eqref{eq:cone}. Absorption gives $|d_q|+|\mathbf p|\le C' R'$.

On the segment from point one to point two let $r_t=(1-t)r_1+t r_2$ for $0\le t\le1$. The slow coordinate relative to $b_1$ is
\[
 s_t-b_1=r_t\sigma_*-t d_q+O(\delta_\sigma R').
\]
It is $O(R')$, so $g(s_t)=O((R')^{m-1})$ and $|v_t|\le C_5(R')^{m-1}$. In the Taylor expansion of $D^2f$ at $b_1$, the first term contracts $D^m f(b_1)/(m-2)!$ with $m-2$ copies of $s_t-b_1$. Every term containing $d_q$ is $O((R')^{m-1})$ by~\eqref{eq:tensor}, including for $m=3$. The direction errors cost $O(\delta_\sigma(R')^{m-2})$ and the Taylor remainder is $O((R')^{m-1})$. Replacing $b_1$ by $b_*$ in the tensor, and $G_s(s_t)$ by $I$, costs at most $C(|b_1-b_*|+R')(R')^{m-2}$. Thus~\eqref{eq:derivs} gives
\begin{equation}\label{eq:blocks-est}
 \begin{aligned}
 D_s \mathcal Y_{\eta,s}&=r_t^{m-2}B_*+E_t,\qquad
 \|E_t\|\le\epsilon (R')^{m-2},\\
 \|D_v\mathcal Y_{\eta,s}\|+\|D_s\mathcal Y_{\eta,v}\|&\le C_6 (R')^{m-2},
 \end{aligned}
\end{equation}
where $\epsilon$ can be made arbitrarily small. Constants for the second bound can be fixed on a preliminary neighbourhood. No comparison of the two radii is required.

Put $\bar h=\int_0^1 r_t^{m-2}\,dt$. On the half interval adjacent to the larger endpoint $r_t\ge R'/4$, so $c_m(R')^{m-2}\le \bar h\le(R')^{m-2}$ with $c_m=4^{2-m}/2$. Integrating~\eqref{eq:blocks-est} gives the new slow difference as
\[
 (I+\eta\bar h B_*)(\mathbf p+\mathbf z)+E',\qquad
 |E'|\le\eta(R')^{m-2}(\sqrt2\epsilon+C_6\epsilon_0)|\mathbf p|.
\]
Choose $\epsilon_0>0$ and then $\epsilon$ small enough to bound this by $\beta\eta\bar h|\mathbf p|/4$. For small radii $\bar\eta\bar h\|B_*\|\le1$ since $m\ge3$, so the restriction of $I+\eta\bar hB_*$ to $\mathcal E_+^\perp$ has norm at most one. Hence
\[
 |\mathbf p^+|\ge(1+3\beta\eta\bar h/4)|\mathbf p|,\qquad
 |\mathbf z^+|\le(1+\beta\eta\bar h/4)|\mathbf p|.
\]
For a nonempty fast block integrate~\eqref{eq:fast} and~\eqref{eq:blocks-est} on the same segment to obtain
\[
 |(v')^+|\le(1-\kappa\eta)\epsilon_0|\mathbf p|
                  +\sqrt2 C_6\eta(R')^{m-2}|\mathbf p|\le\epsilon_0|\mathbf p|
\]
by further restricting the radii. This proves invariance. Since $|\Delta r_i|\le\eta a_i$, \eqref{eq:orders} gives $|\Delta\log r_i|\le C\eta r_i^{m-2}$ late. The logarithm tends to minus infinity, so $\sum_k\eta_k r_{i,k}^{m-2}=\infty$ and therefore $\sum_k\eta_k\bar h_k=\infty$. The increments $\eta_k\bar h_k$ are bounded. The logarithm estimate~\eqref{eq:logbound} applied to these increments gives divergence of the expansion product, contradicting boundedness for any nonzero difference in~\eqref{eq:cone}.

For each degree and integer bound $C_5$ proceed as follows. For every pair $(b,\sigma)$ of this degree with the asserted negative eigenvalue choose an open neighbourhood in the space of pairs on which~\eqref{eq:cone} to~\eqref{eq:blocks-est} hold with constants depending on the pair, the limiting direction being in the interior of the required tolerance. By second countability countably many of these neighbourhoods cover all such pairs. Each tail is assigned to one containing its pair, and satisfies the restrictions from some integer time on. The bound on $v$ is unchanged by the slow linear normalization. Allow every integer tail time for the restrictions just used. Take the sets defined by these restrictions directly, including confinement, the limit and degree conditions and~\eqref{eq:orders} with the specified direction tolerance and bound on $v$. They are Borel since convergence is a Borel condition, limits and limiting ratios on their domains are Borel, and the remaining tests are continuous inequalities or countable combinations thereof. Two points of one such set with the same fast coordinates and the same projection of $s$ onto $\mathcal E_+^\perp$ at the entry time satisfy~\eqref{eq:cone} there with $\mathbf z=0$ and $v'=0$. If they were distinct, then $\mathbf p\ne0$ and the contradiction above applies. So each such fibre has at most one point, and $\dim\mathcal E_+\ge1$. Fubini's theorem~(M2), coordinate inversion and finite pullbacks prove Lemma~\ref{lem:nullity}.
\end{proof}

\section{Application to the network: Theorems 1 to 3 and the corollary}\label{app:F}

We combine Appendices~\ref{app:B} to~\ref{app:E}. By Proposition~\ref{prop:convergence} every start in $\mathcal B$ converges to a critical point $q$, in both settings $\HL$ and $\HI$. By Lemma~\ref{lem:pullback}, up to a null set of starts, $q$ has no negative Hessian eigenvalue, and no iterate is stationary. By Section~\ref{sec:lowdepth}, if $M=0$ every critical point is a global minimizer, and for $N=2$ every bad critical point is a strict saddle. It remains to consider $N\ge3$, $M\ne0$ and bad critical limits with positive semidefinite Hessian. Here $r$ denotes the distance $|\theta-q|$ to the actual physical limit and $h$ the retained rank of Section~\ref{sec:retained}. In this appendix $K$ denotes the residual middle product of~\eqref{eq:blocks}, $H$ a block of the last residual matrix, and the scalar step constants of Appendix~\ref{app:C} are no longer needed.

\subsection{Charts and countable covers}\label{sec:covers}

At a bad positive semidefinite centre $q_c$ the chart of Appendix~\ref{app:B} has the following properties, collected from Sections~\ref{sec:productcoords} to~\ref{sec:elim}. There are independent residual matrices $X_i$ of sizes $b_i\times b_{i-1}$ with $b_i=n_i-h>0$, passive coordinates $z$ and coordinates $u=(u_{11},u_{12},u_{21})$ in a linear slice, with
\begin{equation}\label{eq:chartloss}
 L-c_X=\tfrac12|u|^2+
 \tfrac12|\Psi+u_{21}(\Lambda+u_{11})^{-1}u_{12}-\operatorname{diag}(D,0)|^2,
 \qquad \Psi=X_N\cdots X_1 .
\end{equation}
For $h=0$ the $u$ terms are omitted. The coordinates are Nash. The slice gives $L_{uu}>0$ locally and $L_u=0$ identically at $u=0$. All nearby critical points have $u=0$, $\Psi=0$ and the central critical value. The block notation~\eqref{eq:blocks} applies, $f_0=\tfrac12|\Psi|^2-\operatorname{tr}(ADJK)$ is the excess over the central value at $u=0$, and at every critical point near the centre with positive semidefinite Hessian
\begin{equation}\label{eq:psd19}
 K=0,\qquad JK_i[B]=0,\qquad K_i[B]A=0,\qquad
 D^2 f_0[\delta,\delta]=|H\,dK[\delta]P|^2 ,
\end{equation}
by Lemma~\ref{lem:psd}. The elimination of Section~\ref{sec:elim} gives the section $\xi=0$, the slow coordinate $b$, the reduced function $f=f_0\circ\iota$ with $\iota(b)=(b,y_*(b))$, the physical parametrization $\phi$ of the section, and the following: every nearby critical point is on the section; at critical points of the central Hessian rank $Df=D^2f=0$ and the tangent lift $D\iota$ maps onto the raw Hessian kernel; and $f$ is nonconstant on every small connected box (Lemma~\ref{lem:nonconst}).

For each physical Hessian rank take a countable subcover of the bad positive semidefinite points of that rank satisfying $\bar\eta\|D^2L\|<2$ by the smaller open boxes of Lemma~\ref{lem:nullity} centred at such points of that rank. This covers all possible bad positive semidefinite limits by Proposition~\ref{prop:convergence}. The determinant hypothesis of Lemma~\ref{lem:nullity} holds by the proof of Lemma~\ref{lem:pullback}. In each chart treat only limits of the chosen rank. Discard the null exceptions in Lemmas~\ref{lem:pullback} and~\ref{lem:nullity}, including eventual stationarity. We show that the remaining bad limits in the stated cases would satisfy the negative eigenvalue test of Lemma~\ref{lem:nullity}.

\subsection{The section estimates and the cubic test}\label{sec:cubic}

Evaluate raw variables at the section point $\widetilde x=\phi(s)$ of Lemma~\ref{lem:nullity}. Denote by $\zeta=D\iota(b_q)\sigma$ the raw limiting direction, using the original section coordinates. All raw increments from the limit, divided by $r$, tend to the corresponding components of $\zeta$. By Taylor expansion over distance $O(a)$, bounded Hessian, the chain rule in the raw chart and Theorem~\ref{thm:secant},
\begin{equation}\label{eq:sectionest}
 f_0(\widetilde x)=e+O(a^2)\sim e,\qquad
 |\nabla_{\rm raw} f_0(\widetilde x)|\le C a,\qquad
 K(\widetilde x)=r K_*'+o(r),\quad K_*'=dK(q)[\zeta].
\end{equation}
Indeed the physical gradient at $\widetilde x$ is $O(a)$ and $a^2=o(e)$. The estimate for the raw gradient persists under smooth local coordinate changes. Use the radial indices of Theorem~\ref{thm:secant}, $a\sim p e/r$. For every middle slot,
\begin{equation}\label{eq:scaling}
 \langle (f_0)_{X_i},X_i\rangle=f_0+\tfrac12|\Psi|^2
\end{equation}
by scaling that slot in~\eqref{eq:blocks}.

\begin{lemma}\label{lem:cubic}
If $K_*'\ne0$ then the first nonconstant reduced term is cubic and its Hessian at $\sigma$ has a negative eigenvalue.
\end{lemma}

\begin{proof}
At the limit the raw gradient is zero and the raw Hessian kills every tangent lift. In the third derivative of $f_0\circ\iota$ all terms containing $D^2\iota$ pair it by the Hessian with a tangent lift, and the term containing $D^3\iota$ multiplies the gradient. Thus
\[
 D^3 f[\sigma,w,w]=D^3 f_0[\zeta,D\iota w,D\iota w].
\]
Every raw variation $\delta$ supported on $A,J$ is in the kernel by~\eqref{eq:psd19}, hence has a slow preimage $w$. Write its two blocks as $a_1,j$. The endpoint second derivative of $\tfrac12|\Psi|^2$ is $O(|K|^2)|\delta|^2$ locally, since both copies of the product contain $K$. Its derivative at $K=0$ is zero. The trace term therefore gives
\[
 D^3 f[\sigma,w,w]=-2\langle D,j K_*' a_1\rangle .
\]
Choose unit vectors $v,u$ with $u^T K_*'v>0$, and $a_1=v e_1^T$, $j=e_1u^T$ using the first omitted coordinate. This gives a negative value. Since lower derivatives vanish, the cubic is nonzero and its Hessian at $\sigma$ is exactly the tested form.
\end{proof}

\begin{proof}[Completion of the proofs of Theorems~\ref{thm:main1} and~\ref{thm:arbitrary}]
At depth three $K_2[B]=B$ for every $B$, so~\eqref{eq:psd19} gives $K=X_2=0$, $J=0$ and $A=0$ at the limit. Equations~\eqref{eq:sectionest} and~\eqref{eq:scaling} give $Ca|K|\ge e/2$ late, hence $|K|\ge c r$ at radial indices. Thus $K_*'\ne0$ and Lemmas~\ref{lem:cubic} and~\ref{lem:nullity} exclude these starts up to a null set. Together with Proposition~\ref{prop:convergence}, Lemma~\ref{lem:pullback}, Section~\ref{sec:lowdepth} and the restoration of the inactive columns (Section~\ref{sec:active}), this proves Theorem~\ref{thm:main1} for both constant and varying steps in their respective ranges, and the last assertion of Theorem~\ref{thm:arbitrary} for $N\le3$ (for $N\le2$ by Section~\ref{sec:lowdepth}, for $N=3$ as just shown). The first assertion of Theorem~\ref{thm:arbitrary} is Proposition~\ref{prop:convergence}.
\end{proof}

\subsection{Vanishing middle factors}\label{sec:vanishing}

We give the higher-degree argument for the two configurations needed below. At depth four both middle matrices may vanish at the limit. With all hidden widths one, $h<R_*\le1$ gives $h=0$ and every middle matrix is scalar. In the scalar case at least one middle factor vanishes by~\eqref{eq:psd19}. Multiply all nonvanishing middle scalars into one vanishing scalar, keeping the nonvanishing ones as additional coordinates. This has a smooth local inverse by division. The countable cover and Lemma~\ref{lem:nullity} are applied in the original chart. Only the sign test for the first nonconstant term is carried out in these product coordinates, as justified below. Thus in either configuration
\[
 K=B_n\cdots B_1,\qquad B_i(q)=0 ,
\]
where the $B_i$ here denote independent middle coordinates. They are either all scalars or two arbitrary matrices. Equation~\eqref{eq:scaling} holds for each $B_i$ by the same scaling. If $n=1$, the depth-three estimate gives $K_*'\ne0$.

For $n\ge2$, $dK(q)=0$, so the raw Hessian vanishes by~\eqref{eq:psd19}. The rank equality in Section~\ref{sec:elim} forces $y$ to be empty, since the rank of the raw Hessian is $\dim y$ at the limit. Thus $f$ is the raw function. Under a smooth invertible coordinate change the first nonconstant term transforms by substitution of the linear tangent map, by Taylor expansion. Its Hessian at the transformed direction is related by congruence, so we may test it in the displayed product coordinates.

\begin{lemma}\label{lem:products}
In these configurations with $n\ge2$, the directions $\Sigma_i=\lim B_i/r$ satisfy $\Sigma_n\cdots\Sigma_1\ne0$, and the first nonconstant term passes the test of Lemma~\ref{lem:nullity}.
\end{lemma}

\begin{proof}
The limits exist by~\eqref{eq:sectionest} and smoothness. At radial indices pass to a subsequence so that $\mathsf C_i=\lim (r/e)(f_0)_{B_i}$ exist, using~\eqref{eq:sectionest}. By~\eqref{eq:scaling}, $\langle \mathsf C_i,\Sigma_i\rangle\ge1$. This proves the product assertion for scalars. For two matrices, varying $(B_1,B_2)$ by $(T B_1,-B_2 T)$ preserves the product to first order for every fixed endomorphism $T$. After division of the derivative identity by $e$ and passage to the limit,
\[
 \langle \mathsf C_1,T \Sigma_1\rangle=\langle \mathsf C_2,\Sigma_2 T\rangle .
\]
If $\Sigma_2 \Sigma_1=0$, take $T$ to be the orthogonal projection onto $\operatorname{im}\Sigma_1$. Then $T\Sigma_1=\Sigma_1$ and $\Sigma_2T=0$, contradicting $\langle \mathsf C_1,\Sigma_1\rangle\ge1$.

Write $A_0,J_0$ for the limiting endpoints and $a_1,j$ for their increments. The squared product starts at degree at least $2n$. We identify the first term and test its Hessian at the limiting direction. In each mixed test below a form $\operatorname{tr}(\mathsf C U \mathsf E V)$ with $\mathsf C,\mathsf E\ne0$ is nonzero for suitable independent rectangular $U,V$. Indeed take $U=x y^T$, $V=z w^T$ with $w^T\mathsf Cx$ and $y^T\mathsf Ez$ nonzero.
\begin{itemize}
\item If $A_0 D J_0\ne0$, the first term is $-\operatorname{tr}(A_0D J_0 B_n\cdots B_1)$ of degree $n$. It is a nonzero polynomial by the mixed test on $B_n,B_1$ with intervening product $\Sigma_{n-1}\cdots \Sigma_2$, nonzero by the product assertion, with identity for an empty product. Thus $n=2$ here would contradict the zero Hessian. For $n\ge3$ the mixed Hessian just tested is nonzero.
\item If $A_0 D J_0=0$ and at least one endpoint is nonzero, the first term is
  $-\operatorname{tr}((a_1D J_0+A_0D j) B_n\cdots B_1)$
  of degree $n+1<2n$. For $A_0\ne0$ test $j,B_1$ with $A_0D\ne0$ and $\Sigma_n\cdots \Sigma_2\ne0$. For $J_0\ne0$ test $a_1,B_n$ with $DJ_0\ne0$ and $\Sigma_{n-1}\cdots \Sigma_1\ne0$.
\item If $A_0=J_0=0$, the first term contains $-\operatorname{tr}(a_1D j B_n\cdots B_1)$ of degree $n+2$. For $n=2$ it also contains $\tfrac12|H(q)B_2B_1P(q)|^2$, independent of $a_1,j$. For $n>2$ the squared product has higher degree. Test $a_1,j$ with $D$ and $\Sigma_n\cdots \Sigma_1$.
\end{itemize}
Each test has zero pure second derivatives and a nonzero mixed derivative, so the term is nonzero and its Hessian has a negative value on a sum or difference of the variations.
\end{proof}

This proves the assertion for hidden widths one. For $N=4$ and $d_2=1$ the retained rank is again zero. Write $K=X_3X_2$. If both vanish at the limit, Lemma~\ref{lem:products} applies. Otherwise exactly one vanishes because this product is an outer product. For the vanishing factor~\eqref{eq:sectionest} and~\eqref{eq:scaling} give a nonzero limiting direction by the radial indices. Multiplication by the other nonzero vector is injective on its variations, so $K_*'\ne0$ and Lemma~\ref{lem:cubic} applies.

\subsection{Full rank at depth four}\label{sec:fullrank}

Suppose $N=4$ and $M$ has full row or column rank. Again write $K=X_3X_2$. At least one of $H,P$ is absent, so~\eqref{eq:psd19} gives zero raw Hessian and $y$ is empty as in Section~\ref{sec:vanishing}. If both $X_2,X_3$ vanish at the limit use Lemma~\ref{lem:products}. If $K_*'\ne0$ use Lemma~\ref{lem:cubic}. We treat the remaining case.

First, $|\Psi|=O(a)$ at the section points. When $P$ is absent put $B=KA$. Then $B\to0$ and
\[
 (f_0)_J=JBB^T-DB^T .
\]
Thus $\sigma_{\min}(D)|B|\le Ca+C'|B|^2$ by~\eqref{eq:sectionest}, giving $|B|=O(a)$ and hence the claim. When $H$ is absent use $B=JK$ and $(f_0)_A=B^TBA-B^TD$ with the same estimate. By~\eqref{eq:sectionest} and $a^2=o(e)$,
\[
 -\operatorname{tr}(ADJK)\sim e,\qquad
 \langle(f_0)_J,J\rangle\sim e,\qquad
 \langle(f_0)_A,A\rangle\sim e .
\]
Indeed the squared product contributions in the last two contractions are $|JKX_1|^2$ and $|X_NKA|^2$, each at most $|\Psi|^2$. Thus if $J(q)=0$ its direction $J_*'=\lim J/r$ is nonzero by the radial indices, and likewise for $A(q)=0$.

If $X_2(q)\ne0$, \eqref{eq:psd19} gives $J(q) Z X_2(q)=0$ for every variation $Z$ of $X_3$, so $J(q)=0$. Test the cubic Hessian on an $A$ variation $a_1$ and an $X_3$ variation $Z$. Differentiating the mixed trace derivative along $\zeta$ gives
\[
 -\operatorname{tr}(a_1D J_*' Z X_2(q)),
\]
nonzero for suitable variations by the rank-one test of Lemma~\ref{lem:products}. If $X_3(q)\ne0$, \eqref{eq:psd19} gives $X_3(q)Z A(q)=0$ for all $X_2$ variations $Z$, so $A(q)=0$. The mixed test on $J$ and $X_2$ gives
\[
 -\operatorname{tr}(A_*' D j X_3(q) Z),
\]
again nonzero.

In either test the squared product has zero mixed contribution at cubic order. Indeed along the raw line through the limit in direction $\zeta$, with parameter $t$, one has $K=O(t^2)$ since $K_*'=0$. Both $\Psi$ and its endpoint derivative are $O(t^2)$, whereas the middle and mixed derivatives are bounded. The mixed derivative of $\tfrac12|\Psi|^2$ is therefore $O(t^2)$ by the product rule. The pure endpoint second derivative is $O(|K|^2)$ and the trace is linear in that endpoint. Hence the cubic has a zero pure endpoint value and a nonzero mixed value. Such a symmetric form takes negative values by adding a sufficiently small signed multiple of the other variation to the endpoint variation. The cubic is the first nonconstant term and Lemma~\ref{lem:nullity} applies.

\subsection{Proof of Theorem~\ref{thm:cases}, and of the corollary}\label{sec:thm3}

\begin{proof}[Proof of Theorem~\ref{thm:cases}]
Let the hypotheses be $\HL$ with $N$ in place of three, or $\HI$. For every start in $\mathcal B$ the iterates converge to a critical point (Proposition~\ref{prop:convergence}). Outside a null set no iterate is stationary and the limit has no negative Hessian eigenvalue (Lemma~\ref{lem:pullback}). If $N=2$ all bad critical points are strict saddles (Section~\ref{sec:lowdepth}). If $M=0$, that is $YX^T=0$ (Section~\ref{sec:active}), there are no bad critical points. Otherwise $M\ne0$ and a bad limit has positive semidefinite Hessian and retained rank $h<R_*$. If all hidden widths are one, or $N=4$ and $d_2=1$, Section~\ref{sec:vanishing} shows that starts with a bad limit form a null set. If $N=4$ and $M$ has full row or full column rank, Section~\ref{sec:fullrank} does. Convergence and restoration of inactive columns as in Section~\ref{sec:active} complete the proof. For $N=4$, $d=\operatorname{rank}X$ and $M\in\mathbb R^{d_4\times d}$, "full row or column rank" means $\operatorname{rank}M=\min(d_4,d)$.
\end{proof}

\begin{proof}[Proof of Corollary~\ref{cor:four}]
Let $N=4$ and $X\ne0$. Since $Z=U^TX$ has full row rank, $S>0$ and $Q_X^TQ_X=I_d$. The linear map $Y\mapsto YQ_X$ is onto, since $Y=M_0Q_X^T$ gives any prescribed $M_0$. Thus a maximal minor of $YQ_X$, of order $\min(d_4,d)$, is a nonzero polynomial in $Y$. Rank failure is contained in its zero set, which is null by Lemma~\ref{lem:semialg}(e). The rank condition involves only the data, so the exceptional set of $Y$ is independent of $\mathcal B$ and of the steps. At full possible rank $M$ has full row or full column rank, so Theorem~\ref{thm:cases} gives the convergence assertions, under $\HI$ and, if $X$ has full row rank, under $\HL$ with $N=4$. The bound~\eqref{eq:L} at depth four depends on $Y$.
\end{proof}

\section{Further widths: Theorem~\ref{thm:widths}}\label{app:G}

Let $N\ge4$. The two settings are $\HL$ at depth $N$ (so $X$ has full row rank) and $\HI$. In this appendix $\operatorname{Lap}f=\operatorname{tr}D^2f$ denotes the Laplacian, and $\Delta$ still means next minus current. Letters with a local meaning (for example $z$ for a limiting direction, $\mathsf h,\mathsf b$ for norms, $\lambda_k$, $\mathbb B$, $\mathcal T$, $\mathsf R$, $\mathcal A$, $\Gamma$, $\varsigma$) have the meaning given here in this appendix only.

\subsection{Statements}\label{sec:G-statements}

The following theorem contains Theorem~\ref{thm:widths} and the more general width conditions of the remark after Theorem~\ref{thm:widths} in Section~\ref{sec:intro}. In the lists below, \emph{distance} counts edges between successive marked vertices. The \emph{distance condition} is that every distance is at most two, with at most one exception, which may be three or four. The \emph{series condition} is
\begin{equation}\label{eq:series}
 \sum_{k\ge1}\eta_k^2(1+t_k)^{-2/(N-2)}<\infty .
\end{equation}

\begin{apptheorem}\label{thm:G}
Let $N\ge4$. For each prescribed schedule of $\HI$, almost every start in $\mathcal B$ converges to a global minimizer in each of the following five cases. All five cases also hold under $\HL$ at depth $N$, with the additional series condition in cases (4) and (5) unchanged.
\begin{enumerate}
\item $M$ has positive full row or full column rank. Assume that at least one entry of the cyclic list $(\operatorname{rank}M,d_1,\ldots,d_{N-1})$ equals one, and mark these entries. The distance condition holds, including the return to the first mark. A sole mark has distance $N$ to itself.
\item $d_1=d_{N-1}=1$. Mark the ones in the linear list $(d_1,\ldots,d_{N-1})$. The distance condition holds between successive marks, with no return to the first mark. Data are arbitrary.
\item Every pair of consecutive hidden widths contains a one. Data are arbitrary.
\item $d_1=d_{N-1}=1$ and~\eqref{eq:series} holds. Data and intervening widths are arbitrary.
\item $\operatorname{rank}X=d_N=1$ and~\eqref{eq:series} holds. All hidden widths are arbitrary.
\end{enumerate}
\end{apptheorem}

\begin{proof}[Proof of Theorem~\ref{thm:widths} from Theorem~\ref{thm:G}]
The first bullet of Theorem~\ref{thm:widths} is case (3). For the second, let $4\le N\le6$ and $d_1=d_{N-1}=1$: the linear distances sum to $N-2\le4$, so case (2) applies. For the third, let $N=5$ and two hidden widths equal one. Any two hidden marks give cyclic distances $(1,4)$ or $(2,3)$ up to order, and further marks only subdivide these distances. Thus case (1) applies whenever $M$ has positive full row or full column rank, which holds for fixed $X\ne0$ and almost every $Y$ by the rank argument of Corollary~\ref{cor:four} (Section~\ref{sec:thm3}). For $X=0$ the loss is constant. The fourth bullet is cases (4) and (5). The assertions about steps are in Remark~\ref{rem:steps} below.
\end{proof}

\begin{remark}\label{rem:steps}
Cases (4) and (5) include square summable steps with divergent sum and also schedules such as $\eta_k=c/\sqrt{k}$ within the prescribed bounds. For $\eta_k=c k^{-a}$ with $c>0$, bounded steps and divergent sum require $0\le a\le1$. For $a<1$, integral comparison gives $1+t_k\asymp k^{1-a}$, so~\eqref{eq:series} holds exactly when
\[
 2a+\frac{2(1-a)}{N-2}>1,
 \qquad\text{equivalently}\qquad a>\frac{N-4}{2(N-3)} .
\]
Here $\asymp$ denotes two-sided bounds by positive constants. For $a=1$ square summability gives~\eqref{eq:series}, also in agreement with the inequality. Constant steps fail~\eqref{eq:series} for every $N\ge4$. For $a=1/2$ the inequality reads $(N-3)>(N-4)$, which holds for all $N$.
\end{remark}

\subsection{Reduction}\label{sec:G-reduction}

For $d=0$ the assertion is immediate. Otherwise work in the physical active tuple $\theta=(W_1U,W_2,\ldots,W_N)$. By Section~\ref{sec:active},
\[
 L=c_X+\tfrac12|F-M|^2,\qquad
 F=\theta_N\cdots\theta_2\theta_1S^{1/2} .
\]
The active step is Euclidean gradient descent. The complementary columns are fixed, so null sets in active space lift to null sets by integration over those columns. For $M=0$ use Theorem~\ref{thm:cases}. Henceforth $M\ne0$. We may take $\mathcal B$ nonempty and omit the trivial case $L_{\mathcal B}=0$ in~\eqref{eq:L}.

In both settings Proposition~\ref{prop:convergence} gives convergence to a critical point $q$, a finite upper bound $\bar\eta$ on the steps, $t_k\to\infty$ and, for some $\rho>0$,
\[
 L-L^+\ge\rho\eta_k a^2,\qquad a=|\nabla L(\theta)|,\qquad
 \bar\eta\|D^2L(q)\|<2 .
\]
In particular $\sum_k\eta_k a_k^2<\infty$. Each step determinant is a polynomial equal to one at the origin, since the nonconstant terms of $L$ have degrees $N$ and $2N$. By Lemma~\ref{lem:pullback} finite pullbacks preserve nullity and we can discard starts converging to points with a negative Hessian eigenvalue. We can also discard eventual stationarity.

Call a nonglobal critical point bad. At every remaining bad positive semidefinite limit the retained rank $h=\operatorname{rank}F(q)$ is strictly below $R_*=\min(\operatorname{rank}M,d_1,\ldots,d_{N-1})$ by Section~\ref{sec:slice}. In case (1) the minimum is one because a mark exists. In cases (2) and (4) we have $d_1=1$, in case (3) there is a hidden width one, and in case (5) $\operatorname{rank}M=1$. Thus $h=0$ and the residual widths are the original ones. In particular $F(q)=0$. Write $e=L(\theta)-L(q)>0$ along the nonstationary sequence and $r=|\theta-q|$.

\subsubsection{The section and the limiting direction}\label{sec:G-section}

In singular bases write $M=\operatorname{diag}(D,0)$ with $D$ positive diagonal of size $\operatorname{rank}M$. Denote the factors of $F$ in these bases by $X_i$, including the input scaling in $X_1$. Put
\[
 X_1=[A\ P],\qquad X_N=\begin{pmatrix}J\\ H\end{pmatrix},\qquad
 K=X_{N-1}\cdots X_2,\qquad \Psi=X_N K X_1 .
\]
The columns of $A$ and rows of $J$ correspond to $D$. Since $h=0$ these are invertible linear coordinates on the active space. In particular, repeated positive singular values require no choice of retained directions. The excess in these coordinates is
\[
 f_0=\tfrac12|\Psi|^2-\operatorname{tr}(ADJK).
\]
At $q$, Lemma~\ref{lem:psd} and~\eqref{eq:psd19} give
\[
 K=0,\qquad J\,dK=0,\qquad dK\,A=0,\qquad
 D^2 f_0[\xi,\xi]=|H\,dK[\xi]P|^2 .
\]
Here and below an absent block gives zero in a product through its zero-dimensional space.

We recall how the test of Lemma~\ref{lem:nullity} applies. Use the countable covers for each physical Hessian rank in Section~\ref{sec:covers}, considering in each chart only limits of the centre's rank. The section solves for the middle variables in the positive Hessian block by setting their partial derivatives to zero. The restriction of $f_0$ to it is nonconstant by Lemma~\ref{lem:nonconst}. At the limit its first and second derivatives vanish. With zero physical Hessian the section is the whole space. The determinant and step hypotheses were checked above.

Outside a null set, Lemma~\ref{lem:nullity} and Theorem~\ref{thm:secant} give
\[
 a=o(r),\qquad a^2=o(e),\qquad
 \frac{\theta-q}{r}\longrightarrow z,\qquad
 e\sim l r^p,\qquad t_k\asymp r^{2-p}
\]
with $|z|=1$, $l>0$, $p>2$, where $\sim$ means a ratio tending to one. There are indices tending to infinity, the radial indices, with $a\sim pe/r$. At section points $\widetilde\theta$ at distance $O(a)$ from the iterates, \eqref{eq:sectionest} and~\eqref{eq:scaling} give
\[
 \begin{aligned}
 f_0(\widetilde\theta)&\sim e,\qquad
 |\nabla_{\rm raw} f_0(\widetilde\theta)|=O(a),\\
 K(\widetilde\theta)&=rK_\ast'+o(r),\\
 \langle (f_0)_{X_i},X_i\rangle&=f_0+\tfrac12|\Psi|^2
 \end{aligned}
\]
for every middle slot $i$. The raw gradient uses all the independent coordinates before restricting to the section. The last identity follows by scaling one slot. Since $O(a)=o(r)$, $K_\ast'$ is also the limit of $K(\theta)/r$.

If $K_\ast'\ne0$, Lemma~\ref{lem:cubic} gives a negative Hessian direction for the first nonconstant homogeneous Taylor term of the restricted function at the limiting section direction. Whenever such a direction exists, Lemma~\ref{lem:nullity} gives a null set of starts. In particular, when $D^2L(q)=0$ we can test the first nonconstant term of $L$ at $z$ directly. These nullity statements allow varying limits in the original countable charts.

In forming secants we always divide coordinate increments by the physical distance $r$. Under a smooth local diffeomorphism $\phi$, Taylor substitution gives $P_{\rm new}=P_{\rm old}\circ D\phi(q)^{-1}$ for the first nonconstant term and the limiting direction becomes $D\phi(q)z$. Thus the Hessians at the corresponding directions are congruent. We may choose coordinates at the individual limit to check the sign in the original test.

\subsubsection{A local step bound}\label{sec:G-stepbound}

Whenever $D^2L(q)=0$, continuity gives an open ball about $q$ on which $\bar\eta\|D^2L\|\le1/2$. This works also under~\eqref{eq:L}. All late step segments lie in this ball. Along such a segment, with $v=\nabla L(\theta)$ and $0\le s\le\eta_k$, we have
\[
 \frac{d}{ds}L(\theta-sv)
 =-\langle\nabla L(\theta-sv),v\rangle
 \le -|v|^2+\frac{s}{2\bar\eta}|v|^2\le-\tfrac12|v|^2 .
\]
Thus the excess is positive throughout the segment, since the excess decreases along the segment and is positive at its end point. For any two points in the ball the gradient difference has norm at most their distance divided by $2\bar\eta$, by integration on the chord. Thus for $\Phi_k(\theta)=\theta-\eta_k\nabla L(\theta)$ the triangle inequality gives
\begin{equation}\label{eq:injective}
 |\Phi_k(\theta_1)-\Phi_k(\theta_2)|
 \ge \left(1-\frac{\eta_k}{2\bar\eta}\right)|\theta_1-\theta_2|
 \ge \tfrac12|\theta_1-\theta_2| .
\end{equation}
In particular each step is injective on the ball.

\subsection{Scalar chains}\label{sec:G-chains}

\begin{lemma}\label{lem:chain}
A \emph{scalar chain} is a product $\Gamma=T_s\cdots T_1$ of independent rectangular matrices with one-dimensional initial and final spaces. Other variables may be present. Suppose $\Gamma(q)=0$ and $\Gamma\ne0$ along a sequence tending to $q$ with increments divided by $r\to0^+$ tending to $z$. Assume
\begin{equation}\label{eq:chain1}
 |\nabla \Gamma|\le C |\Gamma|/r
\end{equation}
along the sequence. Let $P_\Gamma$ be its first nonzero homogeneous Taylor term. For $s\le2$ we have $P_\Gamma(z)\ne0$. For $s\le4$ either $P_\Gamma(z)\ne0$ or $D^2P_\Gamma(z)$ takes both signs.
\end{lemma}

\begin{proof}
If $d\Gamma(q)\ne0$, then $|\nabla \Gamma|\ge c>0$ near $q$, so~\eqref{eq:chain1} gives $|\Gamma|\ge cr/C$ and the linear term is nonzero on $z$. Otherwise, if $T_1(q)\ne0$, choose a nonzero entry indexed by $i$ and use the column $b=T_2T_1$ in place of column $i$ of $T_2$. Keep $T_1$ and the remaining columns. The removed column is
\[
 T_2^{(i)}=\frac{b-\sum_{j\ne i}T_2^{(j)}(T_1)_j}{(T_1)_i}.
\]
The shortened chain has independent arrows. A nonzero last arrow is absorbed by the transposed operation. These changes have bounded inverse differentials locally, so~\eqref{eq:chain1} persists. The first nonzero Taylor term transforms by $P_{\rm new}=P_{\rm old}\circ D\phi(q)^{-1}$ and secants by $D\phi(q)$, so both alternatives, and the signs of the Hessian by congruence, are the same in the new variables. Each absorption lowers the length. At length one the differential is nonzero. We therefore reach the regular case or a chain whose two boundary arrows vanish at $q$.

Suppose all remaining arrows vanish. Put $\Sigma_i=\lim T_i/r$ and, passing to a subsequence by~\eqref{eq:chain1}, $\Gamma_i=\lim r\nabla_i \Gamma/\Gamma$. Scaling slot $i$ gives $\langle\nabla_i \Gamma,T_i\rangle=\Gamma$. The variations $R T_i,-T_{i+1}R$ in adjacent slots cancel in the product for every intermediate endomorphism $R$. Hence
\[
 \langle \Gamma_i,\Sigma_i\rangle=1,\qquad
 \langle \Gamma_i,R\Sigma_i\rangle=\langle \Gamma_{i+1},\Sigma_{i+1}R\rangle .
\]
Since the second identity holds for all $R$, put
\[
 \mathsf D_i=\Sigma_i\Gamma_i^T=\Gamma_{i+1}^T\Sigma_{i+1}\quad(1\le i<s),\qquad
 \mathsf D_0=\Gamma_1^T\Sigma_1=1,\qquad \mathsf D_s=\Sigma_s\Gamma_s^T .
\]
Then $\mathsf D_i \Sigma_i=\Sigma_i\mathsf D_{i-1}$. If $\mathsf D_{i-1}v=v\ne0$, the identity $\mathsf D_{i-1}=\Gamma_i^T\Sigma_i$ implies $\Sigma_i v\ne0$, and $\mathsf D_i(\Sigma_i v)=\Sigma_i v$. Starting with $v=1$ gives $P_\Gamma(z)=\Sigma_s\cdots\Sigma_1\ne0$. This covers all remaining chains of length at most two.

Otherwise the length is three or four. Write $\Gamma=vTu$ or $\Gamma=vTRu$, with $v,u$ vanishing at $q$. Subscripts zero denote limiting matrices. If the intervening product $E$ at $q$ is nonzero, the leading term $\delta v E\delta u$ has a nonzero mixed Hessian and zero pure blocks. Reversing one variation gives both signs. The only other possibility is length four with $T_0R_0=0$ and at least one of $T_0,R_0$ nonzero. The first term is the cubic
\[
 \delta v(\delta T R_0+T_0\delta R)\delta u .
\]
It is nonzero since the two middle variations are independent. The scaling identities and~\eqref{eq:chain1} imply $|v|,|u|\ge r/C$, so $z_v,z_u$ are nonzero. If $R_0\ne0$, the Hessian on variations of $T,u$ has quadratic value $2z_v\xi_T R_0\xi_u$. Choose $\xi_u$ with nonzero image under $R_0$ and map that image by $\xi_T$ to a vector detected by $z_v$. If $T_0\ne0$, use $2\xi_v T_0\xi_R z_u$, mapping $z_u$ outside $\ker T_0$ and choosing a row detecting the result. In each test reversing one variation changes the sign.
\end{proof}

\noindent\textbf{Products of chains.} Let $\Gamma$ be a product of scalar chains on disjoint slots, with all lengths at most two except possibly one of length three or four. Suppose $\Gamma(q)=0$, $\Gamma\ne0$ on the sequence and~\eqref{eq:chain1} holds for the product. For a factor $\Gamma^{(i)}$, differentiation in its own slots gives $\nabla_i \Gamma/\Gamma=\nabla_i \Gamma^{(i)}/\Gamma^{(i)}$, so~\eqref{eq:chain1} holds for every vanishing factor. The leading term $P_\Gamma$ is the product of their leading terms times the nonzero limiting factors, since a product of nonzero polynomials is nonzero.

If $P_\Gamma$ has degree $m\ge2$, then $D^2P_\Gamma(z)$ takes both signs. Indeed at most one leading factor can vanish at $z$. If one does, its Hessian takes both signs, and restriction to its slots multiplies that Hessian by a nonzero constant. Otherwise $D^2P_\Gamma(z)[z,z]=m(m-1)P_\Gamma(z)\ne0$ by differentiating $P_\Gamma(tz)$. In the original slots the polynomial is separately affine, so every pure slot block of its Hessian is zero. Some mixed block is therefore nonzero. Taking a sum and a difference of variations detecting this block gives both signs.

\subsection{Full effective rank, case (1)}\label{sec:G-case1}

Use Section~\ref{sec:G-section} and put $\mathcal T=\operatorname{tr}(ADJK)$. Full rank means that $P$ or $H$ is absent. Thus $D^2 f_0(q)=0$ and the physical Hessian vanishes. Also $d\Psi(q)=X_N\,dK\,X_1=0$. Indeed $J\,dK=0$ and $dK\,A=0$, and the remaining block $H\,dK\,P$ is absent. Since $\Psi(q)=0$, the squared norm has zero first and second derivatives there. It follows from criticality and the zero Hessian that $\mathcal T$ has order $m\ge3$. It is a nonzero polynomial since one can pass the first coordinate through every slot and use the first diagonal entry of $D$.

If $P$ is absent, put $\mathsf R=KA$. Then $\nabla_J\mathcal T=D\mathsf R^T$, so $\mathsf R$ has order at least $m-1$ and $\Psi=X_N\mathsf R$. If $H$ is absent, put $\mathsf R=JK$. Then $\nabla_A\mathcal T=\mathsf R^TD$ and $\Psi=\mathsf RX_1$, with the same order bound. Thus $|\Psi|^2$ has order at least $2m-2>m$ and the first term of $f_0$ is $-\mathcal T_m$, the negative of the degree $m$ term of $\mathcal T$.

We also have $|\Psi|=O(a)$ at the iterates. For $P$ absent,
\[
 \nabla_J f_0=J\mathsf R\mathsf R^T-D\mathsf R^T,\qquad
 \sigma_{\min}(D)|\mathsf R|\le C a+|J||\mathsf R|^2 ,
\]
where the constant accounts for the linear coordinates. Since $\mathsf R\to0$ and $J$ is bounded, absorb the last term to get $|\mathsf R|=O(a)$. For $H$ absent use $\nabla_A f_0=\mathsf R^T\mathsf RA-\mathsf R^TD$ to get $\sigma_{\min}(D)|\mathsf R|\le C a+|A||\mathsf R|^2$, with the same conclusion. Now $a^2=o(e)$ gives $\mathcal T\sim-e$, and boundedness of $d\Psi$ gives $|\nabla\mathcal T|=O(a)$.

Replace $J$ by $J'=DJ$, an invertible linear change. The trace is that of the cyclic product with successive arrows $A,X_2,\ldots,X_{N-1},J'$ starting at dimension $\operatorname{rank}M$. Rotate the trace to start at a marked vertex, using $\operatorname{tr}(UV)=\operatorname{tr}(VU)$ for rectangular factors. At each subsequent mark the product since the preceding mark is a scalar. Hence $\mathcal T$ is the product of the scalar chains between successive marks, including the chain across the original starting vertex when it lies inside a gap. Each arrow occurs once. For a sole mark this is one chain of length $N$. At radial indices $|\nabla\mathcal T|=O(e/r)=O(|\mathcal T|/r)$. Lemma~\ref{lem:chain} applies by the cyclic distance condition and gives both Hessian signs for $\mathcal T_m$. The negative direction for $-\mathcal T_m$ proves case (1) of Theorem~\ref{thm:G} by Section~\ref{sec:G-section}.

\subsection{Consecutive hidden widths, case (3)}\label{sec:G-case3}

Here the original widths suffice by Section~\ref{sec:G-reduction}. We first reduce the middle chain to independent matrix factors which all vanish at the limit. The new endpoints will be independent of these factors. We keep track of the original $K$ because the cubic test uses its first variation.

\subsubsection{Independent factors}

Mark every hidden vertex of width one. The first mark is vertex 1 or 2, the last is $N-1$ or $N-2$, and the gaps are at most two. Between successive marks there is one scalar arrow or a row times a column. Write the original product as
\[
 K=\mathsf c\Big(\prod_i s_i\Big)\mathsf w ,
\]
where $s_i$ are these scalars, $\mathsf w=X_2$ is a row if the first mark is 2, and $\mathsf c=X_{N-1}$ is a column if the last mark is $N-2$. An absent end is the scalar one and an empty product is one. The end arrows, when both present, are distinct even at depth four.

Keep every nonzero limiting scalar factor as a function of its original slots. If $s_i(q)=0$ and $ds_i(q)\ne0$, use $s_i$ as one coordinate, replacing an entry with nonzero partial derivative and retaining all other entries. This is locally invertible by the inverse function theorem. If $s_i(q)=0$ and $ds_i(q)=0$, the factor must be a row times a column. Differentiating in each shows that both vanish. Retain the two independent zero factors in their original order.

Keep a vanishing end row or column as a zero factor. For a row $\mathsf w$ nonzero at $q$, replace one row of $X_1$ by $\mathsf wX_1$, retaining $\mathsf w$ and the other rows. A nonzero entry of $\mathsf w$ allows recovery of the replaced row by subtraction and division. The column operation replaces one column of $X_N$ by $X_N\mathsf c$ using a nonzero entry of $\mathsf c$. Finally multiply the new first endpoint by the product of the nonvanishing scalars. Division recovers it since the scalar slots were retained. All these operations preserve $\Psi$ and hence its pairing with $\operatorname{diag}(D,0)$. The extra coordinates are passive in $f_0$.

Denote the new endpoints again by $[A\ P]$ and $[J^T\ H^T]^T$, and the remaining independent factors by $B_1,\ldots,B_n$ in order of application. With $\widehat K=B_n\cdots B_1$ we have
\[
 B_i(q)=0,\qquad
 \Psi=\begin{pmatrix}J\\H\end{pmatrix}\widehat K[A\ P],\qquad
 f_0=\tfrac12|\Psi|^2-\operatorname{tr}(ADJ\widehat K).
\]
At least one zero factor occurs. Otherwise the original $K(q)$ is a nonzero scalar times an outer product of nonzero end factors, contrary to Section~\ref{sec:G-section}. The original $K$ is recovered from $\widehat K$ by multiplying by the nonvanishing scalars and restoring any absorbed outer column on the left and row on the right. At the limit this multiplication is injective on variations of $\widehat K$ since each restored column has a left inverse and each restored row a right inverse.

\subsubsection{The product of directions}

Work at the section points of Section~\ref{sec:G-section}. The raw gradient bound in~\eqref{eq:sectionest} persists by boundedness of the inverse differential. Scaling $B_i$ gives~\eqref{eq:scaling} in the new variables since $\Psi$ is linear in each $B_i$. The limits $\Sigma_i=\lim B_i/r$ exist by smoothness and the section secant. Along radial indices take a subsequence on which $\mathsf C_i=\lim (r/e)(f_0)_{B_i}$ exist, possible since $a=O(e/r)$. Then
\[
 \langle \mathsf C_i,\Sigma_i\rangle
 =\lim\frac{f_0+\tfrac12|\Psi|^2}{e}\ge1 .
\]
For $n=1$ this makes $\Sigma_1\ne0$. Since $\widehat K(q)=0$, varying the absorbed multipliers contributes zero to the first variation of $K$. The injectivity above therefore gives $K_\ast'\ne0$ for the original product, so the cubic test of Section~\ref{sec:G-section} applies. For $n\ge2$, $dK(q)=0$ since every differentiated product still contains a zero factor. The physical Hessian is zero and the section is the whole active space.

We claim $\Sigma_n\cdots\Sigma_1\ne0$. Let $\mathcal E_i$ be the successive spaces, so $\Sigma_i:\mathcal E_{i-1}\to\mathcal E_i$. For arbitrary endomorphisms $T_i$ of the internal spaces put $T_0=T_n=0$. The variations $T_iB_i-B_iT_{i-1}$ telescope in the product. Divide the resulting derivative identity for $f_0$ by $e$ and pass to the limit to get
\[
 \sum_{i=1}^n\langle \mathsf C_i,T_i \Sigma_i-\Sigma_i T_{i-1}\rangle=0 .
\]
Suppose the product were zero. Let $\mathcal U_0=\mathcal E_0$ and $\mathcal U_i=\Sigma_i \mathcal U_{i-1}$, so $\mathcal U_n=0$. Choose complements $\mathcal V_i$ of $\mathcal U_i$ backwards, starting with $\mathcal V_n=\mathcal E_n$, such that $\Sigma_i\mathcal V_{i-1}\subset\mathcal V_i$. Indeed, given $\mathcal V_i$, decompose $\Sigma_i v=u+w$ with $u\in \mathcal U_i$, $w\in \mathcal V_i$. Choose $u'\in \mathcal U_{i-1}$ with $\Sigma_i u'=u$. Then $v-u'$ represents the same class as $v$ modulo $\mathcal U_{i-1}$ and maps into $\mathcal V_i$. Lifting a basis of the quotient this way gives $\mathcal V_{i-1}$. The projections $\Pi_i$ onto $\mathcal U_i$ along $\mathcal V_i$ satisfy $\Pi_i \Sigma_i=\Sigma_i \Pi_{i-1}$, $\Pi_0=I$, $\Pi_n=0$. Taking $T_i=\Pi_i$ only at internal vertices leaves just $\langle \mathsf C_1,\Sigma_1\rangle=0$, a contradiction.

\subsubsection{The Hessian test}

Let $A_0,J_0$ be the endpoint values at $q$ and $a_1,j$ their increments. The squared product has order at least $2n$. We use the fact that $\operatorname{tr}(\mathsf C U \mathsf E V)$ is nonzero for suitable independent variations $U,V$ whenever $\mathsf C,\mathsf E$ are nonzero. Indeed for $U=x y^T$, $V=z w^T$ it equals $(w^T\mathsf Cx)(y^T\mathsf Ez)$ and both factors can be chosen nonzero. Every consecutive subproduct of the $\Sigma_i$ is nonzero since their whole product is nonzero.
\begin{itemize}
\item If $A_0DJ_0\ne0$, the term of degree $n$ is $-\operatorname{tr}(A_0DJ_0 B_n\cdots B_1)$. Test its mixed derivative in $B_n,B_1$ with intervening product $\Sigma_{n-1}\cdots \Sigma_2$, the identity for an empty product. The test is nonzero, so this is the leading term and $n=2$ would contradict the zero Hessian.
\item If $A_0DJ_0=0$ and at least one endpoint block is nonzero, the term of degree $n+1<2n$ is $-\operatorname{tr}((a_1DJ_0+A_0Dj)B_n\cdots B_1)$. For $A_0\ne0$ test $j,B_1$ with $A_0D\ne0$ and $\Sigma_n\cdots \Sigma_2\ne0$. For $J_0\ne0$ test $a_1,B_n$ with $DJ_0\ne0$ and $\Sigma_{n-1}\cdots \Sigma_1\ne0$. Thus this term is nonzero and leading.
\item If $A_0=J_0=0$, the term of degree $n+2$ contains $-\operatorname{tr}(a_1Dj B_n\cdots B_1)$. For $n>2$ the squared product has higher order. For $n=2$ the additional term is $\tfrac12|H(q)B_2B_1P(q)|^2$, independent of $a_1,j$. Testing $a_1,j$ with $D$ and $\Sigma_n\cdots \Sigma_1$ gives a nonzero mixed derivative, so the displayed degree is the first.
\end{itemize}
In every test the pure second derivatives in the indicated slots vanish. The mixed derivative gives both signs on a sum and a difference of the variations. By the coordinate invariance and nullity test of Section~\ref{sec:G-section} this proves case (3).

\subsection{Two scalar boundary widths, cases (2) and (4)}\label{sec:G-case24}

Return to physical active variables $\theta=(x,y)$, where $x=(v,w)$ consists of the last column weight $v=\theta_N$ and the transpose $w=(\theta_1)^T$ of the first active row. Let $y$ consist of the middle weights. Put
\[
 K(y)=\theta_{N-1}\cdots\theta_2,\qquad
 \mathcal C(x)=v^TM S^{1/2}w,\qquad B_0(x)=|v|^2 w^TSw .
\]
Here $K$ is scalar, $K(q_y)=0$ by Section~\ref{sec:G-section}, and $\mathcal C$ is a nonzero bilinear form since $S$ is invertible and $M\ne0$. With $F=K v w^TS^{1/2}$,
\[
 e=\tfrac12 B_0 K^2-\mathcal CK,\qquad
 K(B_0K-\mathcal C)=e+\tfrac12 B_0 K^2\ge e>0 .
\]
In particular both factors on the left are nonzero and of the same sign. At radial indices,
\[
 |B_0K-\mathcal C|\,|\nabla K|=|\nabla_y e|\le a
 \le C_\ast e/r\le C_\ast |K|\,|B_0K-\mathcal C|/r ,
\]
and hence
\begin{equation}\label{eq:gradK}
 |\nabla K|\le C_\ast |K|/r .
\end{equation}
If $dK(q_y)\ne0$, then $|K|\ge c r$ at radial indices. Since the section points differ from the physical points by $o(r)$ and $K$ has bounded differential locally, we get $K_\ast'\ne0$ and Section~\ref{sec:G-section} excludes these tails up to a null set. Henceforth $dK(q_y)=0$, so $D^2L(q)=0$ by Section~\ref{sec:G-section}. By Section~\ref{sec:G-stepbound}, $K$ has constant sign on all sufficiently late step segments, since $K=0$ would give $e=0$.

Let $m\ge2$ be the order of $K$ at $q_y$, with first term $P_K$, and $j\in\{0,1,2\}$ the order of $\mathcal C$ at $q_x$, with first term $Q_{\mathcal C}$ (possibly constant). Both polynomials are nonzero. The first term of $e$ is
\begin{equation}\label{eq:firstterm}
 -Q_{\mathcal C}P_K+\mathbf 1_{\{m=j=2\}}\tfrac12 B_0(q_x)P_K^2 .
\end{equation}
If $j=0$ then $D^2K(q_y)=0$ and $m\ge3$, since $D^2e(q)=-\mathcal C(q_x)D^2K(q_y)$ on the middle variables has to vanish. To see~\eqref{eq:firstterm}, the product $\mathcal CK$ starts in degree $m+j\le2m$, and the square contributes at this degree only if $m=j=2$. In that case the dependence of $Q_{\mathcal C}P_K$ on the endpoint increments prevents cancellation.

Write $z=(z_x,z_y)$ for the limiting secant. If $j=0$ then $Q_{\mathcal C}(z_x)\ne0$. If $j=1$, the endpoint gradient
\[
 \nabla_x e=K(K\nabla B_0/2-\nabla \mathcal C)
\]
has norm at least $c|K|$ late since $\nabla \mathcal C(q_x)\ne0$. Thus $|K|\le c' e/r$ at radial indices, giving $|B_0K/2-\mathcal C|=e/|K|\ge r/c'$. As $K=O(r^2)$ and $\mathcal C/r\to Q_{\mathcal C}(z_x)$, again $Q_{\mathcal C}(z_x)\ne0$.

Suppose $m=2$. The nonzero quadratic $P_K$ has zero pure slot blocks since $K$ is separately linear. Its Hessian therefore takes both signs. For $j<2$ the middle Hessian of~\eqref{eq:firstterm} is $-Q_{\mathcal C}(z_x)D^2P_K$, which settles this case. For $j=2$ and $P_K(z_y)\ne0$, the endpoint Hessian is $-P_K(z_y)D^2Q_{\mathcal C}$, which takes both signs since $Q_{\mathcal C}$ is nonzero and bilinear. If $P_K(z_y)=0$, then $K/r^2\to0$, and division of~\eqref{eq:gradK} by $r$ along radial indices gives $\nabla P_K(z_y)=0$. Both terms of $D^2(P_K^2)=2\nabla P_K\nabla P_K^T+2P_K D^2P_K$ vanish there. Thus for $Q_{\mathcal C}(z_x)\ne0$ the middle Hessian again takes both signs.

For $m>2$ in case (2), cut $K$ at all the marked vertices of the linear list. Its endpoints are marked, and each intervening chain has scalar ends and its own independent arrows. By~\eqref{eq:gradK} and Section~\ref{sec:G-chains}, $D^2P_K(z_y)$ takes both signs. For $Q_{\mathcal C}(z_x)\ne0$ the middle Hessian of~\eqref{eq:firstterm} is again $-Q_{\mathcal C}(z_x)D^2P_K(z_y)$. All these sign tests give nullity by Section~\ref{sec:G-section}.

This leaves $m>2$ with $Q_{\mathcal C}(z_x)\ne0$ in case (4), treated in Section~\ref{sec:G-series}, and the following possibility common to (2) and (4),
\begin{equation}\label{eq:vanishingendpoint}
 j=2,\qquad Q_{\mathcal C}(z_x)=0,\qquad \mathcal C=o(r^2),\qquad K=o(r^2).
\end{equation}
Indeed $\mathcal C/r^2\to Q_{\mathcal C}(z_x)$ for $j=2$, and the last estimate follows from $m>2$ or from $m=2$ with $P_K(z_y)=0$.

\subsection{Vanishing endpoint term on the limiting direction}\label{sec:G-vanishing}

Replace $K,\mathcal C$ simultaneously by their negatives if necessary so that $K>0$ late. This leaves $e$ unchanged. Put $\mathcal A=D^2\mathcal C$ (since $j=2$, $\mathcal Aq_x=0$, so $q_x\in\ker\mathcal A$). The symmetric matrix $\mathcal A$ has positive and negative eigenvalues since the nonzero bilinear form takes both signs. Let $u$ be the orthogonal projection of $x$ onto $(\ker\mathcal A)^\perp$. Then
\[
 \nabla \mathcal C=\mathcal Ax=\mathcal Au,\qquad \mathcal C=\tfrac12u^T\mathcal Au,\qquad u(q_x)=0 .
\]
On this range $\mathcal A$ is invertible. At radial indices the endpoint gradient and $e/K=B_0K/2-\mathcal C$ give
\[
 |u|\le c_1(K+a/K)\le c_2\big(K+(K+|\mathcal C|)/r\big).
\]
First $u=o(r)$ on these indices since $K,|\mathcal C|=o(r^2)$. Next $|\mathcal C|/r\le\|\mathcal A\|(|u|/r)|u|/2$, so its contribution can be absorbed on the left. With $g=\nabla K$, equation~\eqref{eq:gradK} now gives at radial indices
\begin{equation}\label{eq:radialsizes}
 |u|=O(K/r)=o(\sqrt K),\qquad |g|^2=O(K^2/r^2)=o(K).
\end{equation}
We extend these estimates to the entire tail before comparing trajectories.

\subsubsection{The middle gradient}

Set $\lambda_k=\eta_k(B_0K-\mathcal C)>0$ and $\mathsf H_*=D^2K(q_y)$. Then $\lambda_k\to0$ and
\[
 y^+=y-\lambda_k g,\qquad
 g^+=(I-\lambda_k(\mathsf H_*+o(1)))g,\qquad
 K-K^+=(1+o(1))\lambda_k |g|^2 .
\]
Indeed the gradient formula uses the average Hessian on the middle segment and the scalar Taylor remainder is $O(\lambda_k^2|g|^2)$ there. Thus $K$ decreases late. Scaling any middle slot gives $\langle\nabla_{\theta_i}K,\theta_i\rangle=K>0$, so $g\ne0$. Also $g\to0$ since $dK(q_y)=0$. The bound $|g^+|\ge(1-c_3\lambda_k)|g|$ forces $\sum_k\lambda_k=\infty$. Otherwise the product of these lower bounds from a sufficiently late index would be positive, by $\log(1-s)\ge-2s$ for $0\le s\le1/2$.

We prove $|g^+|/|g|=1+o(\lambda_k)$. For $\mathsf H_*=0$ this follows directly. Otherwise let $\gamma$ be its smallest nonzero absolute eigenvalue. In the recurrence for $g$ the error relative to $(I-\lambda_k\mathsf H_*)g$ has norm at most $\varepsilon_k\lambda_k |g|$ with $\varepsilon_k\to0$. Use the orthogonal negative, zero and positive spectral spaces of $\mathsf H_*$, omitting any empty component.

Fix $\varsigma>0$. Write $\mathsf h$ for the negative component norm and $\mathsf b$ for the norm of the other components together. For late steps,
\[
 \mathsf h^+\ge(1+\gamma\lambda_k)\mathsf h-\varepsilon_k\lambda_k|g|,\qquad
 \mathsf b^+\le \mathsf b+\varepsilon_k\lambda_k|g|.
\]
If $\mathsf h\ge\varsigma \mathsf b$, then $|g|\le(1+1/\varsigma)\mathsf h$. Taking $\varepsilon_k(1+\varsigma)(1+1/\varsigma)\le\gamma/2$ gives $\mathsf h^+\ge(1+\gamma\lambda_k/2)\mathsf h$ and $\mathsf h^+\ge\varsigma \mathsf b^+$. Entry into this cone late would keep $\mathsf h$ positive and increasing, contradicting $g\to0$. Thus the negative component is $o(|g|)$.

Now write $\mathsf h$ for the positive component norm and $\mathsf b$ for the remaining norm. For late steps the positive multipliers lie in $[0,1-\gamma\lambda_k]$, so
\[
 \mathsf h^+\le(1-\gamma\lambda_k)\mathsf h+\varepsilon_k\lambda_k|g|,\qquad
 \mathsf b^+\ge \mathsf b-\varepsilon_k\lambda_k|g|.
\]
If $\mathsf h\le\varsigma \mathsf b$, then $|g|\le(1+\varsigma)\mathsf b$ and
\[
 \mathsf h^+-\varsigma \mathsf b^+\le
 \lambda_k \mathsf b\big(-\gamma\varsigma+\varepsilon_k(1+\varsigma)^2\big)\le0
\]
eventually. If this cone is never entered on a late tail, then $|g|\le(1+1/\varsigma)\mathsf h$ and $\mathsf h^+\le(1-\gamma\lambda_k/2)\mathsf h$ there. Squaring gives $\mathsf h^2-(\mathsf h^+)^2\ge(\gamma\lambda_k/2)\mathsf h^2$ late, whence
\[
 \sum_{i\ge k}\lambda_i |g_i|^2\le c_4 |g_k|^2 .
\]
Here $g_i$ denotes the middle gradient $\nabla K(y_i)$ at time $i$. Summing the decrement of $K$ to its limit zero yields $K_k\le 2c_4|g_k|^2$, contradicting~\eqref{eq:radialsizes} along radial indices. Thus the cone is entered and preserved for each $\varsigma$, so the positive component is $o(|g|)$ too.

It follows that $\mathsf H_*g=o(|g|)$, proving the claimed ratio. Given any $\epsilon>0$, eventually $|g|^2-|g^+|^2\le\epsilon\lambda_k |g|^2$. Sum to infinity and use $K-K^+\ge\lambda_k |g|^2/2$ to obtain $|g|^2\le2\epsilon K$. Consequently
\begin{equation}\label{eq:gtail}
 |g|=o(\sqrt K)
\end{equation}
on the entire tail.

\subsubsection{The endpoint projection}

Put $\mathsf s_k=\eta_k K$. Projecting the endpoint update gives
\[
 u^+=(I+\mathsf s_k\mathcal A)u+O(\mathsf s_kK)
\]
since $\nabla B_0$ is bounded on the tail. For the norms $\mathsf h_+,\mathsf h_-$ on the positive and negative spaces of $\mathcal A$ there are $c,\mathsf d>0$ such that late
\[
 \mathsf h_+^+\ge(1+c\mathsf s_k)\mathsf h_+-\mathsf d\mathsf s_kK,\qquad
 \mathsf h_-^+\le(1-c\mathsf s_k)\mathsf h_-+\mathsf d\mathsf s_kK .
\]
Indeed $\mathsf s_k\to0$ and we may use the smallest absolute nonzero eigenvalue for $c$. Since $K$ decreases, $\mathsf h_+\le2\mathsf dK/c$ late. A strict reverse inequality would persist with $\mathsf h_+^+\ge(1+c\mathsf s_k/2)\mathsf h_+$, contradicting $u\to0$.

Fix $0<\varsigma\le1$. While $\mathsf h_-\le\varsigma\sqrt K$, the bound on $\mathsf h_+$ gives $|\mathcal C|\le\|\mathcal A\|(\mathsf h_+^2+\mathsf h_-^2)/2=O(K)$ uniformly in $\varsigma$. Hence $\lambda_k=O(\mathsf s_k)$ and~\eqref{eq:gtail} with the decrement formula gives $K^+\ge K(1-o(\mathsf s_k))$. For sufficiently late times $\sqrt{K^+/K}\ge1-c\mathsf s_k/2$ and $\mathsf d\sqrt K\le c\varsigma/2$, so
\[
 \mathsf h_-^+\le(1-c\mathsf s_k)\varsigma\sqrt K+\mathsf d\mathsf s_kK
 \le (1-c\mathsf s_k/2)\varsigma\sqrt K\le\varsigma\sqrt{K^+}.
\]
Equation~\eqref{eq:radialsizes} gives an entry time this late for every $\varsigma$. Hence $\mathsf h_-=o(\sqrt K)$ and $\mathsf h_+=O(K)$, proving
\begin{equation}\label{eq:tailsizes}
 |u|=o(\sqrt K),\qquad |\mathcal C|=o(K),\qquad
 \sum_k\eta_k K_k=\infty .
\end{equation}
The last assertion follows from $\lambda_k=O(\mathsf s_k)$ on the whole tail and $\sum_k\lambda_k=\infty$.

\subsubsection{Expansion of differences}

Fix the sign choice and a reference limit $q_0=(x_0,y_0)$ of the kind under consideration. Set
\[
 \mathsf H_0=D^2 K(y_0),\qquad \mathsf T_0=\operatorname{diag}(\mathcal A,-B_0(x_0)\mathsf H_0).
\]
The positive spectral space of $\mathsf T_0$ is nonempty because of $\mathcal A$. Let $\beta>0$ be its least positive eigenvalue. Write the difference of two states as $\mathsf p'+\mathsf z'$ in this space and its orthogonal complement. We compare states in a ball about $q_0$ satisfying
\[
 0<K_i\le\varsigma,\qquad |u_i|+|g_i|\le\varsigma\sqrt{K_i}\quad(i=1,2)
\]
where subscripts refer to the two states, $0<\varsigma\le1$ and $K_\ast=\max(K_1,K_2)$. In the ball require $\|D^2 K-\mathsf H_0\|\le\epsilon$ and $|B_0-B_0(x_0)|\le\epsilon$. Bounds on all derivatives used below can first be fixed on a larger bounded ball.

Suppose $|\mathsf z'|\le|\mathsf p'|$. The chord length $d'$ is at most $\sqrt2|\mathsf p'|$. The endpoint part of $\mathsf p'$ has norm at most $|u_1-u_2|\le2\varsigma\sqrt{K_\ast}$. The middle part is zero if $B_0(x_0)=0$ or $\mathsf H_0$ has no negative eigenvalues. Otherwise it is the projection onto the negative space of $\mathsf H_0$. With $c_5$ the reciprocal of the smallest absolute negative eigenvalue, its norm is at most
\[
 c_5 |\mathsf H_0(y_1-y_2)|
 \le c_5\big(2\varsigma\sqrt{K_\ast}+\epsilon d'\big),
\]
by integrating the Hessian to compute $g_1-g_2$. Use $c_5=0$ for the zero projection. With $\sqrt2 c_5\epsilon\le1/2$ we can absorb the term in $d'$ to obtain $d'\le c_6\varsigma\sqrt{K_\ast}$, with $c_6$ independent of further decreases in $\epsilon$. Along the chord, linearity of $u$ and boundedness of $D^2 K$ give $|u|+|g|=O(\varsigma\sqrt{K_\ast})$. Integrating $g$ from the endpoint with larger $K$ yields $K=K_\ast+O(\varsigma^2 K_\ast)$ throughout.

For the negative gradient field $\mathcal W=-\nabla L$ the four blocks of its derivative are
\[
 \begin{aligned}
 (D\mathcal W)_{xx}&=K\mathcal A-\tfrac12 K^2D^2 B_0,\\
 (D\mathcal W)_{xy}&=(\mathcal Ax-K\nabla B_0)g^T,\\
 (D\mathcal W)_{yx}&=g(\mathcal Ax-K\nabla B_0)^T,\\
 (D\mathcal W)_{yy}&=(\mathcal C-B_0K)D^2K-B_0gg^T .
 \end{aligned}
\]
Indeed the negative gradient in these variables is
\[
 \mathcal W=\big(K\mathcal Ax-\tfrac12K^2\nabla B_0,\ (\mathcal C-B_0K)g\big).
\]
Subtract $K_\ast\mathsf T_0$ from $D\mathcal W$. The endpoint block has norm $O(|K-K_\ast|+K^2)$ and the mixed blocks have norm $O((|u|+|K|)|g|)$ since $\mathcal Ax=\mathcal Au$. For the middle block use $|\mathcal C|\le\|\mathcal A\||u|^2/2$ and the two bounds involving $\epsilon$. This gives
\[
 O\big(|u|^2+|g|^2+|K-K_\ast|+\epsilon K_\ast\big).
\]
Thus $\|D\mathcal W-K_\ast\mathsf T_0\|\le c_7K_\ast(\varsigma^2+\varsigma+\epsilon)$ on the chord, using $K_\ast\le\varsigma$. Choose $\epsilon$ and then $\varsigma$ small enough to make this at most $\beta K_\ast/(4\sqrt2)$ and to have $\bar\eta\varsigma\|\mathsf T_0\|\le1$.

For a common step, integration on the chord shows that the new difference is $(I+\eta_k K_\ast\mathsf T_0)(\mathsf p'+\mathsf z')$ up to an error of norm at most $\beta\eta_k K_\ast |\mathsf p'|/4$. The linear part expands the positive space by at least $1+\beta\eta_k K_\ast$ and has norm at most one on its complement. Hence
\[
 |(\mathsf p')^+|\ge(1+3\beta\eta_k K_\ast/4)|\mathsf p'|,\qquad
 |(\mathsf z')^+|\le(1+\beta\eta_k K_\ast/4)|\mathsf p'| .
\]
This preserves the cone. For two tails obeying the restrictions forever and satisfying~\eqref{eq:tailsizes}, $\sum_k\eta_k K_\ast=\infty$ since the maximum dominates either value at each step. The expansion factors have divergent product by $\log(1+s)\ge s/(1+s)$ for bounded $s\ge0$. Thus a nonzero difference in this cone would grow without bound inside a bounded ball.

For each sign take a countable subcover of the possible limits by the open balls just chosen. At each integer entry time and for each ball, consider the entry states staying there and satisfying the smallness restrictions forever with $\sum_k\eta_k K_k=\infty$ from that time. This set is Borel by continuity of finite iterates and countable tests on the partial sums. Two distinct points with the same complementary projection would start in the cone, which is impossible. Each fibre thus contains at most one point. Since the positive space has positive dimension, integration over the complementary projection gives measure zero~(M2). Equations~\eqref{eq:gtail} and~\eqref{eq:tailsizes} ensure eventual entry into one such set for each tail considered here. Finite pullbacks preserve nullity by Lemma~\ref{lem:pullback}. This finishes the common endpoint case and completes case (2).

\subsection{The series condition, cases (4) and (5)}\label{sec:G-series}

\subsubsection{A scalar product inequality}

For a scalar chain $\Gamma=T_s\cdots T_1$ of length $s\ge2$ in independent Euclidean matrix slots,
\begin{equation}\label{eq:productineq}
 |\Gamma|^{s-1}\le\prod_{i=1}^s|\nabla_i \Gamma|\le|\nabla \Gamma|^s .
\end{equation}
Identify the one-dimensional end spaces and concatenate $s-1$ copies of the chain. For slot $i$ write $\Gamma=L_i T_i R_i$ with the products after and before that slot. Differentiating gives $\nabla_i \Gamma=(R_i L_i)^T$ by cyclicity of the trace. Thus a string of $s-1$ consecutive arrows starting just after slot $i$ has product $(\nabla_i \Gamma)^T$. The concatenation giving $\Gamma^{s-1}$ splits into $s$ such strings. The windows start at positions $k(s-1)+1$, $k=0,\ldots,s-1$, which are distinct modulo $s$, so each slot occurs exactly once as the omitted slot. Submultiplicativity of the Frobenius norm proves the first inequality and the second follows by bounding each partial norm by the total norm. In particular, if $\Gamma\ne0$ and $|\nabla \Gamma|\le C |\Gamma|/r$, then $|\Gamma|\ge C^{-s}r^s$.

\subsubsection{A volume argument on tails}

Consider tails as in Section~\ref{sec:G-section} for which
\begin{equation}\label{eq:volumehyp}
 D^2L(q)=0,\qquad p\le N,\qquad
 \sum_k\eta_k|\operatorname{Lap}L(\theta_k)|<\infty,\qquad \mathsf G(q)=0
\end{equation}
with $\mathsf G$ a fixed nonzero polynomial. Under~\eqref{eq:series} their starts form a null set.

Indeed $t_k\asymp r_k^{2-p}$ implies
\[
 r_k^2=O\big((1+t_k)^{-2/(p-2)}\big)
      =O\big((1+t_k)^{-2/(N-2)}\big).
\]
Since the third derivative is bounded near $q$ and the Hessian vanishes at $q$, $\|D^2L(\theta_k)\|=O(r_k)$. Thus~\eqref{eq:series} gives
\[
 \sum_k\eta_k^2\|D^2L(\theta_k)\|^2<\infty .
\]
Cover the possible limits by countably many bounded open balls as in Section~\ref{sec:G-stepbound}. Fix one ball $\mathbb B$ and an integer entry time $k_0$ from which all iterates stay in it. Each step $\Phi_k$ is injective on the ball and all eigenvalues of $\eta_k D^2L$ there have absolute value at most $1/2$. For $|s|\le1/2$ one has $\log(1-s)\ge-s-s^2$, by differentiating the difference. Applying this to each eigenvalue and writing $\mathsf n$ for the active dimension gives
\[
 \log\det D\Phi_k(\theta_k)
 \ge -\eta_k|\operatorname{Lap}L(\theta_k)|-\mathsf n\eta_k^2\|D^2L(\theta_k)\|^2 .
\]
By summability and the chain rule, the determinants of all finite compositions starting at $k_0$ have a positive lower bound along this tail. The bound can depend on the entry state.

For each positive integer $n'$ take the set of entry states whose iterates stay in $\mathbb B$, converge to a zero of $\mathsf G$ in $\overline{\mathbb B}$, and have all these determinants at least $1/n'$. This is Borel. Convergence is the condition that for every positive integer $m'$ there is an index after which all pairwise distances are less than $1/m'$. Also $\mathsf G(\theta_k)\to0$ is a countable test, and the finite maps and determinants are continuous. Let $\mathcal O$ be an open neighbourhood of the compact set $\overline{\mathbb B}\cap\{\mathsf G=0\}$. Restrict the entry set further to points whose iterates from time $l\ge k_0$ onward lie in $\mathcal O$. The map to time $l$ is injective on the open set where the finite trajectory through time $l$ stays in $\mathbb B$, by stepwise injectivity there. Its derivative is invertible there. Change of variables on this open set shows that the restricted entry set has volume at most $n'\operatorname{vol}(\mathcal O)$, since its image lies in $\mathcal O$ and its Jacobian determinant is at least $1/n'$.

These restricted sets increase to the whole entry set as $l\to\infty$. The compact zero set is null since $\mathsf G$ is a nonzero polynomial (Lemma~\ref{lem:semialg}(e)), so $\mathcal O$ can have arbitrarily small volume. This proves nullity for each $n'$. Take the union over $n'$, balls and integer entry times and use the finite pullback result of Lemma~\ref{lem:pullback}. This argument uses injectivity only after entry, so it applies in both step settings.

\subsubsection{Completion of case (4)}

By Section~\ref{sec:G-case24} it remains to consider $m>2$ and $Q_{\mathcal C}(z_x)\ne0$. Then $|\mathcal C|\asymp r^j$ since $\mathcal C/r^j\to Q_{\mathcal C}(z_x)$, whereas $K=O(r^m)=o(r^j)$. Consequently
\[
 e\asymp |K|r^j,\qquad |B_0K-\mathcal C|\asymp r^j,\qquad
 |K|\asymp r^{p-j},\qquad p\ge m+j>2j .
\]
The lower bound on $p$ follows from $e=O(r^{m+j})$ and $e\sim l r^p$. Apply~\eqref{eq:productineq} to $K$ with $s=N-2$ at radial indices using~\eqref{eq:gradK}. We get $|K|\ge c r^s$, hence $p-j\le s$ and $p\le s+j\le N$.

Set $\lambda_k=\eta_k(B_0K-\mathcal C)$. This is bounded and has the sign of $K$. With $g=\nabla K$ the middle step is $y^+=y-\lambda_kg$. Since $m>2$, $D^2 K(q_y)=0$. The supremum of its norm on these step segments tends to zero, giving
\[
 K^+=K-\lambda_k |g|^2+o(1)\lambda_k^2|g|^2 .
\]
By the sign constancy in Section~\ref{sec:G-case24}, for all sufficiently late steps
\[
 |K|-|K^+|\ge\tfrac12\eta_k|B_0K-\mathcal C|\,|g|^2
             \ge c\eta_k r^j |g|^2 .
\]
For large dyadic $T=2^l$ sum over $T\le t_k<2T$. Throughout this block $r\asymp T^{-1/(p-2)}$ and $|K|=O(T^{-(p-j)/(p-2)})$. The decrements telescope to at most the initial $|K|$ of the block. Thus
\[
 \sum_{T\le t_k<2T}\eta_k |g_k|^2
 =O\big(T^{-(p-2j)/(p-2)}\big).
\]
The sum of steps in the block is at most $T+\bar\eta$, so
\[
 \sum_{T\le t_k<2T}\eta_k K_k^2
 =O\big(T^{1-2(p-j)/(p-2)}\big).
\]
The first exponent is negative since $p>2j$ and the second is $(2j-p-2)/(p-2)<0$. Both estimates are summable over dyadic blocks. The separate linearity of $K,\mathcal C$ gives $\operatorname{Lap}K=\operatorname{Lap}\mathcal C=0$. Since $K$ uses only middle variables and $B_0,\mathcal C$ only endpoints, differentiation of the excess in Section~\ref{sec:G-case24} gives
\[
 \operatorname{Lap}L=B_0|\nabla K|^2+\tfrac12 K^2\operatorname{Lap}B_0 .
\]
The endpoint coefficients are bounded on the convergent tail. Hence $\sum_k\eta_k|\operatorname{Lap}L(\theta_k)|<\infty$. The physical Hessian vanishes by Section~\ref{sec:G-case24}, and the polynomial $K$ vanishes at $q$ but is nonzero on a chain passing the first coordinate through every slot. Thus~\eqref{eq:volumehyp} holds with $\mathsf G=K$. The volume argument completes case (4).

\subsubsection{Case (5)}

Now $d=d_N=1$ and $M\ne0$ is scalar. At the bad limits under consideration $F(q)=0$. Since both null blocks in Section~\ref{sec:G-section} are absent, $D^2L(q)=0$. In physical coordinates $F$ is a scalar chain of length $N$ multiplied by the positive scalar $s_0=S^{1/2}$. We have
\[
 e=\tfrac12 F^2-MF\sim |M||F|,\qquad
 a=|F-M|\,|\nabla F| .
\]
Indeed $F\to0$ and $e>0$ fixes the sign of $-MF$ late. Since $|F-M|\ge|M|/2$ late, at radial indices $|\nabla F|\le2a/|M|=O(|F|/r)$. Apply~\eqref{eq:productineq} to $F/s_0$ in the physical slots. It follows that $|F|\ge c r^N$ at these indices, hence $p\le N$ by $e\sim l r^p$.

Separate linearity gives $\operatorname{Lap}F=0$ and $\operatorname{Lap}L=|\nabla F|^2$. Therefore on a late tail
\[
 \sum_k\eta_k|\operatorname{Lap}L(\theta_k)|
 \le \frac{4}{|M|^2}\sum_k\eta_k a_k^2<\infty
\]
by Section~\ref{sec:G-reduction}. The polynomial $F$ is nonzero by a first coordinate path. The volume argument with $\mathsf G=F$ proves case (5). Restoring the fixed inactive columns as in Section~\ref{sec:G-reduction} gives the conclusions in the full weight space and finishes Theorem~\ref{thm:G}.

\section{Limits with zero product: Theorem~\ref{thm:zero}}\label{app:H}

Let $N\ge2$ with arbitrary widths. Write $\mathsf n$ for the dimension of the active weight space, $a=|\nabla L|$ and $\mathfrak h=|D^2L|$ for the Frobenius norm of the Hessian, in physical active variables. Constants $c,C,C_i$ are local to this appendix, and so are the symbols $\mathbb V,\mathcal S_i,\varkappa(\cdot),\mathsf A_0,\Upsilon,\mathsf L_T,\mathsf H_T,\mathsf C,\mathsf R,\mathsf E,\mathcal T$. As before $\operatorname{Lap}f=\operatorname{tr}D^2f$. The two settings are $\HL$ at depth $N$ (so $X$ has full row rank) and $\HI$. Nullity on $\mathcal B$ means containment in an ambient null set.

\begin{apptheorem}[restatement of Theorem~\ref{thm:zero}]\label{thm:Z}
Let $N\ge2$ with arbitrary widths and suppose that $M$ has positive full row or full column rank, that is, $\operatorname{rank}M=\min(d_N,d)>0$. For each schedule in either setting, the starts in $\mathcal B$ converging to a point $W^\infty$ with $W_N^\infty\cdots W_1^\infty X=0$ form a Lebesgue null set. This includes constant steps within the respective bounds. If in addition $\min(d,d_1,\ldots,d_{N-1},d_N)=1$, almost every start in $\mathcal B$ converges to a global minimizer, in either setting. For $M\ne0$ the rank hypothesis is automatic if $d=1$ or $d_N=1$. For $M=0$ the conclusion on global minimization holds for all widths by Theorem~\ref{thm:cases}. For fixed $X\ne0$ and almost every $Y$, the rank hypothesis holds for all widths, the exceptional set of $Y$ depends only on $X$ and $d_N$, and is independent of the hidden widths, the depth, $\mathcal B$ and the schedule.
\end{apptheorem}

\subsection{Reduction}\label{sec:H-reduction}

We may assume $\mathcal B$ nonempty and $M$ of positive full row or full column rank. In the physical active tuple $\theta=(W_1U,W_2,\ldots,W_N)$ we have $F=\theta_N\cdots\theta_1S^{1/2}$ and $c_X=\tfrac12|Y(I-Q_XQ_X^T)|^2$. Since $Z$ has full row rank, $S>0$, $Q_X^TQ_X=I_d$ and $X=US^{1/2}Q_X^T$. Thus $W_N\cdots W_1X=FQ_X^T$ and $L=c_X+\tfrac12|F-M|^2$ by Section~\ref{sec:active}. The vanishing in Theorem~\ref{thm:Z} is equivalent to $F=0$, or to $W_N\cdots W_1U=0$. The weight product need only vanish on $\operatorname{im}X$. An active null set lifts to a null set by integration over the fixed columns.

By Lemma~\ref{lem:minval} the minimum loss is
\[
 c_X+\tfrac12\sum_{j>R_*}\sigma_j(M)^2,\qquad R_*=\min(\operatorname{rank}M,d_1,\ldots,d_{N-1}).
\]
Since $R_*\ge1$, the loss at $F=0$ exceeds this by at least $\sigma_1(M)^2/2$. For $N=2$ both conclusions therefore follow from Theorems~\ref{thm:arbitrary} and~\ref{thm:cases}. We take $N\ge3$. In~\eqref{eq:L} we can omit $L_{\mathcal B}=0$, since then all starts are stationary global minimizers.

Take $\bar\eta=\eta_0(\mathcal B)$ in the first setting and the right hand side of~\eqref{eq:L} in the second. In both settings Proposition~\ref{prop:convergence} gives convergence to a critical point $q$ and, as in Section~\ref{sec:G-reduction},
\[
 0<\eta_k\le\bar\eta<\infty,\qquad t_k\to\infty,\qquad
 \bar\eta\|D^2L(q)\|<2 .
\]
Indeed in~\eqref{eq:L} the steps have divergent sum and $\bar\eta B_\delta=2-8L_{\mathcal B}/(4L_{\mathcal B}+(1-\alpha)\delta B_\delta)<2$. Let $\mathcal N_-$ consist of the starts in $\mathcal B$ converging to critical points with a negative Hessian eigenvalue. By Lemma~\ref{lem:pullback} this set is null and finite step compositions in active space pull null sets back to null sets. In particular, for $N\ge3$ each step determinant is a polynomial equal to one at the origin since the nonconstant terms of $L$ have degrees $N$ and $2N$.

It remains to consider the set $\mathcal Q$ of critical points $q$ with $F(q)=0$ and positive semidefinite Hessian. We first bound the loss of volume near such points. We then bound the time spent in small balls where differences expand in some directions.

\subsection{A local bound on the trace}\label{sec:H-trace}

Fix $q\in\mathcal Q$. Put $\mathcal T=\langle F,M\rangle$. Since each entry of $F$ is affine in each individual weight entry, $\operatorname{Lap}F=0$ entrywise. Thus
\[
 L-L(q)=\tfrac12|F|^2-\mathcal T,\qquad
 \operatorname{Lap}L=\sum_{\nu=1}^{\mathsf n}|\partial_\nu F|^2+
 \langle F-M,\operatorname{Lap}F\rangle=|dF|^2 ,
\]
where $\mathsf n=d_1d+\sum_{i=2}^N d_id_{i-1}$.

Use singular bases in which $M=\operatorname{diag}(D,0)$ with $D$ positive diagonal of size $\operatorname{rank}M$. As in Section~\ref{sec:G-section}, denote the factors in these bases by $X_i$, including the input scaling in $X_1$. Write
\[
 X_1=[A\ P],\qquad X_N=\begin{pmatrix}J\\ H\end{pmatrix},\qquad
 K=X_{N-1}\cdots X_2,\qquad
 \Psi=X_N K X_1,\qquad \mathcal T=\operatorname{tr}(ADJK).
\]
The columns of $A$ and rows of $J$ correspond to $D$. The factors are invertible linear coordinates on active space and $\Psi$ represents $F$ in orthonormal bases. Since the retained rank is zero (as in Section~\ref{sec:G-section}, using Section~\ref{sec:slice}), Lemma~\ref{lem:psd} and~\eqref{eq:psd19} give at $q$
\[
 K=0,\qquad D^2L(q)[v,v]=|H\,dK(q)[v]P|^2 .
\]
Here the variations in the factors are induced by $v$. Full column rank removes $P$ and full row rank removes $H$. Hence $\mathfrak h(q)=0$ and the trace identity gives $dF(q)=0$.

We show that on a neighbourhood of $q$,
\begin{equation}\label{eq:laplacianbound}
 0\le\operatorname{Lap}L\le C_3(\mathfrak h^2+a^2).
\end{equation}
If $P$ is absent, put $\mathsf C=KA$, $\mathsf R=X_N$ and $\mathsf E=J$. Then
\[
 \Psi=\mathsf R\mathsf C,\qquad \nabla_{\mathsf E} L=J\mathsf C\mathsf C^T-D\mathsf C^T,\qquad
 \nabla_{\mathsf E}\mathcal T=D\mathsf C^T .
\]
Otherwise $H$ is absent. Put $\mathsf C=JK$, $\mathsf R=X_1$ and $\mathsf E=A$. Then
\[
 \Psi=\mathsf C\mathsf R,\qquad \nabla_{\mathsf E} L=\mathsf C^T\mathsf CA-\mathsf C^TD,\qquad
 \nabla_{\mathsf E}\mathcal T=\mathsf C^TD .
\]
These partial gradients hold the other factor coordinates fixed. Let $T_{\mathsf E}$ insert a variation of $\mathsf E$ alone into the physical tuple by the inverse linear coordinate map. For any scalar function $f$ we have $\nabla_{\mathsf E} f=T_{\mathsf E}^T\nabla f$ and $d(\nabla_{\mathsf E} f)=T_{\mathsf E}^TD^2 f$. Take $\sigma=\sigma_{\min}(D)>0$ and on a bounded ball about $q$ take $R_0\ge1$ bounding $|\mathsf R|,|d\mathsf R|,|D^2F|$ on its closure. Since $\mathsf C(q)=0$, shrink the ball so that $R_0|\mathsf C|\le\sigma/2$. Both formulas give
\[
 \begin{aligned}
 \sigma|\mathsf C|&\le|\nabla_{\mathsf E}\mathcal T|
 \le\|T_{\mathsf E}\|a+R_0|\mathsf C|^2\le\|T_{\mathsf E}\|a+\tfrac12\sigma|\mathsf C|,\\
 \sigma|d\mathsf C|&\le|d(\nabla_{\mathsf E}\mathcal T)|\le\|T_{\mathsf E}\|\,|D^2\mathcal T| .
 \end{aligned}
\]
The second lower bound follows by applying the bound with $\sigma_{\min}(D)$ to each coordinate derivative of $\mathsf C$. Thus $|\mathsf C|\le 2\|T_{\mathsf E}\|a/\sigma$ and $|d\mathsf C|\le\|T_{\mathsf E}\|\,|D^2\mathcal T|/\sigma$. With $C_1=2R_0\|T_{\mathsf E}\|/\sigma$ the product rule yields
\[
 |F|\le R_0|\mathsf C|\le C_1a,\qquad
 |dF|\le R_0(|\mathsf C|+|d\mathsf C|)\le C_1(a+|D^2\mathcal T|).
\]
Twice differentiating the loss gives
\[
 D^2\mathcal T=(dF)^T dF+\langle F,D^2F\rangle-D^2L,\qquad
 |D^2\mathcal T|\le |dF|^2+R_0C_1a+\mathfrak h .
\]
Consequently $|dF|\le C_1((1+R_0C_1)a+\mathfrak h)+C_1|dF|^2$. Shrink again so that $C_1|dF|\le1/2$. With $C_2=2C_1(1+R_0C_1)$ this gives $|dF|\le C_2(a+\mathfrak h)$, proving~\eqref{eq:laplacianbound} with $C_3=2C_2^2$.

\subsection{Restarts and volume}\label{sec:H-volume}

Choose a bounded open ball $\mathbb V$ about $q$ with closure in the neighbourhood of~\eqref{eq:laplacianbound} and with
\[
 \bar\eta\mathfrak h<1/2,\qquad \mathfrak h<1,\qquad C_3\mathfrak h\le1/4
\]
on its closure. This is possible since $\mathfrak h(q)=0$. Take a countable subcover $\mathcal V$ of $\mathcal Q$ by such balls, keeping the constants for each ball. Fix $\mathbb V\in\mathcal V$ and an integer $n_0\ge0$. Write $\Phi_{n_0}$ for the composition of the first $n_0$ original steps, with $\Phi_0=I$. Restart at $y=\Phi_{n_0}(\theta_{\rm start})$. For this restart use the notation
\[
 s_i=\eta_{n_0+i+1},\qquad t_i=\sum_{0\le j<i}s_j,\qquad
 x_0=y,\qquad x_{i+1}=\mathsf G_i(x_i),\qquad \mathsf G_i(x)=x-s_i\nabla L(x).
\]
Thus $t_0=0$, $t_i\to\infty$ and $0<s_i\le\bar\eta$. Write $\phi_i(y)=x_i$, $a_i=a(x_i)$, $\mathfrak h_i=\mathfrak h(x_i)$ and
\[
 \mathcal S_i(y)=\sum_{0\le j<i}s_j(\mathfrak h_j^2+a_j^2),\qquad
 \mathcal S_\infty(y)=\lim_i \mathcal S_i(y).
\]
We work with all $y\in\mathbb V$. A prefix through $i$ is \emph{confined} if $x_j\in\mathbb V$ for $0\le j\le i$, and a trajectory is confined if this holds for every $i$. We need no initial balance or step bound recomputed on $\mathbb V$.

For $u,v\in\mathbb V$ integration on the chord gives $|\nabla L(u)-\nabla L(v)|\le |u-v|/(2\bar\eta)$. Thus, as in Section~\ref{sec:G-stepbound},
\[
 |\mathsf G_i(u)-\mathsf G_i(v)|\ge(1-s_i/(2\bar\eta))|u-v|\ge |u-v|/2 .
\]
Also, when $x_i,x_{i+1}\in\mathbb V$, putting $v=\nabla L(x_i)$ gives for $0\le s\le s_i$
\[
 \frac{d}{ds}L(x_i-sv)
 \le -|v|^2+|\nabla L(x_i-sv)-v|\,|v|
 \le -(1-s/(2\bar\eta))|v|^2\le -a_i^2/2 .
\]
Hence $L(x_i)-L(x_{i+1})\ge s_i a_i^2/2$.

On the open set of confined prefixes through $i$, $\phi_i$ is injective by successive use of the chord bound backwards. Each step derivative there has eigenvalues in $(1/2,3/2)$ for steps before $i$. For $|u|\le1/2$, the second derivative of $\log(1-u)$ is at least $-4$, so $\log(1-u)\ge-u-2u^2$. Applying this to $s_j$ times each Hessian eigenvalue gives
\[
 \begin{aligned}
 \log\det D\mathsf G_j(x_j)
 &\ge -s_j\operatorname{Lap}L(x_j)-2s_j^2 \mathfrak h_j^2\\
 &\ge -(C_3+2\bar\eta)s_j(\mathfrak h_j^2+a_j^2).
 \end{aligned}
\]
With $C_4=C_3+2\bar\eta$ we obtain
\begin{equation}\label{eq:detbound}
 \det D\phi_i(y)\ge\exp(-C_4 \mathcal S_i(y)).
\end{equation}
The map on this open set has a smooth inverse on its image by injectivity and the inverse function theorem. We can therefore change variables on any Borel subset.

\subsection{Expansion in a ball}\label{sec:H-expansion}

Call $x\in\mathbb V$ \emph{expanding} if $\mathfrak h(x)>0$ and $\operatorname{Lap}L(x)\le \mathfrak h(x)/2$. At all other points
\[
 \mathfrak h^2\le4C_3a^2 ,
\]
since for $\mathfrak h>0$ we have $\mathfrak h/2<C_3(\mathfrak h^2+a^2)\le \mathfrak h/4+C_3a^2$ and $\mathfrak h<1$.

At an expanding point let $\mu_i$ be the eigenvalues of $D^2L(x)$. Since $\sum_i|\mu_i|\ge \mathfrak h$, we have
\[
 2\sum_{\mu_i<0}|\mu_i|=\sum_i|\mu_i|-\operatorname{Lap}L\ge \mathfrak h/2 .
\]
Thus the largest eigenvalue of $-D^2L(x)$ is at least $c_0 \mathfrak h$ with $c_0=1/(4\mathsf n)$. Fix $0<b\le1$ and an expanding $x$ with $b\le \mathfrak h(x)\le2b$. Order the eigenvalues of $-D^2L(x)$ as $\lambda_1\ge\cdots\ge\lambda_{\mathsf n}$. Put $p_i=\max(\lambda_i,0)$ and $p_{\mathsf n+1}=0$. Since $\sum_{i=1}^{\mathsf n}(p_i-p_{i+1})=\lambda_1\ge c_0 b$, some $j$ satisfies $p_j-p_{j+1}\ge \mathsf g b$ with $\mathsf g=c_0/\mathsf n$. Then $\lambda_j\ge \mathsf g b$ and every remaining eigenvalue is at most $\lambda_j-\mathsf g b$.

Let $\Pi$ project orthogonally onto the first $j$ eigendirections and put $\Pi^\perp=I-\Pi$. Take $\Lambda_3=1+\sup_{\overline{\mathbb V}}|D^3L|$, a Lipschitz constant for $D^2L$ in Frobenius norm. Set
\[
 \delta_0=\frac{\mathsf g}{32\Lambda_3},\qquad
 \Omega(x,b)=\mathbb V\cap B(x,4\delta_0 b),
\]
where $B(x,r)$ denotes the open Euclidean ball. For two points of $\Omega(x,b)$ let $w$ be their difference and $w^+$ their difference after a step of size $s_i$. The chord stays in $\Omega(x,b)$, so
\[
 w^+=(I-s_iD^2L(x))w+s_i E_iw,\qquad
 \|E_i\|\le4\Lambda_3\delta_0 b=\mathsf g b/8
\]
by averaging the Hessian difference on the chord. All multipliers of the central linear map are positive. On the complement of the first $j$ directions its norm is at most $1+s_i(\lambda_j-\mathsf g b)$, also valid for an empty complement. If $|\Pi^\perp w|\le|\Pi w|$, then $|w|\le\sqrt2|\Pi w|$, whence
\[
 \begin{aligned}
 |\Pi w^+|
 &\ge (1+s_i\lambda_j)|\Pi w|-s_i(\mathsf g b/8)|w|\\
 &\ge (1+s_i(\lambda_j-\mathsf g b/4))|\Pi w|,\\
 |\Pi^\perp w^+|
 &\le (1+s_i(\lambda_j-\mathsf g b))|\Pi^\perp w|+s_i(\mathsf g b/8)|w|\\
 &\le (1+s_i(\lambda_j-3\mathsf g b/4))|\Pi w|.
 \end{aligned}
\]
This preserves the cone and multiplies the projected length by at least $1+3\mathsf g bs_i/4$. Since $\log(1+u)\ge u/(1+u)$ for $u\ge0$, this factor is at least $\exp(cbs_i)$ with $c=3\mathsf g/(4+3\mathsf g\bar\eta)$.

For fixed indices $i\le l$, let $\Sigma_{i,l}(x,b)$ be the set of points at time $i$ whose iterates under $\mathsf G_i,\ldots,\mathsf G_{l-1}$ lie in $\Omega(x,b)$ from $i$ through $l$, including both ends. Write $D_{\mathbb V}=\operatorname{diam}\mathbb V$ and $\omega_j$ for the volume of the unit ball in dimension $j$, with $\omega_0=1$. Then
\begin{equation}\label{eq:sigmavol}
 \operatorname{vol}\Sigma_{i,l}(x,b)
 \le C_5\exp(-cb(t_l-t_i)),\qquad
 C_5=D_{\mathbb V}^{\mathsf n}\max_{1\le j\le \mathsf n}\omega_j\omega_{\mathsf n-j}.
\end{equation}
Indeed any two points in the same fibre of $\Pi^\perp$ start with difference in the range of $\Pi$. Their final projected distance is at most $D_{\mathbb V}$, so their initial distance is at most $D_{\mathbb V}\exp(-cb(t_l-t_i))$. Each nonempty fibre section lies in a $j$-ball of that radius centred at one of its points. The projection lies in an $(\mathsf n-j)$-ball of radius $D_{\mathbb V}$. Integrating gives~\eqref{eq:sigmavol} since $j\ge1$. Only the chord estimate in $\Omega(x,b)$ uses convexity.

\subsection{Counting intervals}\label{sec:H-counting}

For $T=2^m$, $m\ge1$, put $\varkappa(u)=\min\{i:t_i\ge u\}$ for $u\ge0$. Mark the distinct indices $\varkappa(r)$ for integers $T\le r\le2T$. We have $u\le t_{\varkappa(u)}<u+\bar\eta$ for $u>0$, so successive distinct marks have elapsed time gap at most $\Upsilon=1+\bar\eta$. Indeed at a change from $\varkappa(r)$ to $\varkappa(r+1)$ the gap is at most $r+1+\bar\eta-r$. The first and last marks are $\varkappa(T)$ and $\varkappa(2T)$.

For each $b=2^{-j}$ with $0\le j\le m$, choose a maximal $\delta_0 b$-separated subset of the expanding points in $\mathbb V$ with $b\le \mathfrak h\le2b$. The open balls of radius $\delta_0 b/2$ about the centres are disjoint and lie in a ball of radius $(D_{\mathbb V}+\delta_0 b)/2$ concentric with $\mathbb V$. Thus there are at most
\[
 (1+D_{\mathbb V}/(\delta_0 b))^{\mathsf n}\le C_6 b^{-\mathsf n},\qquad C_6=(1+D_{\mathbb V}/\delta_0)^{\mathsf n}
\]
centres. This also ensures that successive addition of separated points terminates. The balls of radius $\delta_0 b$ cover the indicated points by maximality. Fix all centres and marks independently of the start.

Take $\mathsf A_0=\max\{2C_4/c,2(\mathsf n+4)/c\}$. Outside a null set $\mathcal N(\mathbb V,n_0)$, every confined trajectory satisfies the following for all sufficiently large dyadic $T$. For every scale, centre $x$ and pair of marks $i\le l$ for which $x_i,\ldots,x_l$ lie in $\Omega(x,b)$,
\begin{equation}\label{eq:timebound}
 b(t_l-t_i)\le \mathsf A_0(\log T+\mathcal S_i(y)).
\end{equation}
To prove this fix the choices and write $u=b(t_l-t_i)$. A violation requires $u>\mathsf A_0\log T$ and $\mathcal S_i(y)<u/\mathsf A_0$. For choices with $u>\mathsf A_0\log T$ define the event
\[
 E=\{y:x_0,\ldots,x_i\in\mathbb V,\quad \mathcal S_i(y)<u/\mathsf A_0,\quad
 \phi_i(y)\in\Sigma_{i,l}(x,b)\}.
\]
The threshold $u/\mathsf A_0$ is deterministic. On the whole event~\eqref{eq:detbound} bounds the determinant below by $\exp(-C_4u/\mathsf A_0)$. Hence by injectivity, change of variables and~\eqref{eq:sigmavol},
\[
 \begin{aligned}
 \exp(-C_4u/\mathsf A_0)\operatorname{vol}E
 &\le\operatorname{vol}\phi_i(E)\le C_5\exp(-cu),\\
 \operatorname{vol}E
 &\le C_5\exp(-(c-C_4/\mathsf A_0)u)\le C_5\exp(-cu/2)\\
 &\le C_5 T^{-c\mathsf A_0/2}\le C_5 T^{-(\mathsf n+4)} .
 \end{aligned}
\]
Let $E_T$ be the union of these events at $T$. There are at most $(T+1)^2$ pairs, $m+1$ scales and $C_6 T^{\mathsf n}$ centres per scale. Thus
\[
 \operatorname{vol}E_T\le4C_5C_6(m+1)T^{-2}.
\]
Define $\mathcal N(\mathbb V,n_0)=\bigcap_{p'\ge1}\bigcup_{m\ge p'}E_{2^m}$. Its volume is bounded for every $p'$ by $4C_5C_6\sum_{m\ge p'}(m+1)4^{-m}$, which tends to zero. This proves~\eqref{eq:timebound}.

\subsection{Summability on confined trajectories}\label{sec:H-summability}

Fix a confined trajectory outside $\mathcal N(\mathbb V,n_0)$ converging to $q'\in\mathcal Q\cap\mathbb V$. In particular $\mathfrak h(q')=0$ by Section~\ref{sec:H-trace}, even if $q'$ differs from the centre of $\mathbb V$. If the trajectory is eventually stationary then $a_i=\mathfrak h_i=0$ from some index on, so $\mathcal S_\infty<\infty$. Otherwise write $e_i=L(x_i)-L(q')$. By Section~\ref{sec:H-volume} the loss decreases strictly to $L(q')$, so $e_i>0$ and
\[
 \sum_{i\ge0}s_i a_i^2\le2e_0 .
\]

\subsubsection{Length and Hessian bounds}

Write $I_T=\{i:\varkappa(T)\le i<\varkappa(2T)\}$ and put
\[
 \mathsf L_T=\sum_{i\in I_T}s_i a_i,\qquad \mathsf H_T=\max_{i\in I_T}\mathfrak h_i ,
\]
taking the maximum as zero for an empty window. For some $\beta>0$ and $C_7<\infty$ depending on the trajectory we have eventually
\begin{equation}\label{eq:lengthbound}
 \mathsf L_T+\mathsf H_T\le C_7T^{-\beta}.
\end{equation}
Indeed the level estimate of Lemma~\ref{lem:level} gives $a_i\ge c_1 e_i^\gamma$ for all $i\ge i_0$ with $c_1>0$ and $1/2<\gamma<1$, increasing the exponent if necessary once $e_i\le1$. This applies on a closed ball containing the confined sequence and its limit. By descent,
\[
 e_i-e_{i+1}\ge \tfrac12s_i a_i^2\ge\tfrac12c_1^2s_i e_i^{2\gamma}.
\]
Put $\nu=2\gamma-1>0$. By convexity of $e^{-\nu}$ on $e>0$,
\[
 e_{i+1}^{-\nu}-e_i^{-\nu}
 \ge\nu e_i^{-2\gamma}(e_i-e_{i+1})\ge\tfrac12\nu c_1^2s_i .
\]
Summing from $i_0$ gives $e_i^{-\nu}\ge\nu c_1^2(t_i-t_{i_0})/2\ge\nu c_1^2t_i/4$ once $t_i\ge2t_{i_0}$. By concavity of $e^{1-\gamma}$,
\[
 e_i^{1-\gamma}-e_{i+1}^{1-\gamma}
 \ge(1-\gamma)e_i^{-\gamma}(e_i-e_{i+1})
 \ge\tfrac12(1-\gamma)c_1s_i a_i .
\]
Telescoping gives the remaining length bound
\[
 \begin{aligned}
 |x_i-q'|&\le\sum_{j\ge i}s_j a_j
 \le\frac{2e_i^{1-\gamma}}{(1-\gamma)c_1}
 \le C_8t_i^{-\beta},\\
 \beta&=\frac{1-\gamma}{\nu},\qquad
 C_8=\frac{2}{(1-\gamma)c_1}\left(\frac4{\nu c_1^2}\right)^\beta
 \end{aligned}
\]
for all sufficiently large $i$. Since $\mathfrak h_i\le\Lambda_3|x_i-q'|$, applying the length bound at $\varkappa(T)$ and the distance bound throughout $I_T$ gives~\eqref{eq:lengthbound} with $C_7=(1+\Lambda_3)C_8$.

\subsubsection{Contribution of one band}

Take $T$ large enough for~\eqref{eq:timebound} and fix a scale $b$ from Section~\ref{sec:H-counting}. Partition $I_T$ into consecutive groups on which the integer
\[
 \left\lfloor\frac{1}{\delta_0 b}
 \sum_{\varkappa(T)\le j<i}s_j a_j\right\rfloor
\]
is constant. The sum inside the formula increases from zero to at most $\mathsf L_T$, so there are at most $1+\mathsf L_T/(\delta_0 b)$ groups. The path length between any two points in one group is at most $\delta_0 b$. If the group contains an expanding point in the band $b\le \mathfrak h_i\le2b$, this point is within $\delta_0 b$ of a chosen centre. Thus the group lies within $2\delta_0 b$ of that centre and is contained in its $\Omega(x,b)$.

Write the group as $p'\le j<r'$ and let $D_{p',r'}$ be the elapsed time between the first and last marks in the group, taken as zero with fewer than two marks. Then
\[
 \sum_{p'\le j<r'}s_j=t_{r'}-t_{p'}\le D_{p',r'}+2\Upsilon .
\]
Indeed if the group contains marks, the time from $p'$ to the first mark and that from the last mark to $r'$ are each at most $\Upsilon$, since $\varkappa(T)$ and $\varkappa(2T)$ are marked. If it contains no marks, the last mark before $p'$ and the first mark at or after $r'$ are consecutive, so $t_{r'}-t_{p'}\le \Upsilon$. In a group meeting the expanding band,~\eqref{eq:timebound} and monotonicity of $\mathcal S_i$ give $bD_{p',r'}\le \mathsf A_0(\log T+\mathcal S_{\varkappa(2T)})$, also when $D_{p',r'}=0$. The contribution of the expanding indices in this band and group to $\sum s_j\mathfrak h_j^2$ is therefore at most
\[
 4b^2(D_{p',r'}+2\Upsilon)
 \le4\mathsf A_0 b(\log T+\mathcal S_{\varkappa(2T)})+8\Upsilon b^2 .
\]
Multiplying by the bound on the number of groups and using $b\le1$ gives a total for the band of at most
\[
 C_9(b+\mathsf L_T)(1+\log T+\mathcal S_{\varkappa(2T)}),\qquad
 C_9=(4\mathsf A_0+8\Upsilon)\max\{1,\delta_0^{-1}\}.
\]

\subsubsection{The recurrence}

Only bands with $b\le \mathsf H_T$ contribute. Their scales sum to at most $2\mathsf H_T$ by the geometric series and their number is at most $1+\log T/\log 2\le2(1+\log T)$. Together they cover every expanding index with $\mathfrak h_i\ge1/T$ since $\mathfrak h_i<1$. The indices with $\mathfrak h_i<1/T$ contribute at most
\[
 T^{-2}(t_{\varkappa(2T)}-t_{\varkappa(T)})\le T^{-2}(T+\bar\eta)\le \Upsilon/T .
\]
For the remaining nonexpanding indices use $\mathfrak h_i^2\le4C_3 a_i^2$. Including the gradient terms of $\mathcal S_i$, put
\[
 \begin{aligned}
 v_T&=2C_9\big(\mathsf H_T+(1+\log T)\mathsf L_T\big),\\
 u_T&=(1+4C_3)\sum_{i\in I_T}s_i a_i^2+\Upsilon/T+v_T(1+\log T).
 \end{aligned}
\]
The bounds give
\[
 \mathcal S_{\varkappa(2T)}\le \mathcal S_{\varkappa(T)}+u_T+v_T \mathcal S_{\varkappa(2T)} .
\]
The windows are disjoint, so the sum of their gradient terms is at most $2(1+4C_3)e_0$. By~\eqref{eq:lengthbound},
\[
 v_T(1+\log T)\le2C_9C_7(1+\log T)^2T^{-\beta}.
\]
For $T=2^m$ the ratio of successive terms on the right tends to $2^{-\beta}<1$. Thus both $\sum_T u_T$ and $\sum_T v_T$ converge over dyadic $T$. Choose a dyadic $T_0$ so that all preceding estimates hold and $v_T\le1/2$ for $T\ge T_0$. Dividing by $1-v_T$ and iterating, using $-\log(1-v_T)\le2v_T$, gives
\[
 \mathcal S_{\varkappa(2T)}
 \le\left(\mathcal S_{\varkappa(T_0)}+\sum_{T_0\le R\le T}u_R\right)
 \exp\left(2\sum_{T_0\le R\le T}v_R\right)
\]
with dyadic sums. The right side is bounded and $\varkappa(2T)\to\infty$. Hence $\mathcal S_\infty<\infty$.

\subsection{Completion of the proof}\label{sec:H-completion}

Fix $\mathbb V,n_0$ as in Section~\ref{sec:H-volume}. For each integer $m\ge1$ put
\[
 \Xi_m(\mathbb V,n_0)=\{y\in \mathbb V:x_i\in \mathbb V\ \text{for all }i,\quad
 \mathcal S_\infty(y)\le m,\quad F(x_i)\to0\}.
\]
These sets and the events in Section~\ref{sec:H-counting} are Borel since finite iterates and partial sums are continuous and the limit conditions can be expressed by countable unions and intersections. Write $\Xi_m=\Xi_m(\mathbb V,n_0)$. For $\epsilon>0$ let $E_{i,\epsilon}=\{y\in\Xi_m:|F(x_i)|\le\epsilon\}$. By~\eqref{eq:detbound} and injectivity,
\[
 \exp(-C_4m)\operatorname{vol}E_{i,\epsilon}
 \le\operatorname{vol}\phi_i(E_{i,\epsilon})
 \le\operatorname{vol}\{x\in \mathbb V:|F(x)|\le\epsilon\}.
\]
For fixed $\epsilon$ the indicators of $E_{i,\epsilon}$ tend pointwise to one on $\Xi_m$. Since $\mathbb V$ has finite volume, dominated convergence gives
\[
 \operatorname{vol}\Xi_m
 \le\exp(C_4m)\operatorname{vol}\{x\in \mathbb V:|F(x)|\le\epsilon\}.
\]
At least one entry of $F$ is a nonzero polynomial. Indeed one can choose $(W_1U)S^{1/2}$ and each subsequent factor to map the first coordinate vector to the first coordinate vector and all others to zero. Thus $\{F=0\}$ is null by Lemma~\ref{lem:semialg}(e). Letting $\epsilon\downarrow0$ and using continuity of finite volume from above proves $\operatorname{vol}\Xi_m=0$.

Every trajectory converging to a point of $\mathcal Q$ eventually stays in some $\mathbb V\in\mathcal V$ containing its limit. By Section~\ref{sec:H-summability} its active start belongs to
\[
 \bigcup_{\mathbb V\in\mathcal V}\ \bigcup_{n_0\ge0}
 \Phi_{n_0}^{-1}\left(
 \mathcal N(\mathbb V,n_0)\ \cup\ \bigcup_{m\ge1}\Xi_m(\mathbb V,n_0)
 \right).
\]
Each pullback is null by Lemma~\ref{lem:pullback} applied to the original first $n_0$ steps. The union is countable. Restoring the inactive columns and adjoining $\mathcal N_-$ proves the first assertion of Theorem~\ref{thm:Z}.

\begin{proof}[Proof of the remaining assertions]
For $M$ of positive full row or full column rank, $R_*=\min(d,d_1,\ldots,d_{N-1},d_N)=1$ under the width hypothesis. By Section~\ref{sec:slice} every nonglobal critical point with positive semidefinite Hessian has retained rank $\operatorname{rank}F<R_*$. Indeed the retained singular values dominate the omitted ones, so retaining $R_*$ would attain the minimum in Lemma~\ref{lem:minval}. Hence every such point has $F=0$. The first assertion excludes these limits up to a null set. The other nonglobal critical limits have a negative Hessian eigenvalue and are covered by Lemma~\ref{lem:pullback}. Convergence to critical points in both settings (Proposition~\ref{prop:convergence}) now gives the assertion. At depth one global convergence also follows from Section~\ref{sec:lowdepth}.

If $d=1$ or $d_N=1$, every nonzero $M$ has rank one and hence full possible rank. For $M=0$ use Theorem~\ref{thm:cases}, including the constant loss case $X=0$. In this case of zero effective target the minimum is attained at $F=0$ for $d>0$, so the assertion about nullity requires the positive rank hypothesis.

Finally fix $X\ne0$. As in Corollary~\ref{cor:four}, the map $Y\mapsto YQ_X$ is onto, since $Y=M_0Q_X^T$ gives any prescribed $M_0\in\mathbb R^{d_N\times d}$. Taking $M_0$ with an identity minor of order $\min(d_N,d)$ shows that the corresponding minor of $YQ_X$ is a nonzero polynomial in $Y$. Rank failure lies in its null zero set (Lemma~\ref{lem:semialg}(e)). This exceptional set depends only on $X$ and the data dimensions. The two assertions follow for each remaining $Y$.
\end{proof}

\end{document}